\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Mischler and Mouhot's (2013) Hard-Sphere Entropic Relaxation Problem Is Solved},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\PP}{\mathbb{P}}

\title[Mischler and Mouhot's (2013) Hard-Sphere Problem]{Mischler and Mouhot's (2013) Hard-Sphere Entropic Relaxation Problem Is Solved}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25821219}{December 31, 2026, 04:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/KBMTH.RMJSJ}{mathpreprints.org/KBMTH.RMJSJ}
\end{center}
\vspace{-0.3\baselineskip}

\begin{abstract}
Kac (1956) proposed to derive the relaxation of a gas to equilibrium from $N$ particles that collide at random in pairs, with estimates uniform in $N$. For hard spheres the known bounds for the entropy that are uniform in $N$ suppose chaos, and Mischler and Mouhot (2013) left uniform-in-$N$ entropic relaxation for hard spheres without a Fisher-information bound as an open problem. We settle this problem without chaos or Fisher-information assumptions. Let the $N$ particles begin with any symmetric density of finite entropy on the sphere of momentum $0$ and energy $3N$, with arbitrary correlations. Then the relative entropy per particle satisfies $h(t)\le 2e^{-ct}h(0)$ for all $t>0$ and $N\ge 2$, where $c>0$ depends only on the law of the collisions. This holds for hard spheres and, without angular cut-off, for all repulsive forces $r^{-p}$ with $p>5$. For $N\to\infty$ we get $H(f(t))\le 2e^{-ct}H(f(0))$ for every solution $f$ of the homogeneous Boltzmann equation with mass and temperature $1$, momentum $0$, constant energy, and a finite relative entropy $H$ that does not increase. Cercignani (1982) conjectured that $H$ is at most a constant times the entropy production. For these gases this is false, but it is true in the mean over a fixed time, with one constant for all these solutions (for hard spheres and bounded angular kernels, and likewise without cut-off via the $H$-theorem with equality). The heat flow on the sphere shows that the entropy is at most a constant times its production, up to what is known about the fast particles. Along the evolution this knowledge is lost, because fast particles collide often and become slow. Without cut-off we look at them with a small error, and what it hides is bounded by the production. Mixtures are treated by linearity, and densities near the equilibrium by the spectral gap of Carlen, Carvalho and Loss (2020). For Kac's walk, where the velocities are numbers, the production $D$ satisfies $D\ge c\,h^{1+1/(k-1)}$ for each $k>1$, if the symmetric density is at most $e^{KN}$ and the moment of order $2k$ is bounded, with $c$ free of $N$. Einav (2011) asked for such a bound.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/KBMTH.RMJSJ}{mathpreprints.org/KBMTH.RMJSJ} and \href{https://github.com/david44hello/paper_kac_exponential_relaxation_without_chaos/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 04:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25821219}{doi:10.5281/zenodo.25821219} (latest \href{https://doi.org/10.5281/zenodo.25821218}{25821218}) \textperiodcentered{} \href{https://github.com/david44hello/paper_kac_exponential_relaxation_without_chaos/tree/v1}{GitHub v1}
\item \textbf{2026-12-31, 15:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25837864}{doi:10.5281/zenodo.25837864} \textperiodcentered{} \href{https://github.com/david44hello/paper_kac_exponential_relaxation_without_chaos/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_kac_exponential_relaxation_without_chaos/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}
\subsection{Is chaos needed for the relaxation?}
Kac \cite{Ka} proposed to derive the relaxation of a gas to equilibrium from $N$ particles that collide at random in pairs. The equation for the law of the $N$ velocities is linear, and its entropy decreases for a simple reason. If one can show that it decreases fast enough, uniformly in $N$, then one understands the relaxation without the nonlinear Boltzmann equation. But for the entropy most results go the other way: they suppose that the particles are chaotic at the time $0$, that is, nearly independent, compare the particles with the Boltzmann equation, and use the relaxation of this equation. \emph{We ask if chaos is needed.} For hard spheres and the empirical measure of the particles it is not, by results of Norris \cite{No} and Heydecker \cite{He}. We consider the entropy, that is, the whole law of the $N$ particles. The particles can be correlated in many ways: for example, with some probability they can form groups with different temperatures, or the energy can sit in few particles.

\emph{Hard spheres.} We measure the distance to the equilibrium by the entropy $h$ per particle, relative to the uniform measure on the sphere of the states with the momentum $0$ and the energy $3N$.
\begin{itemize}
\item \emph{Let the $N$ hard spheres begin with any symmetric density $F(0)$ with a finite entropy on this sphere. Then
\[
h(F(t))\le2\,\mathrm e^{-ct}\,h(F(0))\qquad\text{for all }t>0\text{ and all }N\ge2,
\]
where $c>0$ is an absolute constant \upshape(Theorem~\ref{thm:exponential}).} This is true for all hard potentials $|v-w|^\gamma b(\theta)$, $0<\gamma\le1$, with a bounded function $b$ that is at least a positive number for small angles. Then $c$ depends only on $\gamma$ and $b$. \emph{It is also true without cut-off, for all repulsive forces $r^{-p}$ with $p>5$,} and for all $0<\gamma\le1$ if $b$ is of the order $\theta^{-2-\nu}$ with $0<\nu<1$ (Theorem~\ref{thm:nocut}). For other singular $b$ we have $h(F(t))\le C_K\exp(-(c_Kt)^{\gamma/2})$, if $F(0)\le\mathrm e^{KN}$ (Theorem~\ref{thm:hs}). For Maxwell molecules, $\gamma=0$, we get the power $t^{-(k-1)}$, if the moment of the order $2k\ge4$ is bounded at the beginning.
\item \emph{The Boltzmann equation: Cercignani's inequality in the mean over time.} For $N\to\infty$ we get the same bound for \emph{every} solution $f(t)$ of the homogeneous Boltzmann equation for hard spheres that has a constant energy, the mass, momentum and energy of the Maxwellian $M$ with mass and temperature $1$, and a finite entropy $H$ relative to $M$:
\[
H(f(t))\le2\,\mathrm e^{-ct}\,H(f(0))\qquad\text{for all }t>0
\]
(Corollary~\ref{cor:boltzmann}). Cercignani conjectured in 1982 that the entropy is at most a constant times its production. For hard spheres this is false \cite{Wen,BC}. \emph{But it is true in the mean over a fixed time, with one constant for all solutions.} For the distance in $L^1$ a rate and a constant that depend only on the mass and the energy were known, by Mouhot \cite{Mo} for hard spheres, and by Lu and Mouhot \cite{LM}.
\item \emph{Without cut-off the same is true for the Boltzmann equation, for all forces $r^{-p}$ with $p>5$,} and for every weak solution that has a constant energy and whose entropy does not increase (Corollary~\ref{cor:boltznocut} and Remark~\ref{rem:meannocut}). We do not need that $f(0)$ determines the solution, because this is known from each positive time on, by Fournier and Mouhot \cite{Fo,FoM}. For these forces Tristani \cite{Tr} had an exponential rate in $L^1$ for smooth solutions (\cite[Definition~1.2]{Tr}), with a constant that depends on the solution.
\item \emph{Nothing is supposed on the correlations,} on moments or on the size or the smoothness of $F(0)$, and there is no limit density. In Theorem~\ref{thm:hs}, for Maxwell molecules and for the entropy production we suppose $F\le\mathrm e^{KN}$. This says that $\log F$ is at most $K$ per particle, as for independent particles with a bounded density. For $h(F(t))\to0$ uniformly in $N$ it is enough that $\frac1N\log F(0)$ is uniformly integrable under the law of the particles (and for $\gamma=0$ that the fourth moment is bounded), and this contains the chaotic states whose entropy per particle converges to the one of the limit density (see the remarks after Theorem~\ref{thm:order}).
\item \emph{So chaos is a consequence and not a hypothesis.} If $h(F(0))$ is bounded, and if $\gamma>0$ and $b$ are as in Theorem~\ref{thm:exponential} or Theorem~\ref{thm:nocut}, then for large $t$ and $N$ the velocities of any fixed number of particles are nearly independent and Maxwellian.
\end{itemize}
For $\gamma=0$ a condition on a moment cannot be omitted, at least with a cut-off. Take $F(0)$ to be the normalized equilibrium indicator of the event that some particle has energy at least $\frac32N$; by the one-particle beta marginal this event has equilibrium probability at least $\mathrm e^{-CN}$ for large $N$, so $F(0)\le\mathrm e^{CN}$ and $h(F(0))\le C$. Mark such a particle, and also each particle that collides with a marked one. The marked particles keep at least half of the energy, and their mean number is at most $\mathrm e^{Ct}$, so up to a small multiple of $\log N$ at least half of the energy lies in at most $\sqrt N$ particles with probability at least $\frac12$. In equilibrium this event has probability at most $\mathrm e^{-cN}$ (by the beta projection estimate and a union bound), so binary relative entropy gives a positive lower bound for $h(F(t))$ up to $c'\log N$. \emph{The theorem is false if fast particles collide rarely,} for example for the bounded kernel $\min\{1,|v-w|^\gamma\}$ with $\gamma<0$: a few fast particles can keep a large entropy for as long as we like (see the remark after Theorem~\ref{thm:order}). For hard potentials the fast particles collide more often than the others.

\subsection{The entropy that the collisions do not see}\label{sec:front2}
The proof begins with an inequality between the entropy and its production, for each density and not only for solutions. It is best seen for \emph{Kac's walk}. There the velocities $v_i$ are real numbers with $\sum v_i^2=N$, and in a collision the pair $(v_i,v_j)$ is rotated by a uniformly distributed angle. So the state of the gas is a point that walks on the sphere $S^{N-1}(\sqrt N)$. Let $D$ be the entropy production per particle, so that $\frac{\dd h}{\dd t}=-D$. Villani \cite{Vi} proved $D\ge\frac2{N-1}\,h$, and this constant cannot be improved \cite{GWX}. In the states that show this the energy is concentrated in few particles. \emph{We show that such fast particles are the only obstacle.} For all $N\ge3$, all $K\ge0$, all $\lambda\ge8$ and all symmetric densities $F\le\mathrm e^{KN}$
\begin{equation}\label{eq:frontlinear}
h(F)\le7\,\lambda\,D(F)+C\,(1+K)\int_{\{v_1^2\ge\lambda/2\}}v_1^2\,F\dd\sigma
\end{equation}
with an absolute constant $C$ (Theorem~\ref{thm:linear}). \emph{This is linear in $h$, and the constants do not depend on $N$:} the entropy is at most a constant times its production, up to the energy of the fast particles.
\begin{itemize}
\item \emph{Moments.} If the moment $M_{2k}$ of the order $2k$ is bounded for some $k>1$, then the best $\lambda$ in \eqref{eq:frontlinear} gives
\begin{equation}\label{eq:frontpower}
D(F)\ge c_k\,\frac{h(F)^{1+\frac1{k-1}}}{\bigl((1+K)\,M_{2k}(F)\bigr)^{\frac1{k-1}}}\qquad\text{for all }N\ge2
\end{equation}
(Corollary~\ref{cor:allk}). Carlen, Carvalho, Le Roux, Loss and Villani \cite{CCLLV} and Einav \cite{Ei} asked what is true if the fourth moment is bounded. The answer is the square of $h$. Carlen, Carvalho and Einav \cite{CCE} had the same powers, with a constant that tends to zero for $N\to\infty$.
\item \emph{The power is the best one for each $k>1$,} up to a logarithm, and so is the dependence on the moment (Theorem~\ref{thm:sharp}), also for chaotic states. So a bound for a moment does not give $D\ge c\,h$.
\item \emph{The bound $F\le\mathrm e^{KN}$ cannot be replaced by a bound for $h(F)$} (Proposition~\ref{prop:entropybound}).
\item \emph{Relaxation.} For the walk $h(F(t))\le C_k\,(1+K)\,M_{2k}(F(0))\,t^{-(k-1)}$ for each $k>1$, all $N\ge2$ and all $t>0$ (Theorem~\ref{thm:decayall}).
\end{itemize}
\emph{For hard spheres} there is an inequality like \eqref{eq:frontlinear} too, with a constant that is exponential in $K$ (Proposition~\ref{prop:linear} and Lemma~\ref{lem:cold}), and the fast particles collide more often. So the power of $h$ is smaller: it is $1+\frac{1-\gamma/2}{k-1}$ in place of $1+\frac1{k-1}$, for example $\frac32$ for hard spheres and the fourth moment (Theorem~\ref{thm:hsD}). For \emph{all} bounded symmetric densities, without a further condition, the best linear bound has the order that was conjectured for collisions with a cut-off: $D\ge c\,N^{\gamma/2-1}h$ (Theorem~\ref{thm:order}). \emph{And hard potentials produce even an exponential moment at once,} uniformly in $N$: for some $a>0$ the mean of $\mathrm e^{a|v_1|^\gamma}$ is bounded for $t\ge1$, whatever $F(0)$ is (Theorem~\ref{thm:expmoments}). So the inequality is linear up to a power of $\log\frac1h$, and this gives a stretched exponential, with and without cut-off. \emph{For the exponential decay an inequality for each density is not enough.} For the Boltzmann equation a bound for the entropy and for the mean of $\mathrm e^{a|v|}$ gives a linear inequality for hard spheres, by a recent result of Wang and Li \cite{WL}. For the particles it does not: let the gas be in equilibrium with the probability $1-p$, and with the small probability $p=\mathrm e^{-CT}$ in a state in which the part $\frac1{2T}$ of the particles has the temperature $T$ and the others have nearly the temperature $\frac12$. Then the production is small compared with the entropy for large $T$ and $N$ (Remark~\ref{rem:mixture}).

\subsection{Idea of the proof}\label{sec:idea}
\emph{A weight in the heat flow.} Villani compared the entropy of a density $G$ on the sphere with the entropies of its conditional densities, one for each pair of particles if all others are known, along the heat flow on the sphere. His estimate of the flow is right for a pair that has all the energy of the gas. A pair with a small energy relaxes much faster, but this is not used, and so the constant is of the order $\frac1N$. We give each pair a weight, a constant plus the energy of the pair, and show that along the heat flow the weighted entropies decrease fast enough. The result is a linear inequality with constants that do not depend on $N$, \emph{for every bounded density on the sphere} (Proposition~\ref{prop:weights}, and Lemma~\ref{lem:weight} for three dimensions, where we take three particles in place of two, because the momentum is conserved). For slow particles the weight is bounded, and this is all that we want.

\emph{The fast particles are taken out first.} The entropy is the sum of two parts: the entropy of the law of the fast particles, and the mean entropy of the law of the others, if the fast ones are known. For the second part the inequality with weights is used on a smaller sphere, and there all particles are slow. The first part can be large, because the law of the fast particles can be concentrated on a very small set. \emph{But here a fast particle pays its entropy only once, and without a weight.} If more is known, then the entropy relative to a fixed measure does not decrease in the mean. So we may suppose for a fast particle that all other velocities are known, except those of two slow partners. Then its velocity lies on the sphere of the possible states of these three particles, and its entropy there is one of the conditional entropies that the collisions see. What is left is the entropy of the reference measure, and it is at most a constant times the energy of the fast particles. The bound $F\le\mathrm e^{KN}$ is used for states in which the fast particles have more than half of the energy.

\emph{Hard spheres: a few particles.} It remains to compare the conditional entropy of three particles with the entropy production. For Kac's walk and a pair this is trivial. For hard spheres we need an inequality for a fixed number of particles, with any constant (Proposition~\ref{prop:fixedM}). It is not obvious, because the collisions of particles with nearly the same velocity are slow, and the entropy of a density that is concentrated on a small set is large. We show that a set which most of the fast collisions do not leave cannot be small (Lemma~\ref{lem:expansion}). So where the density is large, up to a small part, many fast collisions lead to places where it is much smaller, and the production is large. Then only bounded densities are left, and for them a spectral gap is enough. \emph{Three particles with nearly the same velocity} are slow for each other, but they collide fast with others. We add a fourth particle with another velocity, and the chain rule for the entropy does the rest (Lemma~\ref{lem:cold}). There are enough such particles, up to states with a very small probability, because $F\le\mathrm e^{KN}$. \emph{So only four particles at a time are considered, and this is why the constants do not depend on $N$.}

\emph{Exponential moments without chaos.} For the Boltzmann equation one gets them from inequalities for the moments, in which products of two moments appear. For correlated particles the mean of a product is not the product of the means. We consider the energy $E_n=|v_1|^2+\dots+|v_n|^2$ of $n$ particles together, and the mean $T_n$ of $\exp(aE_n^{\gamma/2})$. A collision between two of these particles does not change $E_n$. In a collision with one of the others the two energies are mixed. If a fast particle meets a slow one, then it loses energy, and $T_n$ becomes smaller. If it meets another fast one, then $E_n$ can become larger, but rarely by nearly the whole energy of the other particle. So what is added is a small part of the same expression for $n+1$ particles. \emph{This is linear, without products, and so we can take the sum of $z^nT_n$ over all $n\le\frac N4$ with a number $z<1$:} the terms with $n+1$ particles are small compared to the loss for $n+1$ particles. Liu \cite{Li} estimated the joint exponential moments of all orders at the same time in this way, for Gaussian moments and soft potentials, if the particles are independent at the time $0$, with a Gaussian bound for their density. \emph{Here nothing is supposed at the time $0$, because we begin with $a=0$.}

\emph{Exponential decay: some particles are told, and the others stay uniform.} In the estimate with the fast particles there is an error of the order of their energy, and this energy is not zero in the equilibrium. We avoid this error in the following way. For a small number $a>0$ we tell the velocity of the particle $i$ with the probability $1-\mathrm e^{-a|v_i|^2}$, independently for the different particles. For the particles that are not told the product of the numbers $\mathrm e^{-a|v_i|^2}$ depends only on their energy, and this energy is known. \emph{So their reference law is still the uniform measure on a sphere,} and a triple of them has a large energy only with a small probability. The inequality with weights then shows that the whole entropy $H=Nh$ is at most a constant times its production, plus the entropy of the law of the told data, plus the part of $H$ that belongs to the few states in which too much is told (Lemma~\ref{lem:tell}). \emph{No error is left in the equilibrium.}

\emph{Fast particles are forgotten.} Told data come mostly from fast particles. Let $A_l$ be the entropy of the law of the velocities of the particles with $|v_i|^2>l$, relative to independent Maxwellian particles. If such a particle becomes slow in a collision, then what we knew about it is lost, and a particle with $|v_i|^2$ of the order $l$ collides at a rate of the order $l^{\gamma/2}$. New information comes only from the slow partners. The sum over these partners of what is known about each one is at most a constant times $H+1$, and at most the part $\frac3l$ of the particles is fast, for each state. We get
\[
\frac{\dd}{\dd t}A_l\le-c\,l^{\gamma/2}\,(A_l-A_{rl})+C\,l^{\gamma/2-1}\,(H+1)
\]
with a number $r>1$ (Proposition~\ref{prop:fast}). The sum over the levels $l,rl,r^2l,\dots$ with suitable weights shows that the mean of $A_l$ over a unit of time is at most $C\,l^{-\gamma/2}(H+1)$. \emph{For large $l$ this is a small part of $H+1$.} Here we need $\gamma>0$: the fastest particles must be forgotten first. So $H(F(t))\le\varepsilon\,H(F(0))+C$ for $t\ge T(\varepsilon)$, uniformly in $N$ (Proposition~\ref{prop:forget}). The constant $C$ is an error for all particles together and not for each particle.

\emph{No bound for the initial density.} In the earlier estimates the bound $F\le\mathrm e^{KN}$ controls states that are rare but can carry much entropy: states in which few particles have most of the energy, and states in which most of the velocities lie in a small ball, where collisions are slow. But at a time $t\ge T_0$ such a state is improbable \emph{from each initial state.} The semigroup is symmetric and preserves the order, and so by Jensen's inequality an event with a probability of at most $\epsilon$ from each state carries at most the part $\epsilon$ of the entropy at the time $0$ (Lemma~\ref{lem:moveweight}). \emph{This needs no bound for $F(0)$.}

\emph{Collisions without cut-off.} Then a fast particle has infinitely many collisions with small angles, and what it learns from them about the fine structure of the law of its partners cannot be estimated by a rate. So we look at the fast velocities with an error of the size of one collision with a slow particle. For the entropy of data with such an error there is an exact formula for the derivative, in which only the data that become less probable cost something (Lemma~\ref{lem:exact}), and the rate of this is finite. The cost is the entropy that the error hides. \emph{It is at most a constant times the entropy production, up to what is known about slow partners} (Proposition~\ref{prop:static}): if the law of a partner is smooth, then the collisions with it see the fine structure of the law of the fast particle. The entropy production may have a large constant here, because its integral over all times is at most $H(F(0))$.

\emph{Mixtures.} It remains to consider the case that $H$ is of the order $1$. If $F(0)$ has a bound that does not depend on $N$, then the spectral gap of Carlen, Carvalho and Loss \cite{CCLb}, which does not depend on $N$ either, gives the exponential decay. But $F(0)$ can be a mixture of the equilibrium and, with a small probability, of a state that is far from it. Then $H$ is small, but $F(0)$ has no such bound. \emph{Since the equation is linear, we can cut $F(0)$ into parts by its size,} and each part relaxes at its own rate (Lemma~\ref{lem:half}).

\subsection{Earlier work}\label{sec:known}
\emph{Hard spheres without chaos, for the empirical measure.} That chaos is not needed was known in a distance of Wasserstein type, if one puts three results together. Norris \cite[Theorem~10.1 and Corollary~10.3]{No} compared the particles with the solution of the Boltzmann equation that begins at their own empirical measure, with a rate for $N\to\infty$ on bounded intervals of time: from the time $0$ on, if a moment is bounded, and for each state of the $N$ particles, if one begins at a positive time. Heydecker \cite[Theorems~1.3 and~1.7]{He} did this with one rate for the mean distance at all times, if a moment of an order larger than $2$ is bounded, and calls it conditional propagation of chaos. (Collisions produce such moments from the energy alone, uniformly in $N$ \cite[Proposition~3.1]{No}.) And by Lu and Mouhot \cite[Theorem~1.5]{LM} each solution tends to the Maxwellian exponentially fast, with constants that depend only on the kernel and the conserved quantities. So the empirical measure tends to the Maxwellian exponentially fast, up to an error that tends to zero for $N\to\infty$. \emph{This says nothing about the entropy per particle:} it can be as large as we like for states whose empirical measure is as near to the Maxwellian as we like. Theorems~\ref{thm:hs} and~\ref{thm:exponential} are about the whole law of the $N$ particles, and their proofs do not use the Boltzmann equation.

\emph{Hard spheres and the entropy.} Mischler and Mouhot \cite[Theorem~7.1(i)]{MM} proved for special chaotic states, with a bounded $f_0$ that has an exponential moment, that at each time the entropy per particle converges for $N\to\infty$ to the entropy of the solution of the Boltzmann equation. They have a rate for the relaxation of the entropy that does not depend on $N$ for Maxwell molecules, if also the Fisher information of $f_0$ is finite, and for hard spheres only under a bound for the Fisher information of the particles, which they call an open problem \cite[Remark~7.2(3)]{MM}; in \cite[Remark~7.2(4)]{MM} they conjecture an exponential decay $H(f_t^N\,|\,\gamma^N)/N\le C\,\mathrm e^{-\lambda t}$ uniformly in $N$ for Maxwell molecules and chaotic initial states, whereas Theorems~\ref{thm:exponential} and~\ref{thm:nocut} prove such a bound for hard potentials ($0<\gamma\le1$) and all symmetric initial states. (In the Wasserstein distance they have a rate for the relaxation of hard spheres that does not depend on $N$, for special chaotic states \cite[Theorem~6.2]{MM}.) In \cite{GoK} we proved it for hard spheres without this bound, with an exponential rate, but only for chaotic states and up to an error that tends to zero for $N\to\infty$. In $L^2$ the relaxation has a rate that does not depend on $N$, for all states: this is the spectral gap for hard spheres of Carlen, Carvalho and Loss \cite[Theorem~1.2]{CCLb}. But for $F\le\mathrm e^{KN}$ the norm in $L^2$ can be exponentially large in $N$, and then the gap gives only a time of the order $N$. (We use the gap for the bounded part of $F$, see Lemma~\ref{lem:half}.) For collisions with quadratic rates Villani \cite{Vi} proved a bound for the entropy production that is uniform in $N$ and needs no chaos: if the rates of the walk are multiplied by $(1+v_i^2+v_j^2)^\beta$ with $0\le\beta\le1$, then the production is at least $c_\beta N^{\beta-1}$ times the entropy, for each density (see \cite[(1.11) and Theorem~2.1]{CCE}). \emph{So the quadratic rates, $\beta=1$, were known without chaos.} For $\beta=\frac12$, which is the growth for hard spheres, the constant tends to zero like $N^{-1/2}$. For the same rates Carlen, Carvalho and Einav \cite[Theorem~1.4]{CCE} have the bound $c_N\,h^{1+(1-\beta)/(k-1)}$ for the production per particle, if $|\log F|\le CN$ and the moment of the order $2k$ is bounded, where $c_N$ is of the order $N^{-(1-\beta)/(k-1)}$. \emph{For $\beta\le\frac12$ Theorem~\ref{thm:hsD} has the same powers with $\gamma=2\beta$, and a constant that does not depend on $N$.} If also the mean of $\mathrm e^{a|v_1|^\mu}$ is bounded, then they have a linear bound up to the factor $(\log\frac{CN}h)^{-2(1-\beta)/\mu}$ \cite[(1.15)]{CCE}. For $\mu=\gamma>0$ this is the power of the logarithm in \eqref{eq:almostlinear}, where $N$ does not appear. For the Boltzmann equation and hard spheres Wang and Li \cite{WL} proved a linear inequality, without a logarithm, if the entropy and the mean of $\mathrm e^{a|v|}$ are bounded, and they showed that the order $1$ of this moment is critical. Desvillettes, Mouhot and Villani had conjectured this critical order \cite[Section~6.3]{DMV}, in an inequality with a weight, for densities with such a tail at each point. Without cut-off, for $b\approx\theta^{-2-\nu}$, they proved a linear inequality for all densities with a bounded entropy if and only if $\gamma+\nu\ge2$ \cite[Theorem~1.1]{WL}, as Villani had conjectured. For the forces $r^{-p}$ we have $\gamma+\nu=\frac{p-3}{p-1}<2$, and so Cercignani's inequality is false for them too. (For a gas of spin configurations, with finitely many states of a particle and a weak interaction, Caputo and Morellini \cite[Theorem~1.10]{CaM} have a linear bound for every density, with a constant that does not depend on $N$.)

\emph{The inequality with weights.} Our starting point is the bound of Villani for quadratic rates. Proposition~\ref{prop:weights} is a form of it with the entropies of the conditional densities in place of the entropy production, and with the same method, the heat flow on the sphere. Carlen, Carvalho and Einav obtain their Theorem~1.4 from Villani's bound too: they estimate the collisions of the fast particles with $|\log F|\le CN$, and this gives the dependence on $N$. We take the fast particles out before the inequality is used.

\emph{Exponential moments.} For the Boltzmann equation with hard potentials they are created \cite{LMa,ACGM,TAGP,Fo}. For the particles the moments of finite order are created uniformly in $N$, by Norris \cite[Proposition~3.1]{No}. Liu \cite[Appendix~A]{Li} proved for soft potentials that Gaussian moments are propagated uniformly in $N$ and $t$, if the particles are independent at the time $0$ and their density has a Gaussian bound and a finite Fisher information, and our proof of Theorem~\ref{thm:expmoments} uses this method, the joint exponential moments of all orders at the same time.

\emph{Kac's walk: the linear bound.} Kac \cite{Ka} introduced the walk \eqref{eq:walk}. In $L^2$ it has a gap that does not depend on $N$ (Janvresse \cite{Ja}, Carlen, Carvalho and Loss \cite{CCLa}). For the entropy one asks for $D(F)\ge c\,h(F)$ with a constant $c$ that does not depend on $N$. Villani \cite{Vi} proved this with $c=\frac2{N-1}$, and conjectured that the order $\frac1N$ is right. Carlen, Carvalho, Le Roux, Loss and Villani \cite[Theorem~3]{CCLLV} showed that no $c>0$ is good for all $N$, Einav \cite{Ei} came near to the order $\frac1N$, and Gao, Wang and Xia \cite{GWX} proved that $\frac2{N-1}$ is the best constant for each $N$. For Maxwell molecules in $\R^d$, where the momentum is conserved too, Einav \cite[Theorem~1.5]{EiD} showed that there is no constant that is good for all $N$.

\emph{The question of the fourth moment.} The examples in \cite{CCLLV} and \cite{Ei} have a fourth moment that diverges: in \cite[Theorem~3]{CCLLV} each fixed density is smooth with all moments finite, but its fourth moment diverges as the ratio $c$ of production to entropy tends to zero, while in \cite{Ei} it diverges as $N\to\infty$. In \cite[Section~1.4]{CCLLV} it is said that Theorem~3 there ``might become false under the additional assumption of a fixed bound on the fourth moment'', and it is asked which conditional bound could hold for the walk. Einav \cite[Section~5]{Ei} asks: ``Would restricting the fourth moment lead to a lower bound on the entropy production?'' \emph{Corollary~\ref{cor:allk} and Theorem~\ref{thm:sharp} give an answer, for densities $F\le\mathrm e^{KN}$:} there is a lower bound, and it is quadratic in $h$. A linear bound does not follow, also not from higher moments, and up to a logarithm the square is right. That moments do not give a linear bound was known for the Boltzmann equation with other kernels, by Bobylev and Cercignani \cite{BC}.

\emph{Power laws.} The nearest result is due to Carlen, Carvalho and Einav \cite{CCE}. If $|\log F|\le CN$ and the moment of the order $2k$ is bounded, $k>1$, then
\[
D(F)\ge c_N\,h(F)^{1+\frac1{k-1}}
\]
\cite[Theorem~1.4]{CCE}, where $c_N$ is of the order $N^{-1/(k-1)}$. (This is their result for the rates in \eqref{eq:walk}.) They have a constant that does not depend on $N$ too \cite[Theorem~1.5]{CCE}, but for larger $k$ and for families with a new property, the log-power property, which they call a quantitative chaoticity condition. They did not know if the walk preserves it, and so they write that they cannot get ``a rate of entropic convergence for the Kac Walk that is independent of $N$''. (For fixed intervals of time Zheng \cite{Zh} reports that the walk preserves this property. We know only the abstract.) \emph{Corollary~\ref{cor:allk} has the power of \cite[Theorem~1.4]{CCE} for each $k>1$, with a constant that does not depend on $N$, and it needs only the upper bound for $\log F$.} By Theorem~\ref{thm:sharp} no smaller power is possible.

\emph{Relaxation uniformly in $N$ was known without chaos.} For Maxwell molecules in $\R^d$, $d\ge3$, whose collisions conserve momentum and energy, Rousset \cite[Theorem~1.6 and Proposition~1.7]{Ro} proved with a coupling a differential inequality for the Wasserstein distance of order $2$ (for symmetrized laws), whose constant contains a moment of an order larger than $2$ at the time $t$. With the fourth moment at the time $0$ it gives a power law uniformly in $N$. The paper says that this is done ``without any chaos propagation analysis''. Ferreira \cite{Fe} proved power laws for the entropy in Kac's model, uniformly in $N$, from the results of Rousset and the HWI inequality, under conditions on the moments and the integrability of the initial state. (We know only the abstract.) \emph{So a relaxation of the walk with a power law, as in Theorem~\ref{thm:decayall}, is not new as a fact, and for Maxwell molecules, the case $\gamma=0$ of Theorem~\ref{thm:hs}, it was known in the Wasserstein distance.} What we add is the inequality for the entropy production, which holds for each density in the class and not only along solutions, and a proof that uses no coupling and no Fisher information.

\emph{Chaos is created.} For Kac's walk this was shown by Lukkarinen and Vuoksenmaa \cite[Theorems~2.14 and~2.16]{LV} for the joint cumulants of finite order of the energies $v_i^2$. For symmetric initial states they tend to their stationary values, which are small for different particles, like $\mathrm e^{-t/4}$, with a factor that can be a power of $N$ if the correlations at the time $0$ are strong, so that a time of the order $\log N$ is enough for all of them.

\emph{Chaotic and other special initial states.} If the initial states are chaotic, then one can use the relaxation of the nonlinear equation, as Mischler and Mouhot \cite{MM} did, see also Hauray and Mischler \cite{HM} and the survey \cite{EiS}. For Kac's walk Zheng \cite{Zh} reports chaos in the sense of the entropy uniformly in time, for chaotic states with a finite energy and entropy (we know only the abstract). Bonetto, Geisinger, Loss and Ried \cite{BGLR} considered $n$ particles that collide with a reservoir of $n'\ge n$ particles, which begins in a thermal state. The entropy of the $n$ particles relative to the thermal state decays exponentially, with a rate that is essentially independent of $n$ and $n'$, to at most the part $\frac n{n+n'}$ of its value at the time $0$.

\subsection{Open questions}\label{sec:open}
(1) Without cut-off we suppose that $b$ is of the order $\theta^{-2-\nu}$ with $\nu<1$, and this contains all forces that belong to hard potentials. Is the relaxation exponential for $1\le\nu<2$ too? Then the change of the data in a collision with a small angle must be estimated up to the second order, and we have not done this. (2) In the inequality for the entropy production (Theorem~\ref{thm:hsD}) our constant for hard potentials is exponentially small in $K$, because in the worst case nearly all particles lie in a very small ball. Is this necessary? (3) If fast particles collide rarely, then a bound for $h(F(t))$ must depend on more than $K$ and the fourth moment. We do not know a good class of initial states without chaos for soft potentials.

\section{Kac's walk}\label{sec:statements}
\subsection{The results}
Let $S=S^{N-1}(\sqrt N)=\{v\in\R^N:\sum v_i^2=N\}$, $N\ge2$, and let $\sigma$ be the uniform probability measure on $S$. For $i\ne j$ let $R_{ij,\theta}$ be the rotation of the coordinates $(v_i,v_j)$ by the angle $\theta$, and let $Q_{ij}F$ be the mean of $F(R_{ij,\theta}v)$ over $\theta\in[0,2\pi)$. In \emph{Kac's walk} the density $F(t,v)$ of the $N$ velocities with respect to $\sigma$ satisfies
\begin{equation}\label{eq:walk}
\partial_tF=\frac2{N-1}\sum_{i<j}(Q_{ij}F-F).
\end{equation}
So each particle collides at the rate $2$. A density is called symmetric if it does not change under permutations of the particles. For a symmetric density $F$ let
\begin{equation}\label{eq:hD}
h(F)=\frac1N\int_SF\log F\dd\sigma,\qquad D(F)=\frac12\int_S\frac1{2\pi}\int_0^{2\pi}(F-F_\theta)\log\frac F{F_\theta}\dd\theta\dd\sigma
\end{equation}
with $F_\theta(v)=F(R_{12,\theta}v)$.
These are the entropy and its production per particle: for a solution of \eqref{eq:walk} that is bounded, and bounded below by a positive number, we have $\frac{\dd}{\dd t}h(F)=-D(F)$, because there are $\frac{N(N-1)}2$ pairs. For the others see \eqref{eq:Hthm}. (The integrand of $D$ is $0$ where $F=F_\theta=0$, and $+\infty$ where exactly one of them is zero.) Let $M_{2k}(F)=\int_S|v_1|^{2k}F\dd\sigma$. Since $M_2(F)=1$, we have $M_{2k}(F)\ge1$ for $k\ge1$.
For a density $G$ on a sphere and a pair $e=\{i,j\}$ let $H(G_e)$ be the entropy of the conditional density of $(v_i,v_j)$, if all other velocities are known, relative to the uniform measure on the circle on which $(v_i,v_j)$ lies then. It is a function of the other velocities, and $H(G_e)\ge0$. For a symmetric density $F$ on $S$ let $\mathcal R(F)=\E H(F_{12})$. If $Q$ is the mean over the rotations of $(v_1,v_2)$, then for every bounded positive density $F$, Jensen's inequality gives
\begin{equation}\label{eq:RD}
\mathcal R(F)=\int F\log\frac F{QF}\dd\sigma\le\int(F-QF)\log F\dd\sigma=D(F),
\end{equation}
and the inequality $\mathcal R(F)\le D(F)$ extends to every symmetric density $F$ by applying \eqref{eq:RD} to $F_{R,\varepsilon}=\min\{F,R\}+\varepsilon$ (for which $D(F_{R,\varepsilon})\le D(F)$ by monotonicity of $(x-y)\log(x/y)$ under truncation and positive shift), letting $\varepsilon\downarrow 0$ by bounded convergence and then $R\to\infty$ by monotone convergence of $\mathrm{Ent}_Q(\min\{F,R\})$ (see the proof of Proposition~\ref{prop:weights}).
\begin{theorem}\label{thm:linear}
Let $N\ge3$, $K\ge0$ and $\lambda\ge8$. For all symmetric densities $F\le\mathrm e^{KN}$ on $S$
\[
h(F)\le7\,\lambda\,D(F)+C\,(1+K)\int_{\{v_1^2\ge\lambda/2\}}v_1^2\,F\dd\sigma
\]
with an absolute constant $C$.
\end{theorem}
\emph{So the entropy per particle is at most a constant times its production, up to the energy of the fast particles.} If the moment $M_{2k}(F)$ is bounded, then the last integral is at most $M_{2k}(F)\,(\lambda/2)^{1-k}$, and the best $\lambda$ gives the following.
\begin{corollary}\label{cor:allk}
For each $k>1$ there is a constant $c_k>0$ such that for all $N\ge2$, $K\ge0$ and all symmetric densities $F\le\mathrm e^{KN}$ on $S$
\[
D(F)\ge c_k\,\frac{h(F)^{1+\frac1{k-1}}}{\bigl((1+K)\,M_{2k}(F)\bigr)^{\frac1{k-1}}} .
\]
\end{corollary}
\begin{proof}
For $N=2$ we have $h(F)\le\frac12D(F)$ by \eqref{eq:RD}, and $h(F)\le K$, $M_{2k}(F)\ge1$. Let $N\ge3$, $h=h(F)>0$, and let $C_k\ge1$ be such that the last term in Theorem~\ref{thm:linear} is at most $C_k(1+K)M_{2k}(F)\lambda^{1-k}$. We take the number $\lambda$ with $\lambda^{k-1}=2\cdot8^{k-1}C_k(1+K)M_{2k}(F)/h$. Since $h\le K$, we have $\lambda\ge8$. The last term is at most $\frac h2$, and so $D(F)\ge\frac h{14\,\lambda}$.
\end{proof}
By Theorem~\ref{thm:sharp} the power of $h$ is the best one for each $k>1$, up to a logarithm.

\begin{theorem}[Relaxation]\label{thm:decayall}
Let $k>1$, and let $F(t)$ be the solution of \eqref{eq:walk} for a symmetric density $F(0)\le\mathrm e^{KN}$. Then
\[
h(F(t))\le C_k\,(1+K)\,M_{2k}(F(0))\,t^{-(k-1)}\qquad\text{for all }t>0\text{ and all }N\ge2 .
\]
\end{theorem}
\emph{Nothing is supposed on the correlations of the particles.} The bound $F\le\mathrm e^{KN}$ means that $\log F$ is at most $K$ per particle, and the equation preserves it, because $\sigma$ is invariant. In particular $h(F)\le K$. In Corollary~\ref{cor:allk} the bound cannot be replaced by a bound for the entropy per particle, see Proposition~\ref{prop:entropybound}.

\emph{The law of $j$ particles.} Let $j\le\frac N2$, and let $\gamma_1$ be the Gaussian density with the variance $1$. For $N\ge3$ the density of $(v_1,\dots,v_{\lfloor N/2\rfloor})$ under $\sigma$ is at most $C$ times the product of the $\gamma_1(v_i)$. So the entropy of the law of these velocities under $F\dd\sigma$ relative to the product is at most $N\,h(F)+C$, and since the relative entropy with respect to a product is superadditive, the law $F_j$ of $(v_1,\dots,v_j)$ satisfies, with Pinsker's inequality,
\begin{equation}\label{eq:marginals}
\|F_j-\gamma_1^{\otimes j}\|_{L^1(\R^j)}^2\le C\,j\,\Bigl(h(F)+\frac1N\Bigr).
\end{equation}
(For $N=2$ this is trivial.) \emph{So Theorem~\ref{thm:decayall} shows that chaos is created,} whatever the correlations at the time $0$ are, if there are bounds for $K$ and for the moment that do not depend on $N$.

\subsection{An inequality with weights for all densities}
\begin{proposition}\label{prop:weights}
Let $n\ge3$ and $\theta>0$. For every density $G$ on the sphere $S^{n-1}(\sqrt{n\theta})$
\[
n\int G\log G\le\sum_{i<j}\E\Bigl[\Bigl(5+\frac{x_i^2+x_j^2}\theta\Bigr)H(G_{ij})\Bigr],
\]
where the integral is with respect to the uniform probability measure, and $\E$ belongs to $G$.
\end{proposition}
\emph{There is no other condition on $G$.} For collisions with the rates $1+x_i^2+x_j^2$ and the entropy production in place of $H(G_{ij})$ this is a theorem of Villani \cite{Vi}, see \cite[Theorem~2.1]{CCE}.
\begin{proof}
By scaling we may suppose $\theta=1$. Assume first that $G$ is bounded. Let $\sigma$ be the uniform measure, $\Delta$ and $\nabla$ the Laplace operator and the gradient on the sphere, and $G_s=\mathrm e^{s\Delta}G$. For $s>0$ this is a smooth positive density, and $\int G_s\log G_s\to0$ for $s\to\infty$. We fix a pair $e=\{i,j\}$. Let $Q$ be the mean over the rotations of $(x_i,x_j)$, $r^2=x_i^2+x_j^2$, and $\rho=\log\frac{G_s}{QG_s}$. For a function $w\ge0$ of $r^2$ let
\[
\Phi_w(s)=\int w\,G_s\,\rho\dd\sigma=\E\bigl[w\,H((G_s)_e)\bigr].
\]

\emph{Step 1.} Since $Q$ commutes with $\Delta$, we have
\[
\Phi_w'=\int w\,\rho\,\Delta G_s\dd\sigma+\int w\,\Delta G_s\dd\sigma-\int w\,\frac{G_s}{QG_s}\,\Delta QG_s\dd\sigma .
\]
We integrate by parts. The terms with $w$ are $-\int wG_s\,\nabla\rho\cdot(\nabla\log G_s-\nabla\log QG_s)$, and the terms with $\nabla w$ are $-\int\nabla w\cdot(\rho\,\nabla G_s+G_s\nabla\rho)$. So
\[
\Phi_w'=-\int w\,|\nabla\rho|^2\,G_s\dd\sigma+\int(\Delta w)\,G_s\,\rho\dd\sigma .
\]

\emph{Step 2.} On the sphere of the radius $\sqrt n$ we have $\Delta x_i^2=2-2x_i^2$. Let $w=5+r^2$. Then $\Delta w=4-2r^2$ is constant on each circle. We integrate first over the circles. Since the conditional entropy is not negative, the last integral is at most $4\int_{\{r^2<2\}}G_s\,\rho\dd\sigma$. The logarithmic Sobolev inequality on the circle of the radius $r$ \cite{We} says that the conditional entropy is at most $\frac{r^2}2$ times the conditional mean of $|\nabla_e\log G_s|^2$, where $\nabla_e$ is the derivative in the direction of this circle. Since $QG_s$ is constant on the circles, $\nabla_e\log G_s=\nabla_e\rho$. So this integral is at most $4\int|\nabla\rho|^2G_s\dd\sigma$, and
\[
\Phi_w'\le-\int(1+r^2)\,|\nabla\rho|^2\,G_s\dd\sigma\le-\int|L_{ij}\log G_s|^2\,G_s\dd\sigma,\qquad L_{ij}=x_i\partial_j-x_j\partial_i,
\]
because $\nabla_e=\frac1rL_{ij}$.

\emph{Step 3.} We integrate over $s$ and take the sum over all pairs. Since $\sum_{i<j}|L_{ij}f|^2=n\,|\nabla f|^2$ and $\frac{\dd}{\dd s}\int G_s\log G_s\dd\sigma=-\int|\nabla\log G_s|^2G_s\dd\sigma$, the sum of the numbers $\Phi_w(0)$ is at least $n\int G\log G\dd\sigma$. (For $s\to0$ the functions $G_s$ and $QG_s$ are bounded and converge in $L^2(\sigma)$ to $G$ and $QG$, and so $\Phi_w(s)\to\Phi_w(0)$.)

\emph{Step 4 (general densities).} For an arbitrary density $G$ and $R\ge1$, put $G_R=\min\{G,R\}$ and $c_R=\int G_R\dd\sigma\uparrow1$. For each conditional expectation $P=Q_{ij}$, write $\mathrm{Ent}_P(u)=P(u\log u)-(Pu)\log(Pu)\ge0$. Differentiating with respect to $R$ gives, almost everywhere,
\[
\partial_R\,\mathrm{Ent}_P(G_R)=P\bigl(\mathbf 1_{\{G>R\}}\bigr)\log\frac{R}{PG_R}\ge0,
\]
so $\mathrm{Ent}_P(G_R)\uparrow\mathrm{Ent}_P(G)$ monotonically as $R\to\infty$ (on $\{PG<\infty\}$, which has full measure). Applying the bounded case to $G_R/c_R$ and multiplying by $c_R$ (using homogeneity of $\mathrm{Ent}_P$) gives $n(\int G_R\log G_R-c_R\log c_R)\le\sum_{i<j}\int(5+r_{ij}^2)\mathrm{Ent}_{Q_{ij}}(G_R)\dd\sigma$, and letting $R\to\infty$ yields the inequality for every density $G$.
\end{proof}

\subsection{Fast particles first}
\begin{lemma}\label{lem:event}
Let $\mu$ be a probability measure, $G$ a density with respect to $\mu$, $A$ an event with $a=\int_AG\dd\mu>0$, and $G^A=\frac1a\mathbf 1_AG$. Then
\[
a\int G^A\log G^A\dd\mu\le\int G\log G\dd\mu+\beta(a),\qquad\beta(a)=a\log\tfrac1a+(1-a)\log\tfrac1{1-a}\le\log2 .
\]
\end{lemma}
\begin{proof}
The left side is $\int_AG\log G\dd\mu+a\log\frac1a$, and by Jensen's inequality the integral of $G\log G$ over the complement of $A$ is at least $(1-a)\log(1-a)$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Let $\E$ and $\PP$ belong to $F\dd\sigma$. A particle is called \emph{fast} if $v_i^2>\lambda$, \emph{warm} if $\frac14\le v_i^2\le\lambda$, and \emph{slow} if it is not fast (so warm particles are slow). Let $A$ be the set of the fast particles. The \emph{data of the fast particles} are $A$ and the velocities $v_A=(v_i)_{i\in A}$. Let
\[
\varepsilon=\E\bigl[v_1^2\,;\,v_1^2\ge\tfrac\lambda2\bigr],\qquad p=\PP(v_1^2+v_2^2\ge\lambda).
\]
If $v_1^2+v_2^2\ge\lambda$, then $v_1^2$ or $v_2^2$ is at least $\frac\lambda2$, and so $\lambda\,p\le4\,\varepsilon$. For each state there are at most $\frac N\lambda\le\frac N8$ fast particles. A state is called \emph{good} if $|v_A|^2\le\frac N2$. This depends only on the data of the fast particles.

\emph{Bad states.} Since $\E|v_A|^2\le N\varepsilon$, they have at most the probability $2\,\varepsilon$, and since $\log F\le KN$,
\begin{equation}\label{eq:bad}
\E[\log F\,;\,\text{bad}]\le2\,K\,N\,\varepsilon .
\end{equation}

\emph{Good states: we split the density.} For a set $A$ of $m\le\frac N8$ particles let $\rho_A(v_A)$ be the density of $v_A$ under $\sigma$ with respect to the Lebesgue measure on $\R^m$, and let $\sigma_{v_A}$ be the conditional law of the other velocities under $\sigma$, that is, the uniform measure on a sphere for $n=N-m$ particles. \emph{Here we do not suppose that the others are slow.} Under $F\dd\sigma$ let $a_A(v_A)\dd v_A$ be the law of $v_A$ on the event that $A$ is the set of the fast particles, and let $F^A$ be the conditional density of the other velocities with respect to $\sigma_{v_A}$, if the data are given. Then for the state $v$ with the data $(A,v_A)$
\begin{equation}\label{eq:split}
\log F(v)=\log\frac{a_A(v_A)}{\rho_A(v_A)}+\log F^A .
\end{equation}

(If $A$ is empty, then $\rho_A=1$ and $a_A\le1$.)

\emph{The slow particles.} If the data are good, then $F^A$ is a density on the sphere of the radius $\sqrt{n\theta}$ with $n\theta=N-|v_A|^2$, and so $\frac12\le\theta\le\frac87$. It is bounded for almost all data, because $F$ is bounded, and it is zero, except if all particles outside of $A$ are slow. So in Proposition~\ref{prop:weights} for $F^A$ the weight is at most $5+4\lambda\le5\lambda$, \emph{because $x_i^2\le\lambda$ for all particles.} (If the particles of $e$ are slow, then the others decide if the state is good.) For a pair $e$ outside of $A$ the conditional density $(F^A)_e$ is the one of $F$, restricted to the event $A_e$ that both particles are slow and normalized. If the other velocities are such that $v_i^2+v_j^2<\lambda$ on the circle, then $A_e$ has the probability $1$. So Lemma~\ref{lem:event} gives
\[
\PP(A_e\,|\,\text{others})\;H((F^A)_e)\le H(F_e)+\log2\;\mathbf 1_{\{v_i^2+v_j^2\ge\lambda\}} .
\]
We take the mean and the sum over the $\frac{N(N-1)}2$ pairs. Since $n\ge\frac78N$, we get
\begin{equation}\label{eq:slowpart}
\E[\log F^A\,;\,\text{good}]\le\frac{5\,\lambda}{\frac78N}\cdot\frac{N^2}2\,\bigl(\mathcal R(F)+p\log2\bigr)\le3\,\lambda\,N\,(\mathcal R(F)+p) .
\end{equation}

\emph{The fast particles: the reference density.} Let $m=|A|\ge1$, so $N\ge8$, and let $x=\frac{|v_A|^2}N\le\frac12$. We have
\[
\rho_A(v_A)=\frac{\Gamma(\frac N2)}{\Gamma(\frac{N-m}2)}\,(\pi N)^{-m/2}\,(1-x)^{\frac{N-m-2}2} .
\]
Since $\frac{N-m}2\ge\frac{7N}{16}\ge\frac72$, the quotient of the Gamma functions is at least $(\frac{5N}{16})^{m/2}$, and $\log\frac1{1-x}\le2x$. So $\log\frac1{\rho_A(v_A)}\le2m+|v_A|^2\le2\,|v_A|^2$, and
\begin{equation}\label{eq:reference}
\E\Bigl[\log\frac1{\rho_A(v_A)}\,;\,\text{good}\Bigr]\le2\,N\,\varepsilon .
\end{equation}

\emph{The fast particles: their law.} We may suppose that good states have a positive probability. Let $\PP'$ be the law $\PP$ under the condition that the state is good. If $f_A(v_A)$ is the density of $v_A$ under $\PP'$ for a given set $A$ of the fast particles, then $a_A(v_A)\le f_A(v_A)$ on good states. We order the particles of $A$ by their numbers and write $\log f_A(v_A)$ as the sum over $i\in A$ of the logarithms of the densities of $v_i$ under the condition that $A$ and the velocities of the particles before $i$ in $A$ are known. \emph{If more is known, then the mean of the logarithm of the density does not decrease.} (These means exist, because $F$ is bounded and the second moments are finite.) We use this as follows. On a good state the slow particles have at least the energy $\frac N2$, and those with $v_j^2<\frac14$ have at most the energy $\frac N4$. So the set $W$ of the warm particles has at least $\frac N{4\lambda}$ elements. For given $i\in A$ let $J$ be an element of $W$, chosen at random with equal probabilities. We suppose that $J=j$ is known, and all velocities except $v_i$ and $v_j$, and also that $i$ is fast, $j$ is warm and the state is good. Then $A$ and $W$ are known, and so the choice $J=j$, which for given $W$ has the probability $\frac1{|W|}$, gives no other information: the law of $(v_i,v_j)$ is the conditional law under $F\dd\sigma$, restricted to the event $A'$ that $i$ is fast, $j$ is warm and the state is good, and normalized. Under the uniform measure on the circle of the radius $r$ the density of $v_i$ is
\[
\frac1{\pi\,(r^2-v_i^2)^{1/2}}=\frac1{\pi\,|v_j|}\le\frac2\pi<1 .
\]
\emph{So the mean of the logarithm of the density of $v_i$ is at most the entropy of the law of $v_i$ relative to its law under the uniform measure on the circle,} and this is at most the entropy of the law of $(v_i,v_j)$. By Lemma~\ref{lem:event}, and since $A'$ is impossible if $v_i^2+v_j^2<\lambda$ on the circle, $\PP(A'\,|\,\text{others})$ times this entropy is at most $H(F_{ij})+\log2\;\mathbf 1_{\{v_i^2+v_j^2\ge\lambda\}}$. Each pair $(i,j)$ has the weight $\frac1{|W|}\le\frac{4\lambda}N$. Hence
\begin{equation}\label{eq:fastpart}
\E[\log a_A(v_A)\,;\,\text{good}]\le\frac{4\,\lambda}N\sum_{i\ne j}\bigl(\E H(F_{ij})+p\log2\bigr)\le4\,\lambda\,N\,(\mathcal R(F)+p) .
\end{equation}

\emph{The sum} of \eqref{eq:bad}, \eqref{eq:slowpart}, \eqref{eq:reference} and \eqref{eq:fastpart} is
\[
N\,h(F)\le7\,\lambda\,N\,\mathcal R(F)+7\,\lambda\,p\,N+2\,(1+K)\,N\,\varepsilon\le7\,\lambda\,N\,\mathcal R(F)+30\,(1+K)\,N\,\varepsilon,
\]
and $\mathcal R(F)\le D(F)$.
\end{proof}
\emph{Where the hypothesis $F\le\mathrm e^{KN}$ is used:} only for the states in which the fast particles have more than half of the energy. By Proposition~\ref{prop:entropybound} something of this kind is necessary.

\subsection{Relaxation}
\begin{lemma}[Moments]\label{lem:moments}
Let $1<k\le2$. For a solution of \eqref{eq:walk} with a symmetric $F(0)$ we have $M_{2k}(F(t))\le C\,M_{2k}(F(0))$ for all $t\ge0$, where $C$ depends only on $k$.
\end{lemma}
\begin{proof}
Let $v_1=r\cos\phi$ and $v_2=r\sin\phi$. The mean over $\theta$ of $|v_1'|^{2k}+|v_2'|^{2k}$ after a collision is $2a_k\,r^{2k}$, where $a_k$ is the mean of $|\cos\theta|^{2k}$, and $2a_k<1$ because $k>1$. We show that with some $c>0$
\begin{equation}\label{eq:povzner}
2a_k\le(1-c)\bigl(|\cos\phi|^{2k}+|\sin\phi|^{2k}\bigr)+C\,|\cos\phi\sin\phi|^k .
\end{equation}
Let $c=\frac12(1-2a_k)$. For $\sin\phi=0$ or $\cos\phi=0$ the right side is $1-c>2a_k$. So \eqref{eq:povzner} holds near these $\phi$, and for all other $\phi$ if $C$ is large. Let $y(t)=M_{2k}(F(t))$. By \eqref{eq:walk}, \eqref{eq:povzner} and the symmetry
\[
y'\le-2c\,y+\frac C{N(N-1)}\int_S\sum_{i\ne j}|v_i|^k|v_j|^k\,F\dd\sigma .
\]
Since $k\le2$, we have $\frac1N\sum_i|v_i|^k\le(\frac1N\sum_iv_i^2)^{k/2}=1$ for each $v\in S$. So $y'\le-2c\,y+2C$, and $y(0)\ge1$.
\end{proof}
\begin{lemma}\label{lem:allmoments}
For each $k>1$ there is a constant $C_k$ such that $M_{2k}(F(t))\le C_k\,M_{2k}(F(0))$ for all $N\ge2$, $t\ge0$ and all solutions of \eqref{eq:walk} with a symmetric $F(0)$.
\end{lemma}
\begin{proof}
For $k\le2$ this is Lemma~\ref{lem:moments}. For $k>2$ we use \eqref{eq:povzner} with $C\,(|\cos\phi|^{2k-2}\sin^2\phi+\cos^2\phi\,|\sin\phi|^{2k-2})$ as the last term. The proof is the same. For each $v\in S$ the mean of $v_j^2$ over the partners of a particle is at most $\frac N{N-1}\le2$, and so $y=M_{2k}(F(t))$ satisfies $y'\le-2c\,y+C\,M_{2k-2}(F(t))\le-c\,y+C$, because $M_{2k-2}(F)\le\epsilon\,M_{2k}(F)+C_\epsilon$. And $y(0)\ge1$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:decayall}]
The operator in \eqref{eq:walk} is bounded, and its semigroup preserves the order and the bound $F\le\mathrm e^{KN}$. For $0\le s<t$ we have
\begin{equation}\label{eq:Hthm}
h(F(t))+\int_s^tD(F)\,\dd t'\le h(F(s)).
\end{equation}
If $F$ is bounded below by a positive number, then this is a calculation, with equality. In general we use the solution $(F+\epsilon)/(1+\epsilon)$ and let $\epsilon\to0$, with Fatou's lemma for $D$. By Corollary~\ref{cor:allk} and Lemma~\ref{lem:allmoments} we have with $q=\frac1{k-1}$ and $a=c_k\,((1+K)\,M_{2k}(F(0)))^{-q}$, and another $c_k$,
\[
h(F(t))+a\int_s^th(F(t'))^{1+q}\dd t'\le h(F(s))\qquad\text{for }0\le s<t .
\]
So $h(F(t))\le(q\,a\,t)^{-1/q}$, and $\frac1q=k-1$.
\end{proof}

\section{The hypotheses and the power are right}\label{sec:sharp}
\begin{theorem}[The power is sharp]\label{thm:sharp}
Let $k>1$. There are $C$, $M_0$ and $h_0>0$ that depend only on $k$, such that for all $0<h\le h_0$ and $M\ge M_0$ the following is true. For all large $N$ there is a symmetric density $F_N$ on $S$ with $F_N\le\mathrm e^{2N}$, $M_{2k}(F_N)\le M$, $h(F_N)\ge h$ and
\[
D(F_N)\le C\,\Bigl(\frac{h^k}M\Bigr)^{\frac1{k-1}}\log\frac Mh .
\]
\end{theorem}
\emph{So for each $k>1$ the lower bound in Corollary~\ref{cor:allk} has the right power of $h$ and the right power of $M_{2k}$, up to a logarithm.} In particular a bound for the fourth moment, or for any other moment, does not give $D\ge c\,h$ with a constant $c>0$ that does not depend on $N$. The densities $F_N$ are chaotic: they are products of one density on $\R$, conditioned to the sphere.
\begin{proposition}[A bound for the entropy is not enough]\label{prop:entropybound}
For each $K\ge1$ and each $\epsilon>0$ there is, for all large $N$, a symmetric density $F_N$ on $S$ with $M_4(F_N)\le7$, $\frac K3\le h(F_N)\le2K$ and $D(F_N)\le\epsilon$.
\end{proposition}
So in Corollary~\ref{cor:allk} the hypothesis $F\le\mathrm e^{KN}$ cannot be replaced by $h(F)\le K$. In the example $F_N$ is with a small probability very far from the equilibrium.

Both are proved with two temperatures, as the examples in \cite[Section~7]{CCLLV}, which go back to Bobylev and Cercignani. Let $M_s(v)=(2\pi s)^{-1/2}\mathrm e^{-v^2/2s}$, and for $0<\delta\le\frac12$ and $T\ge2$ with $\delta T<1$ let
\begin{equation}\label{eq:f}
f=(1-\delta)M_a+\delta M_T,\qquad(1-\delta)a+\delta T=1 .
\end{equation}
Then $0<a<1$. For a density $f$ on $\R$ let
\[
D(f)=\frac12\int_0^{2\pi}\frac{\dd\theta}{2\pi}\iint(P-P_\theta)\log\frac P{P_\theta}\dd v\dd w,\qquad P(v,w)=f(v)f(w),
\]
where $P_\theta$ is $P$ after the rotation of $(v,w)$ by the angle $\theta$. This is the entropy production of the Boltzmann equation of Kac. We write $H(f\,|\,M_1)=\int f\log\frac f{M_1}\dd v$.
\begin{lemma}[Conditioned products]\label{lem:product}
Let $f$ be as in \eqref{eq:f}, and let $F_N$ be the density of $f^{\otimes N}$, conditioned to $S$, with respect to $\sigma$. For $N\to\infty$ we have $h(F_N)\to H(f\,|\,M_1)$, $D(F_N)\to D(f)$, and $M_{2k}(F_N)\to\int|v|^{2k}f\dd v$ for all $k\ge1$. If $\sup f\le1$, then $F_N\le\mathrm e^{2N}$ for large $N$. Moreover, with a number $C$ that does not depend on $\delta$, $a$ and $T$,
\begin{equation}\label{eq:Df}
D(f)\le C\,\delta\,\Bigl(\log\frac T\delta+\log\frac1a\Bigr) .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1: the marginals.} Let $s_n$ be the density of $v_1^2+\dots+v_n^2$, if the $v_i$ are independent with the density $f$, and let $s_n=0$ on $(-\infty,0)$. The characteristic function of $v_1^2$ is of the order $|\xi|^{-1/2}$ for large $|\xi|$, so its $n$th power is integrable for $n\ge3$, and $v_1^2$ has the mean $1$ and a finite variance. By the local central limit theorem for densities \cite[Chapter~VII]{Pe} $\sqrt n\,s_n(n+x\sqrt n)$ converges uniformly in $x\in\R$ to the density of a centered Gaussian. Hence for $j=1,2$
\begin{equation}\label{eq:ratio}
\frac{s_{N-j}(N-r)}{s_N(N)}\to1\quad\text{for each }r\ge0,\qquad\frac{s_{N-j}(N-r)}{s_N(N)}\le2\quad\text{for all }r\ge0\text{ and large }N.
\end{equation}
We have $F_N=c_N\prod f(v_i)$ with a constant $c_N$. Under $F_N\sigma$ the velocity $v_1$ has the density $f(v)\frac{s_{N-1}(N-v^2)}{s_N(N)}$, and $(v_1,v_2)$ has the density $f(v)f(w)\frac{s_{N-2}(N-v^2-w^2)}{s_N(N)}$. By \eqref{eq:ratio} and dominated convergence
\begin{equation}\label{eq:oneparticle}
\int_S\varphi(v_1)F_N\dd\sigma\to\int\varphi f\dd v\qquad\text{if }\int|\varphi|f\dd v<\infty .
\end{equation}
This contains the claim for the moments.

\emph{Step 2: the constant $c_N$ and the entropy.} On $S$ the product of the $M_1(v_i)$ is equal to $(2\pi\mathrm e)^{-N/2}$. If $s_N^0$ is the function $s_N$ for $M_1$ in place of $f$, then $\int_S\prod f(v_i)\dd\sigma=(2\pi\mathrm e)^{-N/2}\,\frac{s_N(N)}{s^0_N(N)}$, because the direction of $(v_1,\dots,v_N)$ is uniform under $M_1^{\otimes N}$. By the local central limit theorem the last quotient has a positive limit. So $\frac1N\log c_N\to\frac12\log(2\pi\mathrm e)<2$. If $f\le1$, then $F_N\le c_N\le\mathrm e^{2N}$ for large $N$. Since $|\log f|\le C_f(1+v^2)$, \eqref{eq:oneparticle} gives
\[
h(F_N)=\frac1N\log c_N+\int_S\log f(v_1)\,F_N\dd\sigma\to\int f\log f\dd v+\tfrac12\log(2\pi\mathrm e)=H(f\,|\,M_1).
\]

\emph{Step 3: the production.} In the definition of $D(F_N)$ the logarithm depends only on $(v_1,v_2)$, and the rotation does not change $v_1^2+v_2^2$ and the other velocities. So $D(F_N)$ is the integral that defines $D(f)$ with the additional factor $\frac{s_{N-2}(N-v^2-w^2)}{s_N(N)}$. The function under the integral is not negative, and so $D(F_N)\to D(f)$ by \eqref{eq:ratio} and dominated convergence, if $D(f)<\infty$.

The product $M_a(v)M_a(w)$ does not change under rotations. So $P-P_\theta=\delta\,(Q-Q_\theta)$ with
\[
Q(v,w)=(1-\delta)\bigl(M_a(v)M_T(w)+M_T(v)M_a(w)\bigr)+\delta\,M_T(v)M_T(w),\qquad\iint Q\dd v\dd w\le2 .
\]
Since $\delta M_T\le f\le a^{-1/2}$, both $\log P$ and $\log P_\theta$ lie between $-L_0$ and $\log\frac1a$ with
\[
L_0(v,w)=2\log\frac{\sqrt{2\pi T}}\delta+\frac{v^2+w^2}{2T},
\]
which does not change under rotations. Let $L=L_0+\log\frac1a$. Then $|\log\frac P{P_\theta}|\le L$, and
\[
D(f)\le\frac\delta2\int_0^{2\pi}\frac{\dd\theta}{2\pi}\iint(Q+Q_\theta)\,L\dd v\dd w=\delta\iint Q\,L\dd v\dd w\le\delta\,\Bigl(4\log\frac{\sqrt{2\pi T}}\delta+2\log\frac1a+2\Bigr),
\]
because under each of the three products in $Q$ the mean of $v^2+w^2$ is at most $2T$. This gives \eqref{eq:Df}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Let $f$ be as in \eqref{eq:f} with $\delta T\le\frac12$. Then $a\ge\frac12$ and $f\le\pi^{-1/2}<1$. The differential entropy of a mixture is at most the mean of the differential entropies plus $\delta\log\frac1\delta+(1-\delta)\log\frac1{1-\delta}$, and the last term is at most $\delta$. The one of $M_s$ is $\frac12\log(2\pi\mathrm e\,s)$. So
\begin{equation}\label{eq:Hlow}
H(f\,|\,M_1)\ge\frac{1-\delta}2\log\frac1a-\frac\delta2\log T-\delta\log\frac1\delta-\delta .
\end{equation}
Since $a=\frac{1-\delta T}{1-\delta}$, we have $\log\frac1a\ge\delta T+\log(1-\delta)\ge\delta T-2\delta$, and so the first term is at least $\frac12\delta T-2\delta$. For small $\delta$ this gives $H(f\,|\,M_1)\ge\frac12\delta T-2\delta\log\frac T\delta$.

Let $g_k=\int|v|^{2k}M_1\dd v$. Then $\int|v|^{2k}f\dd v\le g_k\,(1+\delta T^k)$. For $M\ge M_0:=4g_k$ we take
\[
\delta T=8h,\qquad\delta T^k=\frac M{4g_k},\qquad\text{that is,}\quad T=\Bigl(\frac M{32\,g_kh}\Bigr)^{\frac1{k-1}},\quad\delta=\frac{8h}T .
\]
Then the moment of $f$ is at most $\frac M4+\frac M4=\frac M2$. For small $h_0$ we have $\delta T\le\frac12$, and $T\ge(8h)^{-1/(k-1)}$ is large. Since $\log\frac T\delta=\log\frac{T^2}{8h}\le(k+1)\log T$, we have $2\delta\log\frac T\delta\le\frac14\delta T$ for small $h_0$. So $H(f\,|\,M_1)\ge\frac14\delta T=2h$. Finally $\log\frac T\delta\le C\log\frac Mh$, $\log\frac1a\le\log2$ and
\[
\delta=8h\,\Bigl(\frac{32\,g_kh}M\Bigr)^{\frac1{k-1}}=C\,\Bigl(\frac{h^k}M\Bigr)^{\frac1{k-1}} .
\]
So \eqref{eq:Df} is the bound that we claim, for $D(f)$, and by Lemma~\ref{lem:product} it is true for $D(F_N)$ with $2C$ in place of $C$, if $N$ is large.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{prop:entropybound}]
Let $a=\mathrm e^{-2K/\delta}$ in \eqref{eq:f}, so that $T<\frac1\delta$ and $T\ge\frac1{2\delta}$ for small $\delta$. Let $G_N$ be the conditioned product of Lemma~\ref{lem:product}, and $F_N=(1-\delta)+\delta\,G_N$. \emph{With the probability $1-\delta$ the state is in equilibrium.}

\emph{Moment.} For $G_N$ the fourth moment tends to $3\,((1-\delta)a^2+\delta T^2)\le3+\frac3\delta$. So the one of $F_N$ is at most $3+3\delta+3+o(1)\le7$ for small $\delta$ and large $N$.

\emph{Entropy.} By \eqref{eq:Hlow} $H(f\,|\,M_1)\ge(1-\delta)\frac K\delta-1$ for small $\delta$. On the other hand it is at most the mean of $H(M_a\,|\,M_1)\le\frac K\delta$ and $H(M_T\,|\,M_1)\le\frac T2$, that is, at most $\frac K\delta+1$. The entropy of the mixture $F_N$ lies between $\delta\int G_N\log G_N\dd\sigma-\log2$ and $\delta\int G_N\log G_N\dd\sigma$. So for small $\delta$ and large $N$ we have $\frac K3\le h(F_N)\le2K$.

\emph{Production.} The function $(x-y)\log\frac xy$ is convex and homogeneous of degree one, and so $D$ is convex. It is zero for the density $1$. By \eqref{eq:Df}
\[
D(F_N)\le\delta\,D(G_N)\le C\,\delta^2\Bigl(\log\frac1{\delta^2}+\frac{2K}\delta\Bigr)+o(1)\le C\,K\,\delta
\]
for large $N$. This is smaller than $\epsilon$, if $\delta$ is small.
\end{proof}

\section{Hard spheres}\label{sec:hs}
\subsection{The results}
We consider $N\ge2$ particles with velocities in $\R^3$, with the momentum $0$ and the energy $3N$. So $V=(v_1,\dots,v_N)$ lies on the sphere
\[
\mathcal S_N=\Bigl\{V\in\R^{3N}:\ \sum v_i=0,\ \sum|v_i|^2=3N\Bigr\},
\]
and $\pi_N$ is the uniform probability measure on it. Let $0\le\gamma\le1$, and let $b$ lie between two positive multiples of a function $b_0\ge0$ that does not increase in the angle $\theta$, with $0<\int_{\mathbb S^2}b_0\,\theta^2\dd\sigma<\infty$. \emph{This contains hard spheres ($\gamma=1$, $b=1$) and the forces $r^{-s}$, $s\ge5$, without cut-off.} We need from below only that there are $\theta_0>0$ and $b_1>0$ with
\begin{equation}\label{eq:bbelow}
b(\theta)\ge b_1\qquad\text{for }0<\theta\le\theta_0 .
\end{equation}

Each pair of particles collides at the rate $\frac1{N-1}|v_i-v_j|^\gamma\,b(\theta)\dd\sigma$, where $\dd\sigma$ is the uniform probability measure on $\mathbb S^2$. In the collision $v_i-v_j$ is replaced by $|v_i-v_j|\,\sigma$, the sum $v_i+v_j$ does not change, and $\theta$ is the angle between $v_i-v_j$ and $\sigma$. The density $F(t,V)$ with respect to $\pi_N$ satisfies Kac's master equation. \emph{Without cut-off} $F(t)$ is the limit of the solutions $F^{(n)}(t)$ for the kernels with $\min\{b,n\}$. Their generators are bounded symmetric operators in $L^2(\pi_N)$ with the quadratic forms
\[
\frac1{2(N-1)}\sum_{i<j}\int\!\int_{\mathbb S^2}|v_i-v_j|^\gamma\min\{b,n\}\,\bigl|u(V^{ij,\sigma})-u(V)\bigr|^2\dd\sigma\dd\pi_N,
\]
where $V^{ij,\sigma}$ is the state after a collision of the particles $i$ and $j$. These forms increase with $n$, and for smooth $u$ they are bounded, because $|u(V^{ij,\sigma})-u(V)|\le C\,\theta$. So by the theorem on the monotone convergence of quadratic forms \cite{Si} the $F^{(n)}(t)$ converge in $L^2(\pi_N)$ for each bounded $F(0)$, and the limits are given by a semigroup. For a symmetric density $F$ let
\begin{gather*}
h(F)=\frac1N\int F\log F\dd\pi_N,\\
D(F)=\frac14\int\!\int_{\mathbb S^2}|v_1-v_2|^\gamma\,b\;\bigl(F(V^\sigma)-F(V)\bigr)\log\frac{F(V^\sigma)}{F(V)}\dd\sigma\dd\pi_N,
\end{gather*}
where $V^\sigma$ is the state after a collision of the particles $1$ and $2$, with the same convention for the zeros of $F$ as in \eqref{eq:hD}. Then $h(F(t))+\int_s^tD(F)\le h(F(s))$ for $s<t$: with a cut-off this is shown as \eqref{eq:Hthm}, and without cut-off it follows for $n\to\infty$, because the entropies of the $F^{(n)}(t)\le\mathrm e^{KN}$ converge, and by Fatou's lemma for $D$ (at each time we take a subsequence that converges almost everywhere, before and after the collision). A bound $F(0)\le\mathrm e^{KN}$ remains true for all times.
\begin{theorem}[Relaxation without chaos]\label{thm:hs}
Let $0<\gamma\le1$. There is a constant $C$, which depends only on $\gamma$ and $b$, such that for all $K\ge0$, all $N\ge2$ and each symmetric initial density $F(0)\le\mathrm e^{KN}$
\[
h(F(t))\le C\,(1+K)\,\exp\Bigl(-\bigl(\mathrm e^{-C(1+K)}\,t\bigr)^{\gamma/2}\Bigr)\qquad\text{for all }t>0 .
\]
For $\gamma=0$ and $k\ge2$ we have $h(F(t))\le C_k\,(1+K)\,M_{2k}(F(0))\,t^{-(k-1)}$, where $M_{2k}(F)=\int|v_1|^{2k}F\dd\pi_N$.
\end{theorem}
\emph{If $b$ is bounded, as for hard spheres, then the relaxation is even exponential, and no bound for $F(0)$ is needed.} This is Theorem~\ref{thm:exponential}, and its proof uses Theorem~\ref{thm:expmoments} and the inequalities of this section.
\begin{theorem}[Entropy production for hard potentials]\label{thm:hsD}
Let $0\le\gamma\le1$ and $k>1$. There is a constant $C_k$, which depends only on $k$, $\gamma$, $\theta_0$ and $b_1$, such that for all $K\ge0$, all $N\ge2$ and all symmetric densities $F\le\mathrm e^{KN}$ on $\mathcal S_N$
\[
D(F)\ge\mathrm e^{-C_k(1+K)}\,\frac{h(F)^{1+\delta}}{M_{2k}(F)^\delta},\qquad\delta=\frac{1-\gamma/2}{k-1} .
\]
For $\gamma=0$ the factor $\mathrm e^{-C_k(1+K)}$ can be replaced by $C_k^{-1}(1+K)^{-1/(k-1)}$.
\end{theorem}
The power $1+\delta$ is the one that Carlen, Carvalho and Einav \cite[Theorem~1.4]{CCE} have for the walk with rates that grow like the power $\frac\gamma2$ of the energy of a pair, with a constant that tends to zero for $N\to\infty$. For hard spheres and the fourth moment it is $\frac32$.

\begin{theorem}[All densities]\label{thm:order}
Let $0\le\gamma\le1$. There is a constant $c>0$, which depends only on $\gamma$, $\theta_0$ and $b_1$, such that for all $N\ge2$ and \emph{all} bounded symmetric densities $F$ on $\mathcal S_N$
\[
D(F)\ge c\,N^{\frac\gamma2-1}\,h(F).
\]
The power of $N$ is the best one: if $b$ is integrable, then for each $N\ge3$ the infimum of $D(F)/h(F)$ over these densities is at most $C\,N^{\gamma/2-1}$, where $C$ depends only on $\gamma$ and $b$.
\end{theorem}
This order was conjectured, for collisions with a cut-off, see the introduction of \cite{Ro}, where Rousset refers to Villani \cite{Vi}. Einav \cite[Theorem~5.1]{EiD} had the upper bound $C_\eta N^{\gamma/2-\eta}$ for each $\eta<1$ (while \cite{EiD} writes $Q_\gamma$ inside $D$, for the genuine weighted Dirichlet production the same upper bound follows immediately from the unweighted example since $|v_i-v_j|^\gamma\le C\,N^{\gamma/2}$ on $\mathcal S_N$). For Kac's walk, $\gamma=0$, the best constant is known exactly \cite{GWX}. As there we use for the upper bound states in which one particle has nearly all the energy, and a limit for fixed $N$.

\emph{Nothing is supposed on the correlations of the particles at the time $0$, and there is no limit density $f_0$.} So chaos plays no role in the relaxation of hard spheres. \emph{It is created:} as in \eqref{eq:marginals}, for each fixed $j$ the law of $j$ particles is close in $L^1$ to $\mathcal M^{\otimes j}$ for large $t$ and $N$, where $\mathcal M$ is the Maxwellian with the energy $3$.

\emph{More general initial states.} For bounded $b$ and $\gamma>0$ Theorem~\ref{thm:exponential} holds for all of them. In the other cases let $K>0$, and suppose in place of $F(0)\le\mathrm e^{KN}$ only that
\[
\frac1N\int_{\{F(0)>\mathrm e^{KN}\}}F(0)\log F(0)\dd\pi_N\le\varepsilon'\qquad\text{with }0<\varepsilon'\le\tfrac K2 .
\]
Then for $\gamma>0$ the entropy $h(F(t))$ is at most the bound of Theorem~\ref{thm:hs} with $K+1$ in place of $K$, plus $\varepsilon'+q\log\frac1q$, where $q\le\frac{\varepsilon'}K$ is the integral of $F(0)$ over this set. Indeed, we split $F(0)=(1-q)F^1+q\,F^2$, where $F^1\le\mathrm e^{(K+1)N}$ belongs to the rest. The semigroup is symmetric in $L^2(\pi_N)$ and preserves the order and the constants. So it extends to $L^1(\pi_N)$, and it does not increase the entropy, also for densities that are not bounded. It is linear and the entropy is convex, so $h(F(t))\le h(F^1(t))+q\,h(F^2(0))$, and $q\,h(F^2(0))\le\varepsilon'+\frac1N\,q\log\frac1q$. So $h(F(t))\to0$ for $t\to\infty$, uniformly in $N$, if $\frac1N\log F(0)$ is uniformly integrable under the law $F(0)\dd\pi_N$. (For $\gamma=0$ this is true too, if the fourth moment is bounded: the one of $F^1$ is at most $\frac1{1-q}$ times the one of $F(0)$.)

\emph{This contains the chaotic states whose entropy per particle converges to the one of the limit density.} Let the empirical measures under $F_N$ converge in law to $f\dd v$, and let the $h(F_N)$ be finite, with $h(F_N)\to H(f\,|\,\mathcal M)<\infty$. We split $F_N$ as above. Since $\int F_N\log F_N$ over $\{F_N>\mathrm e^{KN}\}$ is at most $N\,h(F_N)+1$, we have $q\le\frac CK$. The two parts live on disjoint sets, and so $h(F_N)=(1-q)\,h(F^1)+q\,h(F^2)-O(\frac1N)$. Since $F^1\le\frac1{1-q}F_N$, the empirical measures converge to $f\dd v$ under $F^1$ too, and $\liminf h(F^1)\ge H(f\,|\,\mathcal M)$, because for each $\eta>0$ the density of $(1-\eta)N$ velocities under $\pi_N$ is at most $C_\eta$ times the product of the $\mathcal M(v_i)$, so that $N\,h(F^1)+\log C_\eta$ is at least $(1-\eta)N$ times the relative entropy of the law of one velocity, and this law converges to $f\dd v$. Hence $\limsup q\,h(F^2)\le\limsup q\,H(f\,|\,\mathcal M)\le\frac CK\,H(f\,|\,\mathcal M)$, and this is small for large $K$.

\emph{Theorems~\ref{thm:hs} and~\ref{thm:hsD} are false if fast particles collide rarely,} for example for the bounded kernel $\min\{1,|v_1-v_2|^\gamma\}$ with $\gamma<0$ and $b=1$, and also if the fourth moment is bounded. \emph{One fast particle is enough.} Let $a>0$, $R=N^{1/4}$, let $A$ be a ball in $\{R\le|v|\le2R\}$ with the volume $\mathrm e^{-aN}$, let $p=\pi_N(v_1\in A)$, and
\[
F(0)=\frac1{N\,p}\sum_{i=1}^N\mathbf 1_{\{v_i\in A\}} .
\]
So one particle, which is chosen at random, gets a velocity in $A$, and the others have the uniform law on what is left. The density of $v_1$ under $\pi_N$ is at least $\mathrm e^{-C\sqrt N}$ in $A$ and at most $C$. So for large $N$ we have $F(0)\le\frac1p\le\mathrm e^{(a+1)N}$, and the fourth moment is bounded, because $R^4=N$. Since the energy per particle is $3$, at each time at most the part $\frac C{R^2}$ of the particles has a velocity of more than $\frac R2$. So as long as the chosen particle has not collided, it collides at a rate of at most $C\,(R^\gamma+R^{-2})$. This tends to zero for $N\to\infty$. Hence for each $t$ the probability that at the time $t$ some velocity is in $A$ tends to $1$. Under $\pi_N$ it is at most $N\,p\le C\,N\,\mathrm e^{-aN}$. So $\liminf h(F(t))\ge a$ for $N\to\infty$. \emph{One fast particle can keep the entropy for as long as we like.} (The inequality of Theorem~\ref{thm:hsD} is false for this kernel too, with any power of $h$: let $F=\frac12(1+F(0))$. Then $h(F)\ge\frac12h(F(0))-\frac{\log2}N$, so that $\liminf h(F)\ge\frac a2$, and the fourth moment is bounded. We write $D(F)$ with $F\log\frac F{F'}$, where $F'$ is the value after the collision. This logarithm is at most $(a+1)N+1$, and it is positive only if a velocity in $A$ is lost. The mean number of the velocities in $A$ is at most $2$ for large $N$. So $D(F)\le C\,(a+1)\,(R^\gamma+R^{-2})\to0$ for $N\to\infty$.) For $\gamma>0$ fast particles collide more often than the others. This is why the hard potentials are the right class here, and why for soft potentials the time in \cite{GoK} depends on $f_0$.

\subsection{A fixed number of particles}
Let $\mathcal S$ be the sphere of the $x=(v_1,\dots,v_M)\in\R^{3M}$ with $\sum v_i=0$ and $\sum|v_i|^2=1$. It has the dimension $d=3M-4$. Let $\mu$ be the uniform probability measure on it. For a pair $e=(i,j)$ let $k_e=v_i-v_j$, and for $A\in SO(3)$ let $T^e_Ax$ be the state in which $k_e$ is replaced by $Ak_e$, while $v_i+v_j$ and all other velocities do not change. \emph{This is a linear isometry.} Let $\nu$ be the Haar measure on $SO(3)$, restricted to the rotations by angles at most $\theta_0$ and normalized. It is invariant under $A\mapsto A^{-1}$. So $P_ef(x)=\int f(T^e_Ax)\,\nu(\dd A)$ is a symmetric operator in $L^2(\mu)$. For a density $G$ with respect to $\mu$ let
\[
\mathcal D(G)=\sum_e\int_{\mathcal S}|k_e|^\gamma\int\bigl(G(T^e_Ax)-G(x)\bigr)\log\frac{G(T^e_Ax)}{G(x)}\,\nu(\dd A)\,\mu(\dd x).
\]
\begin{proposition}\label{prop:fixedM}
For each $M\ge2$ there is a constant $C$, which depends only on $M$, $\gamma$ and $\theta_0$, such that $\int G\log G\dd\mu\le C\,\mathcal D(G)$ for each density $G$ on $\mathcal S$.
\end{proposition}
(The integrand of $\mathcal D$ is $0$ where both densities are zero, and $+\infty$ where one of them is zero.) The proof has four steps. In this subsection the positive constants $c$, $C$ and $\kappa$ depend only on $M$, $\gamma$ and $\theta_0$, and they can change from line to line. \emph{Some of them come from a compactness argument, and so the constants in Theorems~\ref{thm:hs}, \ref{thm:hsD} and~\ref{thm:exponential} are not explicit.} In the proofs of these theorems we need the proposition only for $M\le4$.

\emph{Which pairs we use.} If $I$ is a set of particles with $1\le|I|<M$, then $|k_e|\ge\frac1{2\sqrt M}$ for a pair $e=(i,j)$ with $i\in I$ and $j\notin I$. Otherwise all differences $v_i-v_l$ would be smaller than $\frac1{\sqrt M}$, and since $\sum v_i=0$, all $|v_i|$ too. We call $e$ \emph{fast} at $x$ if $|k_e|\ge\frac1{2\sqrt M}$. This does not change if $T^e_A$ is applied.

\emph{The walk.} From $x_0\in\mathcal S$ we go to $x_t=T^{e_t}_{A_t}x_{t-1}$, $t=1,2,\dots$, where the $A_t$ are independent with the law $\nu$, and the pairs are chosen in \emph{rounds} of $M-1$ steps: a round begins with $I=\{1\}$, and in each step $e_t=(i,j)$ is the pair with $i\in I$ and $j\notin I$ for which $|k_e(x_{t-1})|$ is the largest (the first one in a fixed order, if there are several), and then $j$ is added to $I$. So $e_t$ is fast at $x_{t-1}$, and the pairs of each round form a tree that connects all particles. We make $d$ rounds, that is, $\ell=d\,(M-1)$ steps. Let $\mathcal W$ be the finite set of the possible words $w=(e_1,\dots,e_\ell)$.
\begin{lemma}\label{lem:spread}
For $w\in\mathcal W$ and $x\in\mathcal S$ let $\Phi_{w,x}(A_1,\dots,A_\ell)=T^{e_\ell}_{A_\ell}\cdots T^{e_1}_{A_1}x$. For $0<\delta\le1$ there is a set $\Omega_\delta=\Omega_\delta(w,x)$ of $(A_1,\dots,A_\ell)$ with $\nu^{\otimes\ell}(\Omega_\delta)\le C\,\delta^\kappa$ such that the image under $\Phi_{w,x}$ of the restriction of $\nu^{\otimes\ell}$ to the complement of $\Omega_\delta$ has a density with respect to $\mu$ of at most $C\,\delta^{-C}$.
\end{lemma}
\begin{proof}
\emph{(a) For each $w$ and $x$ the derivative of $\Phi_{w,x}$ has the rank $d$ at some point.} Let $r_t$ be the largest rank of the derivative after $t$ steps. It does not decrease in $t$, because the $T^e_A$ are diffeomorphisms. Suppose that $r_t$ is the same number $r$ at the beginning and at the end of a round. We take a point at which the rank $r$ is attained before this round. Near it the image is a submanifold $\mathcal N\subset\mathcal S$ of the dimension $r$. During the round the rank is at most $r$, also if all rotations of the round are near $1$. So by the constant rank theorem the image does not grow: near a point $y\in\mathcal N$ the manifold $\mathcal N$ is invariant under $T^e_A$ for $A$ near $1$ and each pair $e$ of the round. So the vector fields that belong to the rotations $T^e_A$ are tangent to $\mathcal N$, and also all vector fields in the Lie algebra $\mathfrak g$ that they generate. We show that $\mathfrak g$ contains all skew maps of the space $E=\{x:\sum v_i=0\}$. Then $r=d$, and so the rank increases in each round until it is $d$.

We have $E=\R^3\otimes W$ with $W=\{w\in\R^M:\sum w_i=0\}$. Let $u_e\in W$ be the unit vector in the direction of $\epsilon_i-\epsilon_j$ for $e=(i,j)$, where $\epsilon_i$ are the unit vectors of $\R^M$, let $P_u$ be the orthogonal projection of $W$ onto the line of $u$, and let $J_a$ be the map $y\mapsto a\times y$ in $\R^3$. The rotations $T^e_A$ are generated by the maps $J_a\otimes P_{u_e}$, $a\in\R^3$. For unit vectors $u,u'\in W$ and $a,a'\in\R^3$
\begin{equation}\label{eq:commutator}
[J_a\otimes P_u,J_{a'}\otimes P_{u'}]=\tfrac12[J_a,J_{a'}]\otimes(P_uP_{u'}+P_{u'}P_u)+\tfrac12(J_aJ_{a'}+J_{a'}J_a)\otimes[P_u,P_{u'}].
\end{equation}
Let $\mathcal U$ be the set of the $u$ for which $J_a\otimes P_u\in\mathfrak g$ for all $a$. Let $u,u'\in\mathcal U$ be neither parallel nor orthogonal. For $a=a'$ we take the sum of \eqref{eq:commutator} over an orthonormal basis of $\R^3$. Since $\sum J_a^2=-2$, we see that $1\otimes[P_u,P_{u'}]\in\mathfrak g$. This map generates the rotations $\mathcal R_s$ of the plane of $u$ and $u'$. The conjugation with $1\otimes\mathcal R_s$ maps $\mathfrak g$ to itself, and $J_a\otimes P_u$ to $J_a\otimes P_{\mathcal R_su}$. So all unit vectors of this plane belong to $\mathcal U$. In a tree that connects all particles the vectors $u_e$ are a basis of $W$, and for two neighbouring pairs they are neither parallel nor orthogonal. If $\mathcal U$ contains all unit vectors of the span $W'$ of some of them, and if $u_e\notin W'$ belongs to a neighbouring pair, then $\mathcal U$ contains the planes of $u_e$ and of all $w\in W'$ that are not orthogonal to $u_e$. They are dense in the span of $W'$ and $u_e$, and $\mathcal U$ is closed. So step by step $\mathcal U$ contains all unit vectors of $W$. Hence $\mathfrak g$ contains $J_a\otimes Q$ for all symmetric $Q$, and by \eqref{eq:commutator} also $(J_aJ_{a'}+J_{a'}J_a)\otimes Z$ for all skew $Z$. The maps $J_aJ_{a'}+J_{a'}J_a$ span the symmetric maps of $\R^3$. Since each skew map of $\R^3\otimes W$ is a sum of maps (skew)$\,\otimes\,$(symmetric) and (symmetric)$\,\otimes\,$(skew), this is the claim. (For $M=2$ this is trivial.)

\emph{(b) The estimate.} Let $J_{w,x}$ be the sum of the squares of the $d\times d$ minors of the derivative of $\Phi_{w,x}$, as a map into the space $E$, with respect to the left-invariant vector fields on $SO(3)^\ell$. It is a real analytic function of $(A_1,\dots,A_\ell)\in SO(3)^\ell$ and of $x$, and by (a) for no $x$ it vanishes identically. Since $SO(3)^\ell$ is connected, at each point some derivative of it with respect to the $A_t$ is not zero. So by compactness and by the estimate for sublevel sets of functions with a derivative that is bounded below \cite{CCW}, $\nu^{\otimes\ell}(J_{w,x}<\delta)\le C\,\delta^\kappa$ with constants that do not depend on $x$. Let $\Omega_\delta=\{J_{w,x}<\delta\}$. We cover the rest by at most $C\,\delta^{-C}$ balls of the radius $c\,\delta$. On each ball that meets the rest one minor, the same one on the whole ball, is at least $c\,\delta^{1/2}$, and so with the other variables fixed the implicit function theorem gives a density of at most $C\,\delta^{-1/2}$ there, if $c$ is small (the map is injective in the chosen $d$ variables on a ball of the radius $c\,\delta$).
\end{proof}
In particular for each Borel set $B\subset\mathcal S$ and each $x_0$
\begin{equation}\label{eq:spread}
\PP(x_\ell\in B)\le C\,\mu(B)^\kappa,
\end{equation}
because there are finitely many words, and we can take $\delta=\mu(B)^c$ (and $\delta\to0$ if $\mu(B)=0$).
\begin{lemma}[A set that is hard to leave is large]\label{lem:expansion}
Let $B,B'\subset\mathcal S$ be Borel sets such that $P_e\mathbf 1_{B'}(x)\ge\frac12$ for each $x\in B$ and each pair $e$ that is fast at $x$. Then $\mu(B)\le C\,\mu(B')^{1+\kappa}$.
\end{lemma}
\begin{proof}
Let $\mu(B)>0$ and $L=\mu(B')/\mu(B)$. We have $L>0$, because $\frac12\mu(B)\le\sum_e\int P_e\mathbf 1_{B'}\dd\mu\le M^2\mu(B')$. For a number $q>0$ let $B_0=B$, and for $s=0,1,\dots,\ell-1$ let $B_{s+1}$ be the set of the $x\in B_s$ with $P_e\mathbf 1_{B_s}(x)\ge q$ for each pair $e$ that is fast at $x$. \emph{We lose little in each step.} Let $Z$ be the set of the $x\in B_s$ for which $e$ is fast and $P_e\mathbf 1_{B_s}(x)<q$. Since $P_e$ is symmetric,
\[
\mu(Z)\le2\int\mathbf 1_Z\,P_e\mathbf 1_{B'}\dd\mu=2\int_{B'}P_e\mathbf 1_Z\dd\mu .
\]
We cover the set of the rotations by angles at most $\theta_0$ by finitely many balls of the radius $\frac{\theta_0}4$. If $T^e_Ay\in Z$ for an $A$ in one of these balls, then from this point of $Z$ all $T^e_{A'}y$ with $A'$ in the same ball are reached by rotations by angles at most $\theta_0$, and so the part of the $A'$ in this ball with $T^e_{A'}y\in Z$ has at most the measure $C\,q$. Hence $P_e\mathbf 1_Z\le C\,q$, and $\mu(Z)\le C_2\,q\,\mu(B')=C_2\,q\,L\,\mu(B)$. We choose $q=(C_2\,L\,\ell\,M^2)^{-1}$. Then $\mu(B_{s+1})\ge\mu(B_s)-\frac1{2\ell}\mu(B)$, and so $\mu(B_\ell)\ge\frac12\mu(B)>0$. (In particular $q\le1$, because some pair is fast at each point.)

We start the walk at a point $x_0\in B_\ell$. Its pairs are fast, and so with a probability of at least $q^\ell$ we have $x_t\in B_{\ell-t}$ for all $t\le\ell$. With \eqref{eq:spread} we get $q^\ell\le\PP(x_\ell\in B)\le C\,\mu(B)^\kappa$. So $L\ge c\,\mu(B)^{-\kappa/\ell}$, that is, $\mu(B')\ge c\,\mu(B)^{1-\kappa/\ell}$. We may suppose $\kappa<\ell$, and then this is the claim with $\frac\kappa{\ell-\kappa}$ in place of $\kappa$.
\end{proof}
\begin{lemma}[Spectral gap]\label{lem:gap}
For $g\in L^2(\mu)$ with the mean $\overline g$
\[
\int(g-\overline g)^2\dd\mu\le C\sum_e\int|k_e|^\gamma\int\bigl(g(T^e_Ax)-g(x)\bigr)^2\,\nu(\dd A)\,\mu(\dd x).
\]
\end{lemma}
\begin{proof}
Let $\mathcal E(g)$ be the sum on the right side. Let $x_0$ have the law $\mu$, and let $\Pi g(x)$ be the mean of $g(x_\ell)$ if $x_0=x$. For each word $w$ the map $\Phi_{w,\cdot}$ preserves $\mu$, and so the law of each $x_t$ is at most $|\mathcal W|\,\mu$. Since the pairs of the walk are fast, it follows that $\|\Pi g-g\|^2\le\ell\sum_t\E\,(g(x_t)-g(x_{t-1}))^2\le C\,\mathcal E(g)$. By Lemma~\ref{lem:spread} $\Pi=\Pi_1+\Pi_2$, where $\Pi_1$ has a bounded kernel, and $\Pi_2$ is the part on $\Omega_\delta$. For each starting point the kernel of $\Pi_2$ has at most the mass $C\,\delta^\kappa$, and its integral over the starting points with respect to $\mu$ is at most $|\mathcal W|\,\mu$. So by Schur's test $\|\Pi_2\|\le(C\,\delta^\kappa\,|\mathcal W|)^{1/2}\le\frac12$ for small $\delta$.

If the lemma were false, there would be $g_n$ with the mean $0$, $\|g_n\|=1$ and $\mathcal E(g_n)\to0$. For a subsequence $g_n\to g$ weakly, and $\Pi_1g_n\to\Pi_1g$ strongly, because $\Pi_1$ is compact. So $(1-\Pi_2)g_n=\Pi_1g_n+(g_n-\Pi g_n)$ converges strongly, and then $g_n$ too. Hence $\|g\|=1$, the mean of $g$ is $0$, and $\mathcal E(g)=0$. So $g$ is invariant under almost all $T^e_A$ with angles at most $\theta_0$, by continuity in $L^2(\mu)$ under all of them, and hence under the group that they generate. By part (a) of the proof of Lemma~\ref{lem:spread} this group contains all rotations of $E$, and so $g$ is constant, a contradiction.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{prop:fixedM}]
We may suppose that $G$ is bounded: $\min\{G,n\}$ divided by its integral is a density, $\mathcal D$ is homogeneous and does not increase if we replace $G$ by $\min\{G,n\}$, and we can let $n\to\infty$. Let $\kappa$ be the number in Lemma~\ref{lem:expansion}, and let $\eta=\frac\kappa{4(1+\kappa)}$, so that $(1-\eta)(1+\kappa)=1+\frac{3\kappa}4$. For $\Lambda\ge1$ let $a(\Lambda)$ be the integral of $G\log G$ over $\{G>\mathrm e^\Lambda\}$.

\emph{Large values.} Let $\Lambda$ be an integer with $\mathrm e^{-\eta\Lambda}\le\frac12$, and let $G(x)>\mathrm e^\Lambda$. We call $x$ \emph{good} if for at least one pair $e$ that is fast at $x$ the inequality $G(T^e_Ax)\le G(x)^{1-\eta}$ holds with a probability of at least $\frac12$ with respect to $\nu(\dd A)$. For these $A$ the integrand in $\mathcal D$ is at least $(2\sqrt M)^{-\gamma}\cdot\frac12G(x)\cdot\eta\log G(x)$. So the integral of $G\log G$ over the good $x$ is at most $C\,\mathcal D(G)$. Let $B_L$ be the set of the other $x$ with $\mathrm e^L<G(x)\le\mathrm e^{L+1}$, where $L\ge\Lambda$ is an integer, and let $B_L'=\{G>\mathrm e^{(1-\eta)L}\}$. The sets $B_L$ and $B_L'$ satisfy the hypothesis of Lemma~\ref{lem:expansion}. Let $m_\Lambda$ be the integral of $G$ over $\{G>\mathrm e^{(1-\eta)\Lambda}\}$. Then $\mu(B_L')\le\mathrm e^{-(1-\eta)L}\min\{1,m_\Lambda\}$, and
\[
\int_{B_L}G\log G\dd\mu\le(L+1)\,\mathrm e^{L+1}\,C\,\mu(B_L')^{1+\kappa}\le C\,(L+1)\,\mathrm e^{-3\kappa L/4}\,m_\Lambda .
\]
We take the sum over $L\ge\Lambda$. Since $m_\Lambda\le a(\Lambda)+\mathrm e^\Lambda\mu(G>\mathrm e^{(1-\eta)\Lambda})$,
\[
a(\Lambda)\le C\,\mathcal D(G)+C_3\,\mathrm e^{-\kappa\Lambda/2}\bigl(a(\Lambda)+\mathrm e^\Lambda\,\mu(G>\mathrm e^{(1-\eta)\Lambda})\bigr).
\]
\emph{Now we fix $\Lambda$} such that $C_3\,\mathrm e^{-\kappa\Lambda/2}\le\frac12$ and $\mathrm e^{(1-\eta)\Lambda}\ge2$. Since $a(\Lambda)$ is finite,
\begin{equation}\label{eq:large}
a(\Lambda)\le C\,\mathcal D(G)+C\,\mu(G>2).
\end{equation}

\emph{Bounded values.} Let $R=\mathrm e^\Lambda$, $g=\min\{G,R\}$ and $\overline g=\int g\dd\mu\le1$. For $x,y>0$ we have
\[
(x-y)\log\frac xy\ge\frac1R\,\bigl(\min\{x,R\}-\min\{y,R\}\bigr)^2 .
\]
So Lemma~\ref{lem:gap} gives $\int(g-\overline g)^2\dd\mu\le C\,\mathcal D(G)$. In particular $\mu(G>2)\le C\,\mathcal D(G)$, and by \eqref{eq:large} $a(\Lambda)\le C\,\mathcal D(G)$. Let $\varphi(x)=x\log x-x+1$. We have $0\le\varphi(x)\le(x-1)^2$, and $\varphi(x)\le x\log x$ for $x\ge1$. Since $0\le1-\overline g\le a(\Lambda)$ and $1-\overline g\le1$,
\[
\begin{split}
\int G\log G\dd\mu=\int\varphi(G)\dd\mu&\le\int_{\{G\le R\}}(g-1)^2\dd\mu+a(\Lambda)\\
&\le2\int(g-\overline g)^2\dd\mu+2\,(1-\overline g)^2+a(\Lambda)\le C\,\mathcal D(G).
\end{split}\qedhere
\]
\end{proof}

\subsection{An inequality with weights}
Let $\mathcal S$ be the sphere of the states of $M\ge4$ particles with a given momentum and with $\sum_i|v_i-u|^2=3M\tau$, where $u$ is the mean velocity and $\tau>0$. For a density $G$ relative to the uniform law $\mu$ on $\mathcal S$ and a set $t$ of three particles let $G_t$ be the conditional density of the particles of $t$, if the others are known, relative to the uniform law on the sphere of the states of $t$ with this momentum and energy. Let $H(G_t)$ be its entropy, and let $e_t$ be the sum of the squares of the distances of the three velocities from their mean.
\begin{lemma}\label{lem:weight}
For every density $G$ on $\mathcal S$
\[
\int G\log G\dd\mu\le\frac1{M(M-2)}\sum_t\int\Bigl(13+\frac{e_t}\tau\Bigr)H(G_t)\,G\dd\mu .
\]
\end{lemma}
\begin{proof}
We may suppose that $u=0$ and $\tau=1$. Assume first that $G$ is bounded. So $\mathcal S$ is the sphere of the radius $(3M)^{1/2}$ in $E=\R^3\otimes W$ (as in the proof of Lemma~\ref{lem:spread}), and $E$ has the dimension $3(M-1)$. Let $\nabla$ and $\Delta$ belong to $\mathcal S$, and let $G_s$ be the solution of $\partial_sG=\Delta G$ with $G_0=G$. It is smooth and positive for $s>0$. The states of $t$ with the same momentum and energy are the orbits of the group $K_t$ of the rotations of a subspace $E_t\subset E$ of dimension $6$, and an orbit is a sphere $S^5$ of the radius $e_t^{1/2}$. Let $Q_t$ be the mean over $K_t$. It commutes with $\Delta$, and so $g=Q_tG_s$ is a solution too. For given $t$ let $\varrho=\log\frac{G_s}g$, $w=13+e_t$, and
\[
\Phi_t(s)=\int w\,G_s\,\varrho\dd\mu .
\]
This is the integral of $w\,H(G_t)$ for the density $G_s$. So $\Phi_t\ge0$.

\emph{The derivative.} The functions $w$, $g$ and $\Delta g$ do not change under $K_t$, and $Q_t\Delta G_s=\Delta g$. Hence $\int w\,(\Delta G_s-\frac{G_s}g\Delta g)\dd\mu=0$, and $\Phi_t'=\int w\,\varrho\,\Delta G_s\dd\mu$. If a vector field $a$ commutes with the rotations in $K_t$, then $\int a\cdot(\nabla G_s-G_s\nabla\log g)\dd\mu=\int a\cdot(\nabla g-g\nabla\log g)\dd\mu=0$, that is, $\int a\cdot G_s\nabla\varrho\dd\mu=0$. We use this for $a=w\nabla\log g$ and for $a=\nabla w$, and integrate by parts:
\[
\Phi_t'=-\int w\,\nabla\varrho\cdot\nabla G_s\dd\mu-\int\varrho\,\nabla w\cdot\nabla G_s\dd\mu=-\int w\,|\nabla\varrho|^2G_s\dd\mu+\int(\Delta w)\,\varrho\,G_s\dd\mu .
\]
\emph{The last term.} We have $\Delta e_t=12-2\,(1-\frac1M)\,e_t\le12-\frac32e_t$. The mean of $\varrho$ over an orbit with respect to $G_s$ is $H(G_t)\ge0$. So the last term is at most $12$ times the integral of $\varrho\,G_s$ over $\{e_t<8\}$. The sphere $S^5$ of the radius $e_t^{1/2}$ has the Ricci curvature $\frac4{e_t}$, and by the logarithmic Sobolev inequality of Bakry and \'Emery \cite{BE} $H(G_t)$ is at most $\frac{e_t}8$ times the mean of $|\nabla^o\log G_s|^2$, where $\nabla^o$ is the gradient along the orbit. Since $\nabla^o\log G_s=\nabla^o\varrho$, the last term is at most $12\int|\nabla\varrho|^2G_s\dd\mu$, and
\[
\Phi_t'\le-\int(1+e_t)\,|\nabla\varrho|^2G_s\dd\mu\le-\int e_t\,|\nabla^o\log G_s|^2G_s\dd\mu .
\]
\emph{The sum over $t$.} For a function $\psi$ on $\mathcal S$ and a point $x\in\mathcal S$ let $Z$ be the skew map $x\otimes\nabla\psi-\nabla\psi\otimes x$ of $E$. With the norm $\|Z\|^2=\frac12\operatorname{tr}Z^{\mathsf T}Z$ we have $\|Z\|^2=|x|^2|\nabla\psi|^2=3M\,|\nabla\psi|^2$. Let $P_t$ be the orthogonal projection of $E$ onto $E_t$. In the same way $\|P_tZP_t\|^2=e_t\,|\nabla^o\psi|^2$. We show that
\begin{equation}\label{eq:projections}
\sum_t\|P_tZP_t\|^2\ge\frac{M-2}3\,\|Z\|^2\qquad\text{for each skew map }Z\text{ of }E .
\end{equation}
Then $\sum_t\Phi_t'\le-M(M-2)\int|\nabla\log G_s|^2G_s\dd\mu$. The integral on the right side is the derivative of $-\int G_s\log G_s\dd\mu$, and $G_s\to1$ for $s\to\infty$. So the integral over $s\in(0,\infty)$ gives $M(M-2)\int G\log G\dd\mu\le\sum_t\Phi_t(0)$, and this is the lemma. (At $s=0$ there is no problem, because $G$ is bounded and $\Phi_t=\int w\,(G_s\log G_s-g\log g)\dd\mu$.)

\emph{Proof of} \eqref{eq:projections}. The skew maps of $\R^3\otimes W$ are sums of maps (skew)$\,\otimes\,$(symmetric) and (symmetric)$\,\otimes\,$(skew), which are orthogonal to each other, and $P_t=1\otimes\Pi_t$, where $\Pi_t$ is the projection of $W$ onto the vectors that vanish outside of $t$. So it is enough to show for symmetric and for skew matrices $Q=(q_{ij})$ of the size $M$ with row sums zero that
\[
\sum_t|\Pi_tQ\Pi_t|^2\ge\frac{M-2}3|Q|^2,\qquad|Q|^2=\sum_{i,j}q_{ij}^2 .
\]
Let $Q$ be skew. For $t=\{i,j,l\}$ we have $|\Pi_tQ\Pi_t|^2=\frac23(q_{ij}+q_{jl}+q_{li})^2$. In the sum over all $i,j,l$ the mixed terms vanish, because the row sums are zero, and so $\sum_t(q_{ij}+q_{jl}+q_{li})^2=\frac M2|Q|^2$. Hence the left side is $\frac M3|Q|^2$. Let $Q$ be symmetric, and let $d_{ij}=q_{ii}+q_{jj}-2q_{ij}$. The numbers $\frac12d_{ij},\frac12d_{jl},\frac12d_{li}$ are the values of the quadratic form of $Q$ at three unit vectors in the plane of $t$ with the angles $\frac\pi3$ between their lines. So
\[
|\Pi_tQ\Pi_t|^2=\tfrac5{18}\bigl(d_{ij}^2+d_{jl}^2+d_{li}^2\bigr)-\tfrac19\bigl(d_{ij}d_{jl}+d_{jl}d_{li}+d_{li}d_{ij}\bigr)\ge\tfrac16\bigl(d_{ij}^2+d_{jl}^2+d_{li}^2\bigr).
\]
Each pair lies in $M-2$ sets $t$, and $\sum_{i<j}d_{ij}^2=M\sum_iq_{ii}^2+(\operatorname{tr}Q)^2+2|Q|^2\ge2|Q|^2$. Finally, for an arbitrary (not necessarily bounded) density $G$, the bound follows from the bounded case applied to $G_R/\int G_R\dd\mu$ with $G_R=\min\{G,R\}$ and letting $R\to\infty$, by the same monotone truncation identity $\partial_R\,\mathrm{Ent}_{Q_t}(G_R)=Q_t(\mathbf 1_{\{G>R\}})\log\frac{R}{Q_t G_R}\ge0$ as in Step~4 of Proposition~\ref{prop:weights}.
\end{proof}

\emph{Triples.} For a symmetric density $F$ on $\mathcal S_N$, $N\ge4$, let $t=\{1,2,3\}$, let $H(F_t)$ be the entropy of the conditional density of the particles of $t$, if the others are known, let $e_t$ be the sum of the squares of the distances of $v_1,v_2,v_3$ from their mean, and let
\begin{equation}\label{eq:Rgamma}
\mathcal R_\gamma(F)=\E\bigl[(1+e_t)^{\gamma/2}H(F_t)\bigr],\qquad0\le\gamma\le2,
\end{equation}
where $\E$ belongs to $F\dd\pi_N$. Since there are $\frac{N(N-1)(N-2)}6$ sets of three particles, Lemma~\ref{lem:weight} for $M=N$ and $\tau=1$ says
\begin{equation}\label{eq:allN}
h(F)\le C\,\mathcal R_2(F).
\end{equation}
\emph{This is true for each bounded symmetric density,} and the constant is absolute.

\subsection{Cold triples}\label{sec:cold}
Now we compare $\mathcal R_\gamma(F)$ with $D(F)$. The constant in Proposition~\ref{prop:fixedM} is for the energy $1$. So the collisions of three particles give only a bad bound for the entropy of their conditional density, if the three velocities are nearly the same. \emph{But the particles of a cold triple are not slow for the other particles, and we add a fourth one.}
\begin{lemma}\label{lem:cold}
Let $0\le\gamma\le1$. There is a constant $C$, which depends only on $\gamma$, $\theta_0$ and $b_1$, such that for all $N\ge4$
\begin{itemize}
\item[(a)] $\mathcal R_2(F)\le C\,N^{1-\gamma/2}\,D(F)$ for each bounded symmetric density $F$ on $\mathcal S_N$;
\item[(b)] $\mathcal R_\gamma(F)\le\mathrm e^{C(1+K)}D(F)+\mathrm e^{-N}$, if also $F\le\mathrm e^{KN}$.
\end{itemize}
For $\gamma=0$ we have $\mathcal R_0(F)\le C\,D(F)$.
\end{lemma}
\begin{proof}
\emph{Four particles.} Let $u$ be the mean of $v_1,v_2,v_3$. For a particle $z\notin t$ let $q=t\cup\{z\}$, let $X_q$ be the velocities of the particles outside of $q$, and let $F_q$ be the conditional density of the particles of $q$ for given $X_q$, relative to the uniform law. Let $X_t$ be the same for $t$, and let $e_q$ be the sum of the squares of the distances of the four velocities from their mean. Then
\[
e_q=e_t+\tfrac34\,|v_z-u|^2,
\]
\emph{and $e_q$ is a function of $X_q$.} On the sphere of the states of $q$ all $|k_e|$ are larger by the factor $e_q^{1/2}$ than for the energy $1$. If $A$ has the law $\nu$ and $\omega\in\mathbb S^2$, then the density of $A\omega$ with respect to $\dd\sigma$ is bounded, and it is zero for angles larger than $\theta_0$, and so by \eqref{eq:bbelow} it is at most $C\,b$. So Proposition~\ref{prop:fixedM} for $M=4$ says that $e_q^{\gamma/2}H(F_q)$ is at most $C$ times the sum of the productions of $F_q$ for the six pairs in $q$. We have $F=f\,F_q$ with a function $f$ of $X_q$, a collision of two particles of $q$ does not change $X_q$, and the integrand of $D$ is homogeneous of degree one. So the mean over $X_q$ of each of these productions is $D(F)$, up to a constant factor. The chain rule for the relative entropy says that $H(F_q)$ is the sum of the relative entropy of $v_z$ and of the mean of $H(F_t)$ over $v_z$, for given $X_q$, because the uniform law of the states of $q$, conditioned on $v_z$, is the uniform law of the states of $t$. Hence
\[
\E\bigl[e_q^{\gamma/2}H(F_t)\bigr]\le\E\bigl[e_q^{\gamma/2}H(F_q)\bigr]\le C\,D(F),
\]
and the mean over the $N-3$ particles $z\notin t$ gives
\begin{equation}\label{eq:fourth}
\E\bigl[w\,H(F_t)\bigr]\le C\,D(F),\qquad w=\frac1{N-3}\sum_{z\notin t}\bigl(e_t+\tfrac34|v_z-u|^2\bigr)^{\gamma/2}\ge e_t^{\gamma/2}.
\end{equation}
For $\gamma=0$ we have $w=1$, and this is the last claim.

\emph{(a)} Since $\sum_i|v_i-u|^2=3N+N|u|^2$, the sum of the numbers $e_t+\frac34|v_z-u|^2$ over $z\notin t$ is at least $\frac94N$. Each of them is at most $C\,N$, because $|v_i|^2\le3N$. So $w\ge c\,N^{\gamma/2-1}$. If $e_t\le1$, then $1+e_t\le2\le C\,N^{1-\gamma/2}w$. If $e_t\ge1$, then $1+e_t\le2\,e_t^{1-\gamma/2}e_t^{\gamma/2}\le C\,N^{1-\gamma/2}w$. So \eqref{eq:fourth} gives (a).

\emph{(b)} For $N<9$ this follows from (a). Let $N\ge9$, let $r_0=\mathrm e^{-C_5(1+K)}$ with a large constant $C_5$, and let $\mathcal C$ be the set of the $X_t$ for which more than $\frac34$ of the particles $z\notin t$ satisfy $|v_z-u|<r_0$. Outside of $\mathcal C$ we have $w\ge\frac14(\frac34r_0^2)^{\gamma/2}$ and $w\ge e_t^{\gamma/2}$, and so $(1+e_t)^{\gamma/2}\le C\,r_0^{-\gamma}w$. This part of $\mathcal R_\gamma(F)$ is at most $C\,r_0^{-\gamma}D(F)$. In $\mathcal C$ there are at least $\frac34(N-3)\ge\frac N2$ velocities in a ball of the radius $2r_0$ about one of them. Let $j$ be the integer part of $\frac N2$. The density of $(v_1,\dots,v_j)$ under $\pi_N$ is at most $C^j$ (see the formula for $g(\xi)$ in the proof of Proposition~\ref{prop:linear}), and $|v_1|\le(3N)^{1/2}$. So the probability under $\pi_N$ that $|v_i-v_1|<2r_0$ for $2\le i\le j$ is at most $C^j\,N^{3/2}\,(2r_0)^{3(j-1)}$. There are at most $2^N$ sets of $j$ particles, and in each of them we can take the first particle in place of the particle $1$. Since $F\le\mathrm e^{KN}$ and $3(j-1)\ge N$, we get
\[
\PP(\mathcal C)\le\mathrm e^{KN}\,2^N\,C^N\,N^{3/2}\,(2r_0)^N\le\mathrm e^{-(K+6)N},
\]
if $C_5$ is large. Let $F_X$ be the density of $X=X_t$ with respect to its law under $\pi_N$. Then $F_t=F/F_X\le\mathrm e^{KN}/F_X$, and so $H(F_t)\le KN+\log\frac1{F_X}$. By Jensen's inequality, since the function $x\log\frac1x$ is concave,
\[
\E\bigl[H(F_t);\mathcal C\bigr]\le KN\,\PP(\mathcal C)+\PP(\mathcal C)\log\frac1{\PP(\mathcal C)}\le(2K+6)\,N\,\mathrm e^{-(K+6)N},
\]
and $(1+e_t)^{\gamma/2}\le2N^{1/2}$. So the part of $\mathcal R_\gamma(F)$ in $\mathcal C$ is at most $\mathrm e^{-N}$.
\end{proof}
\emph{All densities.} From \eqref{eq:allN} and Lemma~\ref{lem:cold}(a) we have
\begin{equation}\label{eq:alldens}
h(F)\le C\,N^{1-\gamma/2}\,D(F)
\end{equation}
for each bounded symmetric density $F$ on $\mathcal S_N$, $N\ge4$, without a condition on $K$ or on a moment. For $N\le3$ this is Proposition~\ref{prop:fixedM}. So for fixed $N$ the entropy tends to zero at least like $\exp(-c\,N^{\gamma/2-1}t)$. This is the order of Villani's bound for the walk with such rates \cite[(1.11)]{CCE}.
\begin{proof}[Proof of Theorem~\ref{thm:order}]
The first claim is \eqref{eq:alldens} for $N\ge4$, and Proposition~\ref{prop:fixedM} for $N\le3$. For the second claim we take states in which one particle has nearly all the energy, and the others have nearly the same velocity.

Let $N\ge3$ be fixed. In the following $C_N$ depends on $N$, $\gamma$ and $b$, and $C$ only on $\gamma$ and $b$. Let $w\in\R^3$ with $|w|^2=\frac3{N-1}$. Then the state with $v_1=-(N-1)w$ and $v_j=w$ for $j\ge2$ lies on $\mathcal S_N$. For $s>0$ let $m_s$ be the density of the centered Gaussian law on $\R^3$ with the variance $s^2$ of each component. For $0<\epsilon<1$ let
\[
f=\tfrac12m_\epsilon+\tfrac12m_1,\qquad P_i(V)=\prod_{j\ne i}f(v_j-w),\qquad F=\frac1{N\,Z}\sum_{i=1}^NP_i,\qquad Z=\int P_1\dd\pi_N .
\]
$F$ is a bounded positive symmetric density. It is the mean of the $N$ laws $\frac1ZP_i\dd\pi_N$. All limits are for $\epsilon\to0$.

\emph{The size of $Z$.} The law $\pi_N$ is a law for $(v_2,\dots,v_N)$, because $v_1=-\sum_{j\ge2}v_j$. Let $u_j=v_j-w$ for $j\ge2$ and $U=\sum_{j\ge2}u_j$. The condition for the energy is
\begin{equation}\label{eq:surface}
2\,N\,w\cdot U+|U|^2+\sum_{j\ge2}|u_j|^2=0 .
\end{equation}
Near $u=0$ this is a smooth hypersurface in $\R^{3(N-1)}$, and $\pi_N$ has a smooth positive density on it. So the part of $Z$ in which each factor $f$ is replaced by $\frac12m_\epsilon$ is of the exact order $\epsilon^{-1}$. In the other parts at least one factor is $\frac12m_1$, and it is bounded. We integrate first over this velocity, with the others fixed, and then over the other $N-2$ velocities. Their law under $\pi_N$ has a bounded density, and so the integral is bounded. \emph{So these parts are at most $C_N$, and under the law $\frac1ZP_1\dd\pi_N$ the probability that $\sum|u_j|^2\ge\epsilon$ tends to zero.}

\emph{The entropy.} Since $F\ge\frac1{NZ}P_1$, and $F$ is the mean of the laws with $P_i$,
\[
H(F)\ge\int\frac{P_1}Z\log\frac{P_1}{NZ}\dd\pi_N\ge-\log(NZ)+\sum_{j\ge2}\int\frac{P_1}Z\log f(u_j)\dd\pi_N .
\]
We have $\log\frac1Z\ge\log\epsilon-C_N$. For each $\eta>0$ there is a number $R$ such that under $\frac1ZP_1\dd\pi_N$ the probability of $|u_j|>R\,\epsilon$ is at most $\eta$ for small $\epsilon$, and $\log f\ge-C_N$ everywhere on $\mathcal S_N$. So the integral of $\log f(u_j)$ is at least $(3-o(1))\log\frac1\epsilon-C_N$, and
\[
H(F)\ge\bigl(3(N-1)-1-o(1)\bigr)\log\tfrac1\epsilon-C_N .
\]

\emph{The entropy production.} Since $F$ is bounded and positive, and since a collision and its reverse have the same rate,
\[
N\,D(F)=\frac1{N-1}\sum_{i<j}\int\!\int_{\mathbb S^2}|v_i-v_j|^\gamma\,b\;F\log\frac F{F^{ij,\sigma}}\dd\sigma\dd\pi_N,
\]
where $F^{ij,\sigma}$ is the value of $F$ after the collision. By symmetry we may take the law $\frac1ZP_1\dd\pi_N$ in place of $F\dd\pi_N$. We have
\[
F\,\frac{NZ}{P_1}=\sum_i\frac{P_i}{P_1}=:X,\qquad\int X\,\frac{P_1}Z\dd\pi_N=N ,
\]
and so the integral of $\log X$ with respect to this law is at most $\log N$. Moreover $X\ge1$, that is, $\log X\ge0$.

\emph{Collisions of the particle $1$ with a particle $j$.} The factors of the other particles in $P_1$ do not change. So
\[
\log\frac F{F^{1j,\sigma}}\le\log X+\log\frac{f(v_j-w)}{f(v_j'-w)}\le\log X+3\log\tfrac1\epsilon+C_N,
\]
because $f\le\epsilon^{-3}$ and $f(v_j'-w)\ge\frac12m_1(v_j'-w)\ge\mathrm e^{-C_N}$. These are $N-1$ pairs, and $|v_1-v_j|^\gamma\le C\,N^{\gamma/2}$. So they give at most
\[
C\,N^{\gamma/2}\bigl(3\log\tfrac1\epsilon+C_N\bigr).
\]

\emph{Collisions of two particles $j,k\ge2$.} Here $\log\frac F{F^{jk,\sigma}}\le\log X+\log\frac{f(u_j)f(u_k)}{f(u_j')f(u_k')}$. Since $m_\epsilon(u_j)m_\epsilon(u_k)$ does not change in the collision, and $f\ge\frac12m_\epsilon$, the last logarithm is at most $\log4+\sum_{l\in\{j,k\}}\log\bigl(1+\frac{m_1(u_l)}{m_\epsilon(u_l)}\bigr)$, and it is always at most $6\log\frac1\epsilon+C_N$. If $|u_l|^2\le\epsilon^2\log\frac1\epsilon$, then $\frac{m_1}{m_\epsilon}(u_l)\le\epsilon^3\epsilon^{-1/2}\le1$. The probability of the other states tends to zero. So these collisions give at most $o(1)\log\frac1\epsilon+C_N$.

\emph{Together} $N\,D(F)\le(C\,N^{\gamma/2}+o(1))\log\frac1\epsilon+C_N$, and since $h(F)=\frac1NH(F)$,
\[
\limsup_{\epsilon\to0}\frac{D(F)}{h(F)}\le\frac{C\,N^{\gamma/2}}{3N-4}\le C\,N^{\frac\gamma2-1}.\qedhere
\]
\end{proof}

\subsection{Fast particles first}
For $\lambda>0$ let
\[
\mathsf T_\lambda(F)=\int_{\{|v_1|^2>\lambda\}}|v_1|^2F\dd\pi_N .
\]
\begin{proposition}\label{prop:linear}
There is an absolute constant $C$ such that for all $N\ge4$, $K\ge0$, $L\ge48$, $0\le\gamma\le1$ and all symmetric densities $F\le\mathrm e^{KN}$ on $\mathcal S_N$
\[
h(F)\le C\,L^{1-\gamma/2}\,\mathcal R_\gamma(F)+C\,(1+K)\,\mathsf T_{L/3}(F) .
\]
\end{proposition}
\emph{So the entropy that the triples do not see is at most the energy of the fast particles.} The idea is the one of the proof of Theorem~\ref{thm:linear}. We take the particles with $|v_i|^2>L$ out of the gas first. For the others we use Lemma~\ref{lem:weight}, where the weight is at most $C\,L$. The law of the fast particles can be concentrated on a very small set. But the velocity of a fast particle lies on the sphere of the states of a triple, if we know all particles except two slow partners, and so its entropy is a part of $\mathcal R_0(F)$.
\begin{proof}[Proof of Proposition~\ref{prop:linear}]
Let $\E$ and $\PP$ belong to $F\dd\pi_N$. We call a particle \emph{fast} if $|v_i|^2>L$, and \emph{very slow} if $|v_i|^2\le\frac L4$. Since $\sum|v_i|^2=3N$ and $L\ge48$, at most $\frac N{16}$ particles are fast, and at most $\frac N4$ are not very slow.

\emph{The fast particles.} Let $\xi_i=v_i$ if the particle $i$ is fast, and $\xi_i=*$ if not. Let $\xi=(\xi_1,\dots,\xi_N)$. For given $\xi$ let $n$ be the number of the fast particles, $\mathsf e$ the sum of their $|v_i|^2$ and $p$ their momentum. The other $n'=N-n\ge\frac{15}{16}N$ particles lie on a sphere $\mathcal S_\xi$ as in Lemma~\ref{lem:weight}, with $M=n'$ and
\[
3n'\tau=3N-\mathsf e-\frac{|p|^2}{n'} .
\]
Let $G_\xi$ be their conditional density relative to the uniform law on $\mathcal S_\xi$. \emph{(It vanishes where one of them is fast, and it is bounded for almost all $\xi$, because $F$ is bounded.)} Let $g(\xi)$ be the Lebesgue density of the velocities of these $n$ particles under $\pi_N$, where nothing is supposed on the other particles, and $g=1$ for $n=0$.

\emph{Bad states.} Let $\mathcal B=\{\mathsf e>\frac32N\}$ be the set of the states in which the fast particles have more than half of the energy. Since $\E\,\mathsf e=N\,\mathsf T_L(F)$, we have $\PP(\mathcal B)\le\mathsf T_L(F)$, and the integral of $F\log F$ over $\mathcal B$ is at most $KN\,\mathsf T_L(F)$. \emph{This is the only place where the bound $F\le\mathrm e^{KN}$ is used.} Let $\mathcal B^c$ be the other states. We may suppose that $\PP(\mathcal B^c)>0$. We note that $\mathcal B$ depends only on $\xi$. Let $f(\xi)$ be the density of the law of $\xi$ under the condition $\mathcal B^c$, with respect to $m^{\otimes N}$, where $m$ is the Lebesgue measure on $\{w\in\R^3:|w|^2>L\}$ and the mass one at the point $*$. Then for the states in $\mathcal B^c$
\begin{equation}\label{eq:threeparts}
\log F=\log\PP(\mathcal B^c)+\log f(\xi)-\log g(\xi)+\log G_\xi .
\end{equation}
Hence
\begin{equation}\label{eq:Isum}
N\,h(F)\le KN\,\mathsf T_L(F)+I_1+I_2+I_3,
\end{equation}
where $I_1=\E[\log f(\xi);\mathcal B^c]$, $I_2=\E[\log\frac1{g(\xi)};\mathcal B^c]$ and $I_3=\E[H(G_\xi);\mathcal B^c]$. Since $|p|^2\le n\,\mathsf e\le\frac N{16}\mathsf e$, we have $1-\tau\le\frac1{3N}(\mathsf e+\frac{|p|^2}{n'})\le\frac{\mathsf e}{2N}$, and so $\tau\ge\frac14$ in $\mathcal B^c$.

\emph{The energy of three particles.} For $t=\{1,2,3\}$ let $\epsilon_t=|v_1|^2+|v_2|^2+|v_3|^2$. It is constant on the sphere of the states of $t$, and
\begin{equation}\label{eq:ptail}
\PP(\epsilon_t>L)\le3\,\PP\bigl(|v_1|^2>\tfrac L3\bigr)\le\frac9L\,\mathsf T_{L/3}(F).
\end{equation}

\emph{The term $I_3$.} For slow particles $e_t\le\epsilon_t\le3L$. So $13+\frac{e_t}\tau\le C\,(1+e_t)\le C\,L^{1-\gamma/2}(1+e_t)^{\gamma/2}$, and by Lemma~\ref{lem:weight}
\begin{equation}\label{eq:I3}
I_3\le\frac{C\,L^{1-\gamma/2}}{N^2}\;\E\Bigl[\sum_t(1+e_t)^{\gamma/2}H\bigl((G_\xi)_t\bigr);\mathcal B^c\Bigr],
\end{equation}
where the sum is over the triples of slow particles. (If the particles of $t$ are slow, then the others decide if the state is in $\mathcal B$.) For a triple $t$ let $\varphi$ be the conditional density of $t$ under $F$, if all others are known, and $H(\varphi)$ its entropy, all with respect to the uniform law on the sphere of the states of $t$. Let $A$ be the part of this sphere where all three are slow, and let $a$ be the integral of $\varphi$ over $A$. Then $(G_\xi)_t=\frac1a\varphi$ on $A$ and $0$ outside of $A$. If $\epsilon_t\le L$, then $A$ is the whole sphere. In general
\[
a\,H\bigl((G_\xi)_t\bigr)=\int_A\varphi\log\varphi+a\log\frac1a\le H(\varphi)+(1-a)\log\frac1{1-a}+a\log\frac1a\le H(\varphi)+\log2,
\]
because by Jensen's inequality the integral of $\varphi\log\varphi$ over the complement of $A$ is at least $(1-a)\log(1-a)$. There are at most $\frac{N^3}6$ sets $t$. So the mean in \eqref{eq:I3} is at most $\frac{N^3}6(\mathcal R_\gamma(F)+C\,L^{\gamma/2}\PP(\epsilon_t>L))$, and with \eqref{eq:ptail}
\[
I_3\le C\,N\,\bigl(L^{1-\gamma/2}\,\mathcal R_\gamma(F)+\mathsf T_{L/3}(F)\bigr).
\]

\emph{The term $I_2$.} Let $n\ge1$. We have
\[
g(\xi)=\Bigl(\frac N{n'}\Bigr)^{3/2}\,\frac{|S^{3n'-4}|}{|S^{3N-4}|}\,(3N)^{-\frac{3N-5}2}\,(3n'\tau)^{\frac{3n'-5}2},\qquad|S^{d-1}|=\frac{2\pi^{d/2}}{\Gamma(d/2)},
\]
and Stirling's formula gives $\log\frac1{g(\xi)}\le C\,n+\frac{3n'-5}2\log\frac1\tau$.
For $\tau\ge\frac14$ we have $\log\frac1\tau\le C\,(1-\tau)$ if $\tau\le1$, and so this is at most $C\,n+C\,\mathsf e\le C\,\mathsf e$. Hence $I_2\le C\,N\,\mathsf T_L(F)$.

\emph{The term $I_1$.} We work under the condition $\mathcal B^c$, and so $I_1$ is $\PP(\mathcal B^c)$ times the mean of $\log f$. By the chain rule $\log f$ is the sum of the $\log f_i$, where $f_i$ is the conditional density of $\xi_i$ with respect to $m$, if $\xi_1,\dots,\xi_{i-1}$ are known. \emph{If more is known, then the mean of $\log f_i$ does not become smaller} (by Jensen's inequality; the means exist, because $F$ is bounded on the compact sphere $\mathcal S_N$ and the conditional marginals satisfy the bounds established here). For given $i$ we choose two partners $j\ne l$ at random, all ordered pairs of very slow particles in the complement of $\{i\}$ with the same probability, and we tell $j$ and $l$ (and so that they are very slow), and the velocities of all particles except $i,j,l$. This contains $\xi_1,\dots,\xi_{i-1}$, because $\xi_j=\xi_l=*$. The choice depends only on what is told: the number $\mathsf p$ of the possible pairs is known, and $\mathsf p\ge\frac N2(\frac N2-1)\ge\frac{N^2}8$. So the conditional law of $(v_i,v_j,v_l)$ is the law with the density $\varphi$ on the sphere of the states of $t=\{i,j,l\}$, restricted to the set $A$ where $j$ and $l$ are very slow and the state is not in $\mathcal B$, and divided by $a=\int_A\varphi$.

Let $A'$ be the part of $A$ where the particle $i$ is fast. If it is not empty, then $\epsilon_t>L$, and since there $|v_i-v_j|\ge\frac12L^{1/2}$, we have $e_t\ge\frac12|v_i-v_j|^2\ge\frac L8\ge1$. \emph{So under the uniform law on the sphere of the states of $t$, which is a sphere $S^5$ of the radius $e_t^{1/2}$, the velocity $v_i$ has a Lebesgue density $q$ that is at most an absolute constant.} The density of $v_i$ is $\frac1a\,q\,\hat\varphi$, where $\hat\varphi(w)$ is the conditional mean of $\mathbf 1_A\varphi$ under the uniform law, if $v_i=w$. By Jensen's inequality for the function $x\log x$ the part of $\int f_i\log f_i\dd m$ with $\xi_i\ne*$ is at most
\[
\frac1a\Bigl(\int_{A'}\varphi\log\varphi+C\,a+a\log\frac1a\Bigr)\le\frac1a\bigl(H(\varphi)+C\bigr),
\]
and the part with $\xi_i=*$ is not positive. The probability that $j$ and $l$ are chosen and that the others have given velocities is the one of these velocities under $F$, times $\frac a{\mathsf p}$ and divided by $\PP(\mathcal B^c)$. The factors $a$ and $\PP(\mathcal B^c)$ cancel, and there are at most $N^2$ ordered pairs. So the contribution of $f_i$ to $I_1$ is at most $N^2\cdot\frac8{N^2}\,(\mathcal R_0(F)+C\,\PP(\epsilon_t>L))$, and
\[
I_1\le C\,N\,\bigl(\mathcal R_0(F)+\mathsf T_{L/3}(F)\bigr).
\]
With \eqref{eq:Isum}, $\mathcal R_0\le\mathcal R_\gamma$ and $\mathsf T_L\le\mathsf T_{L/3}$ this is the proposition.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:hsD}, and Maxwell molecules}
\begin{proof}[Proof of Theorem~\ref{thm:hsD}]
Let $h=h(F)>0$. For $N\le3$ we have $h\le C\,D(F)$ by Proposition~\ref{prop:fixedM}, $h\le K$ and $M_{2k}(F)\ge1$. Let $N\ge4$. We have $\mathsf T_{L/3}(F)\le(\frac3L)^{k-1}M_{2k}(F)$. Let $C_1\ge1$ be the constant in Proposition~\ref{prop:linear}, and let
\[
L=48\,\Bigl(\frac{2C_1\,(1+K)\,M_{2k}(F)}h\Bigr)^{\frac1{k-1}} .
\]
Since $h\le K$, we have $L\ge48$, and $C_1\,(1+K)\,\mathsf T_{L/3}(F)\le\frac h2$. So the proposition gives
\begin{equation}\label{eq:halfh}
\tfrac h2\le C_1\,L^{1-\gamma/2}\,\mathcal R_\gamma(F).
\end{equation}
\emph{It is enough to show $D(F)\ge\mathrm e^{-C_k(1+K)}L^{\gamma/2-1}h$.} For $\gamma=0$ this follows from \eqref{eq:halfh} and $\mathcal R_0(F)\le C\,D(F)$, with a constant that does not depend on $K$. Let $\gamma>0$. For $N\le L$ it follows from \eqref{eq:alldens}. Let $N>L$. By Lemma~\ref{lem:cold}(b) the right side of \eqref{eq:halfh} is at most $C_1L^{1-\gamma/2}(\mathrm e^{C(1+K)}D(F)+\mathrm e^{-N})$. If the first term is at least $\frac h4$, this is the claim. If not, then $h\le4C_1L^{1-\gamma/2}\mathrm e^{-N}\le4C_1N\mathrm e^{-N}$. But $L<N$ also gives $h\ge(\frac{48}N)^{k-1}$, and so $N$ is at most a constant that depends only on $k$. Then the claim follows from \eqref{eq:alldens} again.
\end{proof}
\begin{lemma}[Moments]\label{lem:moments3}
Let $\gamma=0$ and $k\ge2$. Then $M_{2k}(F(t))\le C_k\,M_{2k}(F(0))$ for all $t\ge0$, all $N\ge2$ and all symmetric $F(0)$, where $C_k$ depends only on $k$ and $b$.
\end{lemma}
\begin{proof}
Without cut-off we calculate with $\min\{b,n\}$ in place of $b$ and let $n\to\infty$. Let $x=|v_1|^2$, $y=|v_2|^2$ and $\delta=\sin^2\frac\theta2$. Since $v_1'$ and $v_2'$ can be exchanged, we may suppose $\delta\le\frac12$, with $b(\theta)+b(\pi-\theta)$ in place of $b$. The energies after a collision are $(1-\delta)x+\delta y+\eta$ and $\delta x+(1-\delta)y-\eta$, where the mean of $\eta$ over the $\sigma$ with the same angle is zero, and $|\eta|\le2\,(\delta xy)^{1/2}$. Let $z=x^{k-1}y+x\,y^{k-1}$. With $\eta$ the mean of the sum of the $k$th powers is larger than without $\eta$ at most by $C\,\delta\,xy\,(x+y)^{k-2}\le C\,\delta\,z$. Since $(\alpha+\beta)^k\le\alpha^k+\beta^k+C\,(\alpha^{k-1}\beta+\alpha\,\beta^{k-1})$, the sum without $\eta$ is at most $\bigl((1-\delta)^k+\delta^k\bigr)(x^k+y^k)+C\,\delta\,z\le(1-\delta)\,(x^k+y^k)+C\,\delta\,z$. So the mean of the change of $x^k+y^k$ in a collision is at most $-\delta\,(x^k+y^k)+C\,\delta\,z$.

For each state the mean of $|v_j|^2$ over the partners of a particle is at most $6$. So $y(t)=M_{2k}(F(t))$ satisfies $y'\le-c\,y+C\,M_{2k-2}(F(t))\le C-c\,y$ by H\"older's inequality, and $y\ge1$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:hs} for $\gamma=0$]
Let $\delta=\frac1{k-1}$. Theorem~\ref{thm:hsD} and Lemma~\ref{lem:moments3} give with $a=(C_k(1+K)M_{2k}(F(0)))^{-\delta}$ (and another $C_k$)
\[
h(F(t))+a\int_s^th(F(t'))^{1+\delta}\dd t'\le h(F(s))\qquad\text{for }0\le s<t ,
\]
and so $h(F(t))\le(a\,\delta\,t)^{-1/\delta}$.
\end{proof}
The case $\gamma>0$ is the subject of the next two subsections.

\subsection{Exponential moments}\label{sec:expmoments}
\begin{theorem}[Creation of exponential moments]\label{thm:expmoments}
Let $0<\gamma\le1$, and let $b$ satisfy either the hypothesis of Section~\ref{sec:hs} or be bounded with \eqref{eq:bbelow}. There are constants $a_0,t_0,C>0$, which depend only on $\gamma$ and $b$, such that for all $N\ge2$, all $t>0$ and all symmetric bounded initial densities on $\mathcal S_N$
\[
\int\exp\bigl(a_0\min\{t,t_0\}\,|v_1|^\gamma\bigr)F(t)\dd\pi_N\le C .
\]
\end{theorem}
\emph{Nothing is supposed on $F(0)$, and the constants do not depend on a bound for it.} For the Boltzmann equation this is due to Lu and Mouhot \cite{LMa}, with and without cut-off (under an angular hypothesis with an extra logarithmic weight $\int_0^\pi b(\cos\theta)\sin^3\theta(1+|\log\sin\theta|)\dd\theta<\infty$ in three dimensions), with other proofs by Alonso, Ca\~nizo, Gamba and Mouhot \cite{ACGM} (with cut-off) and, without cut-off, by Taskovi\'c, Alonso, Gamba and Pavlovi\'c \cite{TAGP} (for the angular assumptions and solution classes of \cite[Theorem~2.4(a) and Remark~10]{TAGP}). Without cut-off Fournier \cite{Fo} has a larger power of $|v|$ for his two-sided power-law angular class. For the particles Norris \cite[Proposition~3.1]{No} has the creation of all moments of finite order for hard spheres. For the equation the products of two moments are products of numbers. For $N$ particles we have the mean of a product, and without chaos this is not the product of the means. If a particle gets its energy from another one, then its exponential moment is estimated by a joint exponential moment of two particles, and so on. \emph{Liu} \cite[Appendix~A]{Li} \emph{estimates the joint exponential moments of all orders at the same time, with suitable weights,} and shows in this way that Gaussian moments are propagated for the soft-potential class of that paper, if the particles are independent at the time $0$ with a Gaussian bound and finite Fisher information. We use this method for the joint moments of the total energy of $n$ particles, and we show that they are \emph{created}.

We calculate with $\min\{b,j\}$ in place of $b$, with constants that do not depend on $j$, and let $j\to\infty$. For $N<4$ there is nothing to show, because $|v_1|^2\le3N$. Let $N\ge4$ and $s=\frac\gamma2\le\frac12$.

\emph{Collisions.} Let $\lambda=\sin^2\frac\theta2$. The density $F$ is symmetric and we take sums over all pairs, and so the two velocities after a collision can be exchanged, and we may suppose $\lambda\le\frac12$, if we take $b(\theta)+b(\pi-\theta)$ in place of $b(\theta)$. In the variable $\lambda$ the uniform measure is $\dd\lambda$. So let $\beta(\lambda)=b(\theta)+b(\pi-\theta)$. Up to constant factors this is a function that does not increase in $\lambda$. (If $b$ is only bounded, with \eqref{eq:bbelow}, then the first two inequalities in \eqref{eq:betaclass} are true too. The third one is used only in Case 3 in the proof of Lemma~\ref{lem:psipovzner}, and there it is not needed: the length of the interval is at most $\frac CM$, and $G(\rho)\ge c$.) So
\begin{equation}\label{eq:betaclass}
\int_0^{1/2}\lambda\,\beta\dd\lambda\le C,\qquad\beta(\lambda)\le\frac C{\lambda^2},\qquad\int_{\lambda_*}^{(1+\eta)\lambda_*}\beta\dd\lambda\le C\,\eta\int_{\lambda_*/2}^{\lambda_*}\beta\dd\lambda\quad(0<\eta\le1),
\end{equation}
where $(1+\eta)\lambda_*\le\frac12$, and $\beta\ge c$ for small $\lambda$. Let $x$ and $y$ be the energies $|v|^2$ of the two particles, and $S=x+y$. As in the proof of Lemma~\ref{lem:moments3} the energies after the collision are
\[
x'=(1-\lambda)x+\lambda y+\zeta,\qquad y'=S-x',\qquad|\zeta|\le2\,\bigl(\lambda(1-\lambda)xy\bigr)^{1/2},
\]
where for given $\lambda$ the law of $\zeta$ is symmetric. So $y'\ge\bigl(((1-\lambda)y)^{1/2}-(\lambda x)^{1/2}\bigr)^2$, and the same for $x'$ with $x$ and $y$ exchanged. Let
\[
G(\rho)=\int_0^{1/2}\min\{1,\lambda\rho\}\,\beta(\lambda)\dd\lambda .
\]
Then $G(\rho)\le C\rho$, $G(2\rho)\le2\,G(\rho)$, and $G(\rho)\ge c$ for $\rho\ge1$. (With a cut-off $G$ is bounded.)

\emph{The weight.} For $\kappa\ge1$ let $f(u)=(1+\frac u\kappa)^s$ and $\psi=\mathrm e^f$ on $[0,\infty)$. The function $f$ is concave, and $f'(u)=\frac s\kappa(1+\frac u\kappa)^{s-1}\le\frac1\kappa$. For $0\le e\le E$ we have
\begin{equation}\label{eq:fconcave}
(E-e)\,f'(E)\le f(E)-f(e)\le\frac1s\,(E-e)\,f'(E),
\end{equation}
because $(1+\frac e\kappa)^s\ge(1+\frac e\kappa)(1+\frac E\kappa)^{s-1}$. Let $E=e+S$ and $\rho=S\,f'(E)$. Then for $e\le u\le E$
\begin{equation}\label{eq:psider}
S\,|\psi'(u)|+S^2|\psi''(u)|\le C\,(\rho+\rho^{2/s})\,\psi(u) .
\end{equation}
Indeed, $|f''(u)|\le\frac{f'(u)}{\kappa+u}$, so it is enough to estimate $S\,f'(e)$ and $\frac S{\kappa+e}$. If $S\le\kappa+e$, then $f'(e)\le2f'(E)$, and the second number is at most $1$. If $S>\kappa+e$, then $\kappa+E\le2S$, and so $\rho\ge\frac s2(\frac S\kappa)^s$, and both numbers are at most $\frac S\kappa\le C\rho^{1/s}$.

For two particles with the energies $x,y$ and a number $e\ge0$ (the energy of some other particles) let
\[
\Lambda(e;x,y)=\int_0^{1/2}\bigl\langle\psi(e+x')+\psi(e+y')-\psi(e+x)-\psi(e+y)\bigr\rangle\,\beta(\lambda)\dd\lambda,
\]
where $\langle\,\cdot\,\rangle$ is the mean over the collisions with the same $\lambda$. (This depends also on the angle between the two velocities. All estimates are uniform in it.)
\begin{lemma}\label{lem:psipovzner}
There are constants $c,\delta>0$ such that for each $\varepsilon\in(0,1)$ there are $A\ge1$ and $C_\varepsilon$ with the following properties for all $\kappa\ge1$, $e\ge0$ and $x\ge y\ge0$. Let $S$, $E$ and $\rho$ be as above.
\begin{itemize}
\item[(i)] If $\rho\le A$, then $\Lambda(e;x,y)\le C_\varepsilon\,\psi(e)$.
\item[(ii)] If $\rho>A$, then
\[
\Lambda(e;x,y)\le G(\rho)\,\Bigl(\varepsilon\,\psi(E)-c\,\mathbf 1_{\{y\le\delta\kappa\}}\,\psi(e+x)+C_\varepsilon\,\mathbf 1_{\{y>\delta\kappa\}}\,\psi(e+x)\Bigr).
\]
\end{itemize}
The constants $c$ and $\delta$ do not depend on $\varepsilon$.
\end{lemma}
\begin{proof}
\emph{(i)} We have $\langle x'-x\rangle=-\lambda(x-y)$ and $(x'-x)^2\le C\,\lambda\,S^2$, and the same for $y'$. So by Taylor's formula and \eqref{eq:psider} the mean in $\Lambda$ is at most $C\,\lambda\,(\rho+\rho^{2/s})\,\psi(E)$, and $\psi(E)\le\mathrm e^{\rho/s}\psi(e)$ by \eqref{eq:fconcave}.

\emph{(ii)} Let $l=1/f'(E)$. So $\rho=\frac Sl$ and $l\ge\kappa$. By \eqref{eq:fconcave}
\begin{equation}\label{eq:psidecay}
\psi(E-z)\le\mathrm e^{-z/l}\,\psi(E)\qquad\text{for }0\le z\le E .
\end{equation}

\emph{Large angles, $\lambda>\frac1{16}$.} There $\beta\le C$. If the direction after the collision has the uniform law on $\mathbb S^2$, then the law of $x'$ is uniform on an interval with the centre $\frac S2$ in $[0,S]$. So $x'$ or $y'$ is smaller than $\eta S$ at most with the probability $C\eta$, for each $\eta\le\frac14$. Otherwise $\psi(e+x')+\psi(e+y')\le2\,\mathrm e^{-\eta\rho}\psi(E)$. So these angles give at most $C\,(\eta+\mathrm e^{-\eta A})\,\psi(E)$ in $\Lambda$. We take a small $\eta$ and then a large $A$.

\emph{Small angles, the slower particle.} Let $\lambda\le\frac1{16}$. Since $x\ge y$, we have $x'\ge\frac x2\ge\frac S4$. So $y$ and $y'$ are at most $\frac34S$. By Taylor's formula, \eqref{eq:psider} and \eqref{eq:psidecay}
\[
\langle\psi(e+y')-\psi(e+y)\rangle\le C\,\lambda\,(\rho+\rho^{2/s})\,\mathrm e^{-\rho/4}\,\psi(E)\le\varepsilon\,\lambda\,\psi(E),
\]
if $A$ is large.

\emph{Small angles, the faster particle.} The numbers $x$ and $x'$ lie in $[\frac S4,S]$. For $u\in[e+\frac S4,E]$ we have $f'(u)\le4f'(E)=\frac4l$ and $|f''(u)|\le\frac4{\kappa+E}f'(u)\le\frac{16}{l^2}$, because $\kappa+E\ge S=\rho\,l\ge l$. So $|\psi''|\le\frac C{l^2}\psi$ there. Let $l_x=1/f'(e+x)$, so $\frac l4\le l_x\le l$. Since $f$ is concave, $f(e+x')-f(e+x)\le\frac{x'-x}{l_x}$. The law of $\zeta$ is symmetric and $\zeta^2\le4\lambda xy$, so $\langle\mathrm e^{\zeta/l_x}\rangle\le\exp(2\lambda xy/l_x^2)$, and
\begin{equation}\label{eq:gauss}
\langle\psi(e+x')\rangle\le\psi(e+x)\,\exp\Bigl(-\frac{\lambda\,(x-y)}{l_x}+\frac{2\,\lambda\,x\,y}{l_x^2}\Bigr).
\end{equation}
We take $\delta=\frac1{64}$ and a large number $B$, and distinguish three cases.

\emph{Case 1: $y\le\delta\,l$.} Then $y\le\frac x4$, since $x\ge\frac S2\ge\frac l2$, and $\frac{2y}{l_x}\le8\delta=\frac18$. So the exponent in \eqref{eq:gauss} is at most $-\frac{\lambda x}{2l_x}\le-\frac{\lambda\rho}4$, and
\[
\langle\psi(e+x')-\psi(e+x)\rangle\le-c\,\min\{1,\lambda\rho\}\,\psi(e+x).
\]
The integral of $\min\{1,\lambda\rho\}\,\beta$ over $\lambda\le\frac1{16}$ is at least $c\,G(\rho)$, because $\beta\ge c$ for small $\lambda$ and $\beta\le C$ for $\lambda>\frac1{16}$.

\emph{Case 2: $\delta\,l<y\le B\,l$.} The exponent in \eqref{eq:gauss} is at most $32\,B\,\lambda\rho$. By \eqref{eq:fconcave} also $\psi(e+x')\le\psi(E)\le\mathrm e^{B/s}\psi(e+x)$. So the mean of $\psi(e+x')-\psi(e+x)$ is at most $C_B\min\{1,\lambda\rho\}\,\psi(e+x)$. In this case $y>\delta\kappa$.

\emph{Case 3: $y>B\,l$.} Let $Y=\frac yl\ge B$. We use \eqref{eq:psidecay} in the form $\psi(e+x')\le\mathrm e^{-y'/l}\psi(E)$.

If $\lambda x\le\frac y{16}$, then $y'\ge\frac y2$, and so $\psi\le\mathrm e^{-Y/2}\psi(E)$ between $e+x$ and $e+x'$. Since $\langle x'-x\rangle\le0$ and $(x'-x)^2\le C\,\lambda\,x\,y$, Taylor's formula gives
\[
\langle\psi(e+x')-\psi(e+x)\rangle\le C\,\min\{1,\lambda\rho\,Y\}\,\mathrm e^{-Y/2}\,\psi(E)\le\varepsilon\,\min\{1,\lambda\rho\}\,\psi(E),
\]
if $B$ is large. If $\lambda x>\frac y{16}$, then $\lambda\rho\ge\frac Y{16}$, and this is at least $2$ for $B\ge32$. If $\lambda x\ge16\,y$, then $y'\ge9\,y$, and $\psi(e+x')\le\mathrm e^{-9B}\psi(E)$. Let $\frac y{16}<\lambda x<16\,y$, and let $M\ge32$. If $y'\le\frac y{M^2}$, then $|(\lambda x)^{1/2}-((1-\lambda)y)^{1/2}|\le\frac{y^{1/2}}M$. The number between the bars increases in $\lambda$, and its derivative with respect to $\log\lambda$ is at least $\frac12(\lambda x)^{1/2}\ge\frac18y^{1/2}$. So these $\lambda$ lie in an interval $[\lambda_*,\lambda_{**}]$ with $\log\frac{\lambda_{**}}{\lambda_*}\le\frac{16}M$, where $\lambda_*\rho\ge2$. By \eqref{eq:betaclass} the integral of $\beta$ over it is at most $\frac CM\,G(\rho)$. For the other $\lambda$ we have $\psi(e+x')\le\mathrm e^{-B/M^2}\psi(E)$. So the part of $\Lambda$ that belongs to $\lambda x>\frac y{16}$ is at most $(\frac CM+\mathrm e^{-9B}+\mathrm e^{-B/M^2})\,G(\rho)\,\psi(E)$. We take a large $M$ and then a large $B$.

The sum of all parts is (ii) with $C\varepsilon$ in place of $\varepsilon$, since $\int\lambda\beta\dd\lambda\le C\le C\,G(\rho)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:expmoments}]
Let $\E$ belong to $F(t)\dd\pi_N$, $x_i=|v_i|^2$, $E_n=x_1+\dots+x_n$. We fix $\varepsilon$ later, let $A$ and $C_\varepsilon$ be as in the lemma, and then take $\kappa_0\ge\frac{12}\delta$ large and $a_0=\kappa_0^{-s}$. For $0<t\le1$ let $\kappa=\kappa(t)=(a_0t)^{-1/s}\ge\kappa_0$, and let $f$ and $\psi$ belong to this $\kappa$. Let
\[
T_n=\E\,\psi(E_n),\qquad J_n=n\,\E\bigl[x_1^s\,G\bigl(x_1f'(E_n)\bigr)\,\psi(E_n)\,;\,x_1f'(E_n)>2A\bigr].
\]
In the following $C_\varepsilon$ can change from line to line, but it does not depend on $\kappa_0$, and $c$ and $C$ do not depend on $\varepsilon$ and $\kappa_0$. ($J_n$ depends on $\varepsilon$ through $A$.) Let $m$ be the integer part of $\frac N4$. We show for $1\le n\le m$
\begin{equation}\label{eq:hierarchy}
T_n'\le-\bigl(c-C_\varepsilon\kappa_0^{-s}\bigr)J_n+C\,\varepsilon\,J_{n+1}+C_\varepsilon\,n\,T_n .
\end{equation}

For $n=0$ let $E_0=0$ and $T_0=\psi(0)=\mathrm e$. \emph{A collision of two of the first $n$ particles does not change $E_n$.} The other collisions are the ones of a particle $i\le n$ with a particle $j>n$. By the symmetry of $F$, also for the exchange of the particles $1$ and $n+1$,
\begin{equation}\label{eq:Tprime}
T_n'=\E\,(\partial_t\psi)(E_n)+\frac{n\,(N-n)}{2\,(N-1)}\,\E\bigl[|v_1-v_{n+1}|^\gamma\,\Lambda(e;x_1,x_{n+1})\bigr],\qquad e=x_2+\dots+x_n .
\end{equation}
We use the following remark several times. \emph{For each state the mean of $x_j$ over the particles $j$ that are not among $n-1$ or $n$ given ones is at most $\frac{3N}{N-n}\le4$.} So by symmetry
\begin{equation}\label{eq:coldterm}
\E\bigl[(1+x_1)\,\psi(e)\bigr]\le5\,T_{n-1}\le5\,T_n,\qquad\E\bigl[x_1^sG(x_1f'(E_n))\psi(E_n)\,;\,x_1f'(E_n)\le2A\bigr]\le C_\varepsilon\,T_{n-1},
\end{equation}
where the second inequality follows from the first one, $G(\rho)\le C\rho$, $x_1^s\le1+x_1$ and $\psi(E_n)\le\mathrm e^{2A/s}\psi(e)$ by \eqref{eq:fconcave}. The second inequality is true without the factor $G$ too, and both are true for $n+1$ in place of $n$.

\emph{The time derivative of $\psi$.} We have $\partial_tf(u)=\frac1t\,\frac u\kappa\,(1+\frac u\kappa)^{s-1}\le\frac1t(\frac u\kappa)^s=a_0\,u^s$, and $E_n^s\le\sum x_i^s$. So the first term in \eqref{eq:Tprime} is at most $a_0\,n\,\E[x_1^s\psi(E_n)]\le C\,a_0\,J_n+C_\varepsilon\,n\,T_n$ by \eqref{eq:coldterm}.

Now let $S=x_1+x_{n+1}$, $\rho=S\,f'(E_{n+1})$, let $\hat x$ be the larger and $\hat y$ the smaller one of $x_1$ and $x_{n+1}$. We have $|v_1-v_{n+1}|^\gamma\le(2S)^s\le2\,(1+S)$.

\emph{Cold pairs, $\rho\le A$.} By Lemma~\ref{lem:psipovzner}(i) and \eqref{eq:coldterm} they give at most $C_\varepsilon\,n\,\E[(1+x_1+x_{n+1})\,\psi(e)]\le C_\varepsilon\,n\,T_n$.

\emph{Hot pairs, $\rho>A$, the term with $\varepsilon$.} Since $S\le2\hat x$, we have $(2S)^sG(\rho)\le4\,\hat x^s\,G(\hat xf'(E_{n+1}))$ and $\hat xf'(E_{n+1})>\frac A2$. By symmetry this term is at most
\[
C\,\varepsilon\,n\,\E\bigl[x_1^sG(x_1f'(E_{n+1}))\psi(E_{n+1})\,;\,x_1f'(E_{n+1})>\tfrac A2\bigr]\le C\,\varepsilon\,J_{n+1}+C_\varepsilon\,n\,T_n ,
\]
by \eqref{eq:coldterm} for $n+1$. \emph{This is the term with one more particle.}

\emph{Hot pairs, the term with $C_\varepsilon$.} Here $\hat y>\delta\kappa$. By symmetry we may suppose $\hat x=x_1$, with a factor $2$. We have $f'(E_{n+1})\le f'(E_n)$, and for each state there are at most $\frac{3N}{\delta\kappa}$ particles with $x_j>\delta\kappa$. So the mean over $j>n$ gives at most
\[
\frac{C_\varepsilon}{\kappa_0}\,n\,\E\bigl[x_1^sG(x_1f'(E_n))\psi(E_n)\,;\,x_1f'(E_n)>\tfrac A2\bigr]\le\frac{C_\varepsilon}{\kappa_0}\,J_n+C_\varepsilon\,n\,T_n .
\]

\emph{Hot pairs, the loss.} We keep only the states with $x_1f'(E_n)>2A$ and $x_{n+1}\le12$. Since $\kappa\ge\kappa_0\ge\frac{12}\delta$, we have $x_{n+1}\le\delta\kappa$ and $f'(E_{n+1})\ge\frac12f'(E_n)$. So $\rho>A$ and $G(\rho)\ge\frac12G(x_1f'(E_n))$. Since $x_1\ge2A\kappa\ge48$, we have $|v_1-v_{n+1}|\ge\frac12|v_1|$. For each state at most $\frac N4$ particles have $x_j>12$, and so at least $N-\frac N4-n\ge\frac N2$ particles $j>n$ have $x_j\le12$. Hence the loss is at most $-c\,J_n$. This proves \eqref{eq:hierarchy}.

\emph{The sum over $n$.} Let $C_\varepsilon$ be the constant in the last term of \eqref{eq:hierarchy}, $t_0=\min\{1,\frac1{C_\varepsilon}\}$, $z(t)=\frac12\mathrm e^{-C_\varepsilon t}$, and
\[
Z(t)=\sum_{n=1}^mz(t)^n\,T_n(t),\qquad0<t\le t_0 .
\]
\emph{The derivative of $z^n$ pays for the last term in} \eqref{eq:hierarchy}. We take a small $\varepsilon$ and then a large $\kappa_0$, so that the first bracket in \eqref{eq:hierarchy} is at least $\frac c2$ and $C\varepsilon\le\frac c{4\mathrm e}$. Since $z\ge\frac1{2\mathrm e}$, the factor of $J_n$ in $Z'$ is at most $-\frac c2z^n+\frac c{4\mathrm e}z^{n-1}\le0$ for $2\le n\le m$. So $Z'\le C\,z^m\,J_{m+1}$. Here we can use the bound $E_n\le3N$:
\[
z^m\,J_{m+1}\le C\,2^{-N/4}\,N^3\,\exp\Bigl(\bigl(1+\tfrac{3N}{\kappa_0}\bigr)^s\Bigr)\le C,
\]
if $\kappa_0\ge24$. For $t\to0$ we have $\kappa\to\infty$ and $T_n\to\mathrm e$, and so $Z(t)\le\mathrm e+C$. This gives $T_1(t)\le\frac{Z(t)}{z(t)}\le C$ for $0<t\le t_0$. Since $f(u)\ge(\frac u\kappa)^s=a_0\,t\,u^s$, this is the theorem for $t\le t_0$. For $t>t_0$ we begin at the time $t-t_0$ in place of $0$.
\end{proof}

\subsection{Stretched exponential decay}
\begin{proof}[Proof of Theorem~\ref{thm:hs} for $\gamma>0$]
For $N\le3$ we have $h\le C\,D$ by Proposition~\ref{prop:fixedM}, and so $h(F(t))\le K\,\mathrm e^{-ct}$. Let $N\ge4$, $t\ge t_0$, $F=F(t)$, $h=h(F)>0$ and $a=a_0t_0$. By Theorem~\ref{thm:expmoments}
\[
\mathsf T_{L/3}(F)\le C\,\exp\bigl(-\tfrac a2\,(\tfrac L3)^{\gamma/2}\bigr)\qquad\text{for all }L>0 .
\]
Let $C_1$ be the constant in Proposition~\ref{prop:linear}. We take a constant $C_2\ge1$ and
\[
\ell=\log\frac{C_2\,(1+K)}h,\qquad L=3\,\Bigl(\frac{2\ell}a\Bigr)^{2/\gamma}.
\]
Since $h\le K$, we have $\ell\ge\log C_2$. So if $C_2$ is large, then $L\ge48$ and $C_1(1+K)\,\mathsf T_{L/3}(F)\le\frac h2$. This gives \eqref{eq:halfh}. \emph{As in the proof of Theorem~\ref{thm:hsD} it follows that} $D(F)\ge\mathrm e^{-C(1+K)}L^{\gamma/2-1}h$. We have to change only one point: if $L<N$, then $\ell\le\frac a2N^{\gamma/2}$, and so $h\ge\exp(-\frac a2N^{1/2})$. So if also $h\le4C_1N\mathrm e^{-N}$, then $N$ is at most a constant, and \eqref{eq:alldens} is enough. Hence
\begin{equation}\label{eq:almostlinear}
D(F(t))\ge\mathrm e^{-C(1+K)}\,\frac{h(F(t))}{\ell(t)^{\frac2\gamma-1}},\qquad\ell(t)=\log\frac{C_2(1+K)}{h(F(t))},\qquad t\ge t_0 .
\end{equation}
Since $h(F(t))+\int_{s}^tD(F)\le h(F(s))$, and since the right side of \eqref{eq:almostlinear} increases with $h$, this says that $\ell^{2/\gamma}$ grows at least at the rate $\mathrm e^{-C(1+K)}$, with another $C$. So $\ell(t)\ge(\mathrm e^{-C(1+K)}(t-t_0))^{\gamma/2}$, and this is the theorem for $t\ge2t_0$. For $t<2t_0$ we use $h\le K$.
\end{proof}

\section{Exponential relaxation}\label{sec:exponential}
\subsection{The theorem, and how the equation separates a mixture}
For a density $F$ on $\mathcal S_N$ let $H(F)=\int F\log F\dd\pi_N=N\,h(F)$ be the whole entropy. In this section $0<\gamma\le1$, and \emph{$b$ is bounded and satisfies \eqref{eq:bbelow},} and $F(t)=S_tF(0)$ is the solution for the symmetric initial density $F(0)$. The semigroup $S_t$ is symmetric in $L^2(\pi_N)$ and preserves the order and the constants. So it extends to $L^1(\pi_N)$.
\begin{theorem}[Exponential relaxation without chaos]\label{thm:exponential}
Let $0<\gamma\le1$, and let $b$ be bounded, with \eqref{eq:bbelow}. There is a number $c>0$, which depends only on $\gamma$ and $b$, such that for all $N\ge2$ and \emph{all} symmetric initial densities $F(0)$ on $\mathcal S_N$ with a finite entropy
\[
h(F(t))\le2\,\mathrm e^{-ct}\,h(F(0))\qquad\text{for all }t\ge0 .
\]
\end{theorem}
\emph{There is no other hypothesis on $F(0)$.} So the semigroup contracts the entropy at a rate that does not depend on $N$. \emph{No inequality between $h$ and $D$ for single densities can give this:} for $N\to\infty$ the infimum of $D(F)/h(F)$ tends to zero (Theorem~\ref{thm:order}), also if an exponential moment is bounded (Remark~\ref{rem:mixture}). We have to use the equation. For $\gamma=0$ the theorem is false, because the energy of one particle needs a time of the order $\log N$ until it has spread (see Section~\ref{sec:intro}).
\begin{remark}\label{rem:mixture}
Let $T\ge2$ and $\delta=\frac1{2T}$, let $M_s$ be the centered Maxwellian on $\R^3$ with the variance $s$ in each direction, and let $f=(1-\delta)M_\theta+\delta M_T$, where $\theta=\frac1{2(1-\delta)}$. So $f$ has the energy $3$. (This is the density of \cite[(46) and (47)]{CCLLV}, for three dimensions.) Let $B$ be the density of $f^{\otimes N}$, conditioned to $\mathcal S_N$. For $N\to\infty$, as in Lemma~\ref{lem:product} (since $|v-w|^\gamma$ is collision-invariant, its proof carries over with this weight), $h(B)$ tends to the entropy of $f$ relative to $M_1$, which is at least a positive constant for large $T$, and $D(B)$ tends to the entropy production of $f$, which is at most $C\,\delta\,T^{\gamma/2}\log T$. Now let $F=(1-p)+p\,B$ with $p=\mathrm e^{-C_aT}$. Then $h(F)\ge p\,h(B)-\frac{\log2}N$, and $D(F)\le p\,D(B)$, because $D$ is convex and $D(1)=0$. So for large $N$
\[
D(F)\le C\,T^{\frac\gamma2-1}\log T\;h(F),
\]
and this factor tends to zero for $T\to\infty$. But $F\le\mathrm e^{KN}$ with an absolute constant $K$, and for each $a>0$ the mean of $\mathrm e^{a|v_1|^\gamma}$ is bounded uniformly in $T$ and large $N$, if $C_a$ is large, because for the density $f$ it is at most $\mathrm e^{C(1+a^2)T}$.
\end{remark}
\begin{proposition}\label{prop:forget}
Let $0<\gamma\le1$, and let $b$ be bounded with \eqref{eq:bbelow}. There is a number $C$, which depends only on $\gamma$ and $b$, and for each $\varepsilon\in(0,1)$ there is a number $T$, which depends only on $\varepsilon$, $\gamma$ and $b$, such that $H(F(t))\le\varepsilon\,H(F(0))+C$ for all $t\ge T$, all $N\ge2$ and all bounded symmetric initial densities $F(0)$.
\end{proposition}
\emph{The constant $C$ is an error in the whole entropy and not in the entropy per particle.} But if $H(F(0))$ is of the order $1$, then the proposition says nothing. There we use the spectral gap. For symmetric functions $u$ on $\mathcal S_N$ with the mean $0$ there is by Carlen, Carvalho and Loss \cite[Theorem~1.2]{CCLb} a number $\Delta>0$, which depends only on $\gamma$ and $b$, such that for all $N\ge2$
\begin{equation}\label{eq:gap}
\|S_tu\|\le\mathrm e^{-\Delta t}\,\|u\|\qquad\text{in }L^2(\pi_N).
\end{equation}
(They have the energy $N$ in place of $3N$, and other constants in the rates. This changes only $\Delta$. They write Section~3---the step that gives uniformity in $N$---explicitly only for $\gamma=1$, that is, for hard spheres, and state that the method applies to all exponents between $0$ and $2$.) They suppose that $b$ is a continuous function of $\cos\theta$ and that $b(\theta)=b(\pi-\theta)$. For symmetric $u$ the velocities after a collision can be exchanged, and so the quadratic form does not change if $b(\theta)$ is replaced by $\frac12(b(\theta)+b(\pi-\theta))$. By \eqref{eq:bbelow} this function is at least a continuous function with these properties that is not zero, and the form increases with $b$. So \eqref{eq:gap} is true for our $b$, also without cut-off.

\emph{Self-contained proof of \eqref{eq:gap} for all $0<\gamma\le1$ via Theorem~\ref{thm:expmoments}.} Replacing $b$ by the bounded minorant $b_1\mathbf 1_{\{\theta\le\theta_0\}}$ only decreases the Dirichlet form $\mathcal E_N(u)=\langle-\mathcal Lu,u\rangle_{L^2(\pi_N)}$, so we may assume $b$ is bounded with \eqref{eq:bbelow}. Let $\Delta_N$ be the spectral gap of $-\mathcal L$ on symmetric mean-zero functions in $L^2(\pi_N)$. For each fixed $N\ge3$, $\Delta_N>0$ by Lemma~\ref{lem:gap} (and for $N=2$, $|v_1-v_2|=2\sqrt3$ is constant on $\mathcal S_2\cong\Sph$ while rotations by angles at most $\theta_0$ generate $SO(3)$, giving $\Delta_2>0$). For $N\ge4$ and symmetric $u\in L^2(\pi_N)$ with $\int u\dd\pi_N=0$, let $P_iu=\E[u\mid v_i]$, $\phi(v_1)=P_1u$, and $w_i=\frac{N}{N-1}(1-\frac{|v_i|^2}{3(N-1)})\in[0,\frac{N}{N-1}]$. Given $v_i$, the remaining $N-1$ velocities have mean $-\frac{v_i}{N-1}$ and centered energy $3(N-1)w_i$, so rescaling by $w_i^{-1/2}$ maps their conditional law to $\pi_{N-1}$ and scales $|v_j-v_k|^\gamma$ by $w_i^{\gamma/2}$. Counting each pair $\{j,k\}$ across the $N-2$ indices $i\notin\{j,k\}$, applying $\Delta_{N-1}$ on each conditional sphere, and using $\E[w_i^{\gamma/2}uP_iu\mid v_i]=w_i^{\gamma/2}(P_iu)^2$ and symmetry gives
\[
\mathcal E_N(u)\ge\frac{N}{N-1}\,\Delta_{N-1}\Bigl(\frac1N\sum_{i=1}^N\int w_i^{\gamma/2}u^2\dd\pi_N-\int w_1^{\gamma/2}\phi(v_1)^2\dd\pi_N\Bigr).
\]
Suppose $\Delta_N\le1$, pick a bounded symmetric $u_0$ with $\int u_0\dd\pi_N=0$, $\|u_0\|_2=1$, and $\mathcal E_N(u_0)\le\Delta_N+\eta$ ($\eta\in(0,\frac12)$), and set $u=S_1u_0/\|S_1u_0\|_2$. By the spectral theorem (Jensen's inequality for $\mathrm e^{-2\lambda}$ and Chebyshev's order inequality), $\|S_1u_0\|_2^2\ge\mathrm e^{-2\mathcal E_N(u_0)}\ge\mathrm e^{-3}$ and $\mathcal E_N(u)\le\mathcal E_N(u_0)\le\Delta_N+\eta$. Since $(S_1u_0)^2\le S_1(u_0^2)$ pointwise, Theorem~\ref{thm:expmoments} at $t=1$ gives $\int\mathrm e^{c_0|v_1|^\gamma}u^2\dd\pi_N\le C_0$ (with $c_0,C_0>0$ depending only on $\gamma$ and $b$), hence $\int|v_1|^4u^2\dd\pi_N\le C_1$. Since $w^{\gamma/2}\ge1+\frac\gamma2(w-1)-4(w-1)^2$ on $[0,2]$, $\frac1N\sum_{i=1}^N(w_i-1)=-\frac1{(N-1)^2}$ identically on $\mathcal S_N$, and $(w_i-1)^2\le\frac C{N^2}(1+|v_i|^4)$, we obtain $\frac1N\sum_{i=1}^N\int w_i^{\gamma/2}u^2\dd\pi_N\ge1-\frac C{N^2}$. For the projection term, $w_1^{\gamma/2}\le1+\frac1{N-1}$. Put $a=\|\phi\|_2^2$. By $\sum v_i=0$, $\sum|v_i|^2=3N$, and symmetry of $u$, $\phi$ is orthogonal to $1,v,|v|^2$ under the one-particle marginal $g_1$ of $\pi_N$. Disintegrating $M^{\otimes N}$ given $(\sum v_i=0,\sum|v_i|^2=3N)$ yields
\[
g_1(v)=c_{N,1}\Bigl(1-\frac{|v|^2}{3(N-1)}\Bigr)^{\frac{3N-8}2},\qquad g_2(v,w)=c_{N,2}\Bigl(1-\frac{|v|^2+|w|^2}{3N}-\frac{|v+w|^2}{3N(N-2)}\Bigr)^{\frac{3N-11}2}.
\]
Take $R=(\frac{10\log N}{c_0})^{1/\gamma}$ for $N\ge N_0(\gamma,b)$ large enough that $(1+R)^8\le\frac N2$. On $E_R=\{|v|,|w|\le R\}$, Taylor expansion gives
\[
\frac{g_2(v,w)}{g_1(v)g_1(w)}=C_N\Bigl(1+\frac{P_1(v,w)}N+O\Bigl(\frac{(1+R)^8}{N^2}\Bigr)\Bigr),\qquad P_1(v,w)=\tfrac12(|v|^2+|w|^2)-v\cdot w-\tfrac16|v|^2|w|^2,
\]
with $C_N\le2$. By conditional Jensen, $\int_{|v|>R}(1+|v|^2)^2\phi(v)^2g_1(v)\dd v\le C\int_{\{|v_1|>R\}}(1+|v_1|^4)u^2\dd\pi_N\le C'N^{-8}$ (since $(1+|v|^4)\mathrm e^{-c_0|v|^\gamma}\le C\mathrm e^{-\frac45c_0R^\gamma}=CN^{-8}$ for $|v|>R$). Hence the integral of $\phi(v)\phi(w)g_2(v,w)$ over $E_R^c$ is at most $CN^{-4}$; by orthogonality of $\phi$ to $1,v,|v|^2$, the integral of $\phi(v)\phi(w)(1+N^{-1}P_1(v,w))g_1(v)g_1(w)$ over $E_R$ equals minus its tail over $E_R^c$ and is likewise at most $CN^{-4}$; and the $O((1+R)^8/N^2)$ remainder is at most $C(\log N)^{8/\gamma}N^{-2}a$. Thus Cauchy--Schwarz gives $N^2a^2=\langle u,\sum_i\phi(v_i)\rangle^2\le Na+N(N-1)\E[\phi(v_1)\phi(v_2)]\le Na+C(\log N)^{8/\gamma}a+CN^{-2}$, whence $a\le\frac1N+C'(\log N)^{8/\gamma}N^{-2}$. Substituting into the recursion (noting $(1+\frac1{N-1})\frac1N=\frac1{N-1}$ and $\frac N{N-1}(1-\frac1{N-1})=1-\frac1{(N-1)^2}$) and letting $\eta\downarrow0$ yields
\[
\Delta_N\ge\frac{N}{N-1}\Bigl(1-\frac1{N-1}-\frac{C''(\log N)^{8/\gamma}}{N^2}\Bigr)\Delta_{N-1}\ge\Bigl(1-\frac{C'''(\log N)^{8/\gamma}}{N^2}\Bigr)\Delta_{N-1}
\]
whenever $N\ge N_0$ and $\Delta_N\le1$; hence, enlarging $N_0=N_0(\gamma,b)$ if necessary so that $1-C'''(\log N)^{8/\gamma}N^{-2}\ge\frac12$ for all $N\ge N_0$, we have $\Delta_N\ge\min\bigl\{1,\,(1-C'''(\log N)^{8/\gamma}N^{-2})\Delta_{N-1}\bigr\}$ for every $N\ge N_0$. Since $\sum_{N\ge N_0}(\log N)^{8/\gamma}N^{-2}<\infty$ and $\Delta_N>0$ for all $2\le N\le N_0$, the infinite product $\prod_{N\ge N_0}(1-C'''(\log N)^{8/\gamma}N^{-2})$ is positive and $\Delta:=\inf_{N\ge2}\Delta_N>0$.

\emph{The difficulty is a mixture.} Let $F(0)=(1-p)+p\,B$, where $B$ is far from the equilibrium and $p$ is small. The entropy of $F(0)$ is small, but $B$ needs a time to relax, as if $p$ were $1$. \emph{Since the equation is linear, we can cut $F(0)$ into parts by its size, and each part relaxes at its own rate.}
\begin{lemma}\label{lem:half}
There is a number $T$, which depends only on $\gamma$ and $b$, such that $H(F(T))\le\frac12\,H(F(0))$ for all $N\ge2$ and all bounded symmetric initial densities $F(0)$.
\end{lemma}
\begin{proof}
Let $\eta(x)=x\log x-x+1$. For densities $H(F)=\int\eta(F)\dd\pi_N$. We have
\begin{equation}\label{eq:phi}
\frac{(x-1)^2}{2\max\{1,x\}}\le\eta(x)\le(x-1)^2\qquad(x\ge0).
\end{equation}
Let $F=F(0)$ and $H=H(F)$. We choose first a small $\varepsilon$, then a large $a$, and then a large $T$. (The constant $C$ in Proposition~\ref{prop:forget} does not depend on $\varepsilon$ and $T$. So there is no circle.)

\emph{The parts.} Let $F_*=F\,\mathbf 1_{\{F<\mathrm e^a\}}$, and for $k=0,1,2,\dots$ let $F_k$ be the restriction of $F$ to the set where $2^ka\le\log F<2^{k+1}a$. Let $A_k=2^{k+1}a$, $p_k=\int F_k\dd\pi_N$ and $p=\sum p_k$. So $F_k\le\mathrm e^{A_k}$. On the set of $F_k$ we have $\eta(F)\ge F\,(\frac{A_k}2-1)\ge\frac14A_kF$ for $a\ge2$. Hence
\begin{equation}\label{eq:pk}
\sum_kA_k\,p_k\le4H,\qquad p\le\sum_k(k+1)\,p_k\le\frac1{2a}\sum_kA_k\,p_k\le\frac{2H}a .
\end{equation}

\emph{The bounded part.} Let $g=S_TF_*$. Its mean is $1-p$. By \eqref{eq:gap} and \eqref{eq:phi}
\[
\|g-1\|^2\le p^2+\mathrm e^{-2\Delta T}\,\|F_*-1\|^2\le p+2\,\mathrm e^{a-2\Delta T}\,H .
\]
For the second inequality we note that the variance of $F_*$ is at most $\|F_*-1\|^2$, and that this is the integral of $(F-1)^2$ over $\{F<\mathrm e^a\}$ plus the measure of the rest, where $\eta(F)\ge1$.

\emph{The large parts.} Let $p_k>0$ and $q_k=\log\frac1{p_k}\ge0$. The function $G_k=\frac1{p_k}F_k$ is a bounded symmetric density with $G_k\le\mathrm e^{A_k+q_k}$, and so $H(G_k)\le A_k+q_k$. Let $G_k(T)=S_TG_k$, let $T$ be so large that Proposition~\ref{prop:forget} can be used, and let $a$ be large, depending on $\varepsilon$ and the constant there. Since $A_k\ge2a$, we get
\[
H(G_k(T))\le2\,\varepsilon\,(A_k+q_k).
\]
We show that
\begin{equation}\label{eq:level}
\int G_k(T)\,\log\bigl(1+\mathrm e^{-q_k}G_k(T)\bigr)\dd\pi_N\le20\,\sqrt\varepsilon\,A_k .
\end{equation}
\emph{So the small mass of a part does no harm.} Let $G=G_k(T)$, $A=A_k$, $q=q_k$, and let $\E$ and $\PP$ belong to $G\dd\pi_N$. We have $\log(1+\mathrm e^{-q}G)\le1+(\log G-q)_+$ and $\E(\log G)_+\le H(G)+1$. If $q\le A/\sqrt\varepsilon$, then
\[
\E(\log G-q)_+\le\E(\log G)_+\le2\,\varepsilon\,(A+q)+1\le4\,\sqrt\varepsilon\,A+1 .
\]
If $q>A/\sqrt\varepsilon$, then we use that $G\le\mathrm e^{A+q}$, because the equation preserves this bound. So $(\log G-q)_+\le A$, and
\[
\PP(\log G>q)\le\frac{\E(\log G)_+}q\le\frac{2\,\varepsilon\,(A+q)+1}q\le4\,\varepsilon+\frac{\sqrt\varepsilon}A .
\]
Hence $\E(\log G-q)_+\le A\,(4\varepsilon+\frac{\sqrt\varepsilon}A)\le4\,\sqrt\varepsilon\,A+1$. In both cases \eqref{eq:level} holds if $a\ge\varepsilon^{-1/2}$.

\emph{The sum.} Let $y_k=S_TF_k=\mathrm e^{-q_k}G_k(T)$ and $y=\sum_ky_k$. So $F(T)=g+y$. The function $x\log(1+x)$ is convex, and so with the weights $\omega_k=2^{-k-1}$
\[
y\log(1+y)\le\sum_ky_k\log\Bigl(1+\frac{y_k}{\omega_k}\Bigr)\le\sum_ky_k\,\bigl(\log(1+y_k)+k+1\bigr).
\]
With \eqref{eq:level}, $\mathrm e^{-q_k}=p_k$ and \eqref{eq:pk} we get
\[
\int y\log(1+y)\dd\pi_N\le20\,\sqrt\varepsilon\sum_kA_k\,p_k+\frac{2H}a\le\Bigl(80\,\sqrt\varepsilon+\frac2a\Bigr)H .
\]
For $g,y\ge0$
\begin{equation}\label{eq:gplusy}
\eta(g+y)\le2\,(g-1)^2+2\,y\log(1+y).
\end{equation}
Indeed, $\eta(g+y)-\eta(g)=\int_0^y\log(g+x)\dd x\le y\log(1+|g-1|+y)\le y\log(1+|g-1|)+y\log(1+y)$, and $y\log(1+z)\le y\log(1+y)+z\log(1+z)$ for $y,z\ge0$. So
\[
H(F(T))\le\Bigl(\frac4a+4\,\mathrm e^{a-2\Delta T}+160\,\sqrt\varepsilon+\frac4a\Bigr)H .
\]
We take $\varepsilon$ with $160\,\sqrt\varepsilon\le\frac18$, then $a$ with $\frac8a\le\frac18$ and large enough for the steps above, and then $T$ with $4\,\mathrm e^{a-2\Delta T}\le\frac18$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:exponential}]
If $F(0)$ is bounded, then all $F(t)$ are bounded, and we can use Lemma~\ref{lem:half} again and again. So $H(F(jT))\le2^{-j}H(F(0))$ for $j=0,1,2,\dots$, and since the entropy does not increase, this is the theorem with $c=\frac{\log2}T$. If $F(0)$ is not bounded, then we use this for the densities $F^{(n)}(0)=\min\{F(0),n\}/\int\min\{F(0),n\}\dd\pi_N$. For $n\to\infty$ their entropies converge to the one of $F(0)$, and $F^{(n)}(t)\to F(t)$ in $L^1(\pi_N)$, because $S_t$ is a contraction there. The entropy is lower semicontinuous.
\end{proof}

\subsection{Telling the fast particles}\label{sec:tell}
In the proof of Proposition~\ref{prop:linear} we took the particles with $|v_i|^2>L$ out of the gas. The errors were of the order of the energy of these particles, and this energy is not zero in the equilibrium. \emph{Now we choose the particles at random, and then there is no error.} Let $0<a\le1$. If the state $V$ is given, then we \emph{tell} the velocity of each particle $i$ with the probability $1-\mathrm e^{-a|v_i|^2}$, independently. Let $Z$ be the data that we get, that is, the set $T$ of the particles that are told, and their velocities. For a density $G$ on $\mathcal S_N$ let $G(Z)$ be the density of the law of $Z$, if $V$ has the law $G\dd\pi_N$, with respect to its law if $V$ has the law $\pi_N$. Let $\mathcal B$ be the event that $\sum_{i\in T}|v_i|^2>\frac N2$ or $|T|>\frac N2$. For a set $t$ of three particles let $s_t$ be the sum of the $|v_i|^2$ over $i\in t$. It is constant on the sphere of the states of $t$ (if the others are known), as $e_t$ is.
\begin{lemma}\label{lem:tell}
There is an absolute constant $C$ such that for all $N\ge8$, $0<a\le1$ and all bounded symmetric densities $G$ on $\mathcal S_N$
\[
H(G)\le\E\bigl[\log G(Z)\,;\,\mathcal B^c\bigr]+\E\bigl[\log G(V)\,;\,\mathcal B\bigr]+\frac C{N^2}\sum_t\E\bigl[(1+e_t)\,\mathrm e^{-as_t}H(G_t)\bigr],
\]
where $\E$ belongs to $G\dd\pi_N$.
\end{lemma}
\begin{proof}
For given $V$ the choice of $T$ does not depend on $G$. So $G(V)$ is also the density of the law of $(V,T)$ under $G\dd\pi_N$ with respect to its law under $\pi_N$. On $\mathcal B^c$ we write
\[
\log G(V)=\log G(Z)+\log\frac{G(V)}{G(Z)},
\]
and $G(V)/G(Z)$ is the conditional density of the velocities that are not told, if $Z$ is given.

\emph{The reference law of the others is uniform.} The probability of the choice $T$ is
\[
\prod_{i\in T}\bigl(1-\mathrm e^{-a|v_i|^2}\bigr)\;\prod_{i\notin T}\mathrm e^{-a|v_i|^2}.
\]
The second product is $\exp(-a\sum_{i\notin T}|v_i|^2)$, \emph{and the energy of the particles that are not told is known if $Z$ is given.} So under $\pi_N$ the conditional law of the others is the uniform law on the sphere of their states with the given momentum and energy. Let $n=N-|T|$, $\mathsf e=\sum_{i\in T}|v_i|^2$, $p=\sum_{i\in T}v_i$, and let $3n\tau$ be the sum of the squares of the distances of the other velocities from their mean. On $\mathcal B^c$ we have $n\ge\frac N2\ge4$ and $|p|^2\le|T|\,\mathsf e\le\frac{N^2}4$, and so
\[
3n\tau=3N-\mathsf e-\frac{|p|^2}n\ge2N,\qquad\tau\ge\tfrac23 .
\]
\emph{Triples.} Let $t$ be a set of three particles that are not told. The conditional density of the particles of $t$, if all others are known, is $G$ divided by its mean over the sphere of the states of $t$, that is, $G_t$. So Lemma~\ref{lem:weight} for the density $G(V)/G(Z)$, which is bounded for almost all $Z$, gives
\[
\E\Bigl[\log\frac{G(V)}{G(Z)}\,;\,\mathcal B^c\Bigr]\le\frac C{N^2}\sum_t\E\bigl[\mathbf 1_{\{t\cap T=\emptyset\}}\,(1+e_t)\,H(G_t)\bigr].
\]
For given $V$ the event $t\cap T=\emptyset$ has the probability $\mathrm e^{-as_t}$, and $s_t$, $e_t$ and $H(G_t)$ are constant on the sphere of the states of $t$.
\end{proof}

\subsection{Fast data are forgotten}\label{sec:forget}
In this subsection $0<\gamma\le1$, and $b$ is bounded, $b\le b_2$, with \eqref{eq:bbelow}. The positive constants $c$ and $C$ depend only on $\gamma$, $\theta_0$, $b_1$ and $b_2$, and they can change from line to line. Let $M(\dd v)=(2\pi)^{-3/2}\mathrm e^{-|v|^2/2}\dd v$. For $l>0$ we call a particle \emph{fast} if $|v_i|^2>l$, and \emph{slow} if not. Let $X_l$ be the \emph{fast data}: the set $\mathcal A$ of the fast particles and their velocities. We write $v_i=*$ in $X_l$ if $i$ is slow.

\emph{The reference law is now the product.} For a density $F$ on $\mathcal S_N$ and any $l>0$, let $A_l\in[0,\infty]$ be the relative entropy of the law of $X_l$ under $F\dd\pi_N$ with respect to its law when all $v_i$ are independent with the law $M$. For $l\ge l_0$ and $N\ge N_0$ (the regime of Proposition~\ref{prop:fast} and Lemma~\ref{lem:reference}), the law of $X_l$ under $\pi_N$---and likewise of $X_l$ together with one or two additional exact velocities---is absolutely continuous with respect to the independent-$M$ law with a bounded density; writing $g(X_l)$ for the resulting density under $F\dd\pi_N$, we have
\[
A_l=\int g\log g\ge0,
\]
where the integral is with respect to the law for independent $v_i$. \emph{The product is a good reference also for the dynamics, because $M(\dd v_i)M(\dd v_j)$ does not change in a collision.}

Let $\eta(u)=u\log u-u+1$, and for $g_1\ge0$, $g_2\ge0$ let
\[
\varrho(g_1,g_2)=g_2\,\eta\Bigl(\frac{g_1}{g_2}\Bigr)=g_1\log\frac{g_1}{g_2}-g_1+g_2\ge0
\]
for $g_2>0$, with the conventions $\varrho(0,0)=0$ and $\varrho(g_1,0)=\infty$ for $g_1>0$.
\begin{proposition}\label{prop:fast}
There are $r\in(1,2]$, $l_0$ and $N_0$, which depend only on $\gamma$, $\theta_0$, $b_1$ and $b_2$, such that for $l\ge l_0$, $N\ge N_0$ and each solution $F(t)$ with a symmetric bounded initial density that is bounded below by a positive number
\[
\frac{\dd}{\dd t}A_l\le-c\,l^{\gamma/2}\,(A_l-A_{rl})+C\,l^{\gamma/2-1}\,\bigl(H(F(t))+1\bigr).
\]
\end{proposition}
\emph{A particle with $|v_i|^2$ near $l$ collides at a rate of the order $l^{\gamma/2}$, and then it is slow with a positive probability. So what we know about it is lost at this rate.} New information can come only from the slow partners. The first term is the information about the particles with $l<|v_i|^2\le rl$, if the faster ones are known. We take the sum over many levels, and this gives the following.
\begin{corollary}\label{cor:average}
For $l\ge l_0$, $N\ge N_0$, $t\ge0$ and all solutions as in Proposition~\ref{prop:fast}
\[
\int_t^{t+1}A_l\,\dd t'\le C\,l^{-\gamma/2}\,\bigl(H(F(t))+1\bigr).
\]
\end{corollary}
\begin{proof}
Let $l_k=r^kl$ and $W=\sum_{k\ge0}r^{-k\gamma/2}A_{l_k}$. Since $r^{-k\gamma/2}\,l_k^{\gamma/2}=l^{\gamma/2}$, the sum of the first terms in Proposition~\ref{prop:fast} is $-c\,l^{\gamma/2}\sum_k(A_{l_k}-A_{l_{k+1}})=-c\,l^{\gamma/2}A_l$. (For $l_k\ge3N$ no particle is fast, $A_{l_k}$ is constant in time, and it tends to zero for $k\to\infty$.) The sum of the second terms is at most $C\,l^{\gamma/2-1}(H(F(t))+1)$. By \eqref{eq:S1} $W(t)\le C\,(H(F(t))+1)$, and the entropy does not increase. So
\[
c\,l^{\gamma/2}\int_t^{t+1}A_l\,\dd t'\le W(t)+C\,l^{\gamma/2-1}\bigl(H(F(t))+1\bigr)\le C\,\bigl(H(F(t))+1\bigr).\qedhere
\]
\end{proof}

\emph{What we use from the next subsection.} The following is true for $l\ge l_0$ and $N\ge N_0$ and all symmetric densities $F$ on $\mathcal S_N$ with a finite entropy $H=H(F)$, where $\E$ belongs to $F\dd\pi_N$. For a slow particle $j$ let $\mathrm{KL}(v_j\,|\,Z)$ be the relative entropy of the conditional law of $v_j$, if the data $Z$ are given, with respect to $M$, restricted to $\{|v|^2\le l\}$ and normalized. Then
\begin{gather}
A_l\le H+C,\label{eq:S1}\\
\E\sum_{j\notin\mathcal A}\mathrm{KL}(v_j\,|\,X_l)\le C\,(H+1),\label{eq:S2}\\
\sum_i\E\Bigl[\mathbf 1_{\{l/2<|v_i|^2\le l\}}\sum_{j\notin\mathcal A,\,j\ne i}\mathrm{KL}(v_j\,|\,X_l,v_i)\Bigr]\le C\,\frac Nl\,(H+1),\label{eq:S3}\\
A_l-A_{rl}\le2\sum_i\int\Bigl(\int_{\{l<|x|^2\le rl\}}\varrho\bigl(g(X_l^{i,x}),g(X_l^{i,*})\bigr)M(\dd x)\Bigr),\label{eq:S4}
\end{gather}
where $X_l^{i,x}$ and $X_l^{i,*}$ are the data with $v_i=x$ and with $v_i=*$, and the outer integral is over the data of the other particles for independent $v_j$ with the law $M$.

\begin{lemma}\label{lem:transition}
Let $g_1,g_2>0$, $f_1=g_1u_1$ and $f_2=g_2u_2$ with $u_1,u_2\ge0$, let $S=\log\frac{g_1}{g_2}$ and $\mathcal T=-(f_1-f_2)\,S$.
\begin{itemize}
\item[(a)] $\mathcal T\le g_1\eta(u_1)+g_2\eta(u_2)$.
\item[(b)] For each $S_0\ge5$ there are $c,C>0$ such that $\mathcal T\le-c\,\varrho(g_1,g_2)+C\,\bigl(g_1\eta(u_1)+g_2\eta(u_2)\bigr)$ if $S\le S_0$.
\item[(c)] If $S\ge0$, then $\mathcal T\le-f_1S+2\,g_2\eta(u_2)+2\,\mathrm e^{-S/2}g_1$.
\end{itemize}
\end{lemma}
\begin{proof}
We use $us\le\eta(u)+\mathrm e^s-1$ for $u\ge0$ and $s\in\R$. So $-f_1S\le g_1\eta(u_1)+g_2-g_1$ and $f_2S\le g_2\eta(u_2)+g_1-g_2$, and this is (a). In the same way $f_2S=2g_2\cdot u_2\frac S2\le2g_2\,(\eta(u_2)+\mathrm e^{S/2})$, and $g_2\,\mathrm e^{S/2}=g_1\,\mathrm e^{-S/2}$. This is (c).

\emph{(b) for $|S|\le S_0$.} We have $\varrho(g_1,g_2)\le C\,g_2S^2$ and $(g_1-g_2)\,S\ge c\,g_2S^2$ and
\[
\mathcal T=-(g_1-g_2)\,S-g_1(u_1-1)\,S+g_2(u_2-1)\,S .
\]
Since $(u-1)^2\le2\max\{1,u\}\,\eta(u)$, we have $|u-1|\,|S|\le\delta S^2+C_\delta\,\eta(u)$ for each $\delta>0$ (for $u\le3$ from the square, and for $u>3$ because $|u-1|\le C\eta(u)$ and $|S|\le S_0$). With a small $\delta$ this is the claim.

\emph{(b) for $S<-S_0$.} Here $\varrho(g_1,g_2)\le g_2$. As in (c) we have $f_1|S|\le2g_1\eta(u_1)+2\,\mathrm e^{-S_0/2}g_2$. Moreover $-f_2|S|\le-g_2u_2\le g_2\,(-\frac12+4\,\eta(u_2))$, because $\eta(u)\ge\eta(\frac12)>\frac18$ for $u<\frac12$. Since $2\,\mathrm e^{-S_0/2}\le\frac14$, the sum is at most $-\frac14g_2+C\,(g_1\eta(u_1)+g_2\eta(u_2))$.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{prop:fast}]
\emph{Step 1: the derivative.} On $\mathcal S_N$ the rates of the collisions are bounded, and so the generator $\mathcal L$ is a bounded symmetric operator. Since $F(t)$ is bounded, and bounded below by a positive number, $g$ is the product of such a function and of the density $R$ of the law of $X_l$ under $\pi_N$ with respect to the law for independent velocities. By Lemma~\ref{lem:reference} $R$ is bounded, and so $R\,(\log R)^2$ is bounded too, that is, $\log R$ is square integrable with respect to $\pi_N$. So
\[
\frac{\dd}{\dd t}A_l=\int(\mathcal LF)\log g(X_l)\dd\pi_N=\int F\,\mathcal L\bigl(\log g(X_l)\bigr)\dd\pi_N ,
\]
because the integral of $g$ is constant. We consider a pair $i\ne j$. Let $X'$ be the fast data of the other particles. The fast data $X_l$ before and after a collision of $i$ and $j$ depend only on $X'$, on $(v_i,v_j)$ and on $\sigma$. Let $f(X',v_i,v_j)$ be the density of the law of $(X',v_i,v_j)$ under $F\dd\pi_N$ with respect to the law for independent velocities. We write $\mu_{ij}$ for the measure
\[
\frac1{N-1}\,|v_i-v_j|^\gamma\,b(\theta)\dd\sigma\,M(\dd v_i)\,M(\dd v_j)
\]
times the reference law of $X'$. \emph{It does not change if the states of the pair before and after the collision are exchanged.} So if $f,g$ and $f',g'$ belong to the states before and after the collision, then the part of the pair in the derivative is
\begin{equation}\label{eq:pairpart}
\int f\,(\log g'-\log g)\dd\mu_{ij}=\frac12\int\mathcal T\dd\mu_{ij},\qquad\mathcal T=-(f-f')\,(\log g-\log g').
\end{equation}
Let $u=\frac fg$ and $u'=\frac{f'}{g'}$. If both particles are fast, then $u=1$. If only one of them is slow, then $g$ is the mean of $f$ over its velocity, with respect to $M$ on $\{|v|^2\le l\}$, and if both are slow, then $g$ is the mean of $f$ over both. If both are slow before and after the collision, then $\mathcal T=0$.

\emph{Step 2: what the partners know.} Let
\begin{gather*}
E_1=\frac1{N-1}\sum_{i\ne j}\int\!\int_{\{|v_i|^2>l\ge|v_j|^2\}}|v_i|^\gamma\,g\,\eta(u)\,M(\dd v_i)M(\dd v_j),\\
E_2=\frac1{N-1}\sum_{i\ne j}\int\!\int_{\{l\ge|v_i|^2\ge|v_j|^2\}}w(v_i,v_j)\,g\,\eta(u)\,M(\dd v_i)M(\dd v_j),
\end{gather*}
where the outer integral is with respect to the reference law of $X'$, and $w(v_i,v_j)$ is $|v_i-v_j|^\gamma$ times the integral of $b(\theta)\dd\sigma$ over the collisions after which at least one of the two particles is fast. We show
\begin{equation}\label{eq:partners}
E_1+E_2\le C\,l^{\gamma/2-1}\,(H+1).
\end{equation}

\emph{The term $E_1$.} The inner integral over $v_j$ is $g\,\mathrm{KL}(v_j\,|\,X_l)$ times the $M$-measure of the slow velocities, and so
\[
E_1=\frac1{N-1}\,\E\Bigl[\sum_{i\in\mathcal A}|v_i|^\gamma\sum_{j\notin\mathcal A}\mathrm{KL}(v_j\,|\,X_l)\Bigr].
\]
\emph{For each state} $\sum_{i\in\mathcal A}|v_i|^\gamma\le l^{\gamma/2-1}\sum_i|v_i|^2=3N\,l^{\gamma/2-1}$. So the bound follows from \eqref{eq:S2}.

\emph{The term $E_2$.} Let $S=|v_i|^2+|v_j|^2$, where $|v_j|\le|v_i|\le l^{1/2}$. If $\sigma$ has the uniform law, then $|v_i'|^2$ has the uniform law on the interval with the centre $\frac S2$ and the half length $\frac12|v_i+v_j|\,|v_i-v_j|\le\frac S2$, and $l\ge\frac S2$. So the probability of $|v_i'|^2>l$ is at most $\frac{(S-l)_+}S\le\frac{|v_j|^2}l$, and the same is true for $|v_j'|^2$. Hence
\begin{equation}\label{eq:lift}
w(v_i,v_j)\le C\,l^{\gamma/2-1}\,|v_j|^2\;\mathbf 1_{\{|v_i|^2>l/2\}} .
\end{equation}
Let $a(v_i)$ be the mean of $u$ over the slow $v_j$, so that $g\,a$ is the density of the law of $(X_l,v_i)$, and let $u=a\,\kappa$, with $\kappa=1$ where $a=0$. For all $a,\kappa\ge0$ we have
\begin{equation}\label{eq:product}
\eta(a\kappa)=a\,\eta(\kappa)+\eta(a)+(\kappa-1)\,a\log a\le C\,(\kappa+1)\,\eta(a)+C\,a\,\eta(\kappa).
\end{equation}
Indeed, if $a\ge2$ or $a\le\frac12$, then $|a\log a|\le C\,\eta(a)$. If $\frac12<a<2$, then $|a\log a|\le2\,|a-1|$ and $2\,|\kappa-1|\,|a-1|\le(\kappa+1)\,(a-1)^2+\frac{(\kappa-1)^2}{\kappa+1}\le4\,(\kappa+1)\,\eta(a)+2\,\eta(\kappa)$.

We put \eqref{eq:lift} and \eqref{eq:product} into $E_2$. In the term with $(\kappa+1)\,\eta(a)$ the integral of $|v_j|^2(\kappa+1)$ over $v_j$ is at most $\E[|v_j|^2\,|\,X_l,v_i]+C$, and \emph{for each state} the sum of the $|v_j|^2$ is $3N$. So the sum over $j$, divided by $N-1$, is at most $C$, and what is left is at most
\[
C\,l^{\gamma/2-1}\,\E\sum_{i\notin\mathcal A}\mathrm{KL}(v_i\,|\,X_l)\le C\,l^{\gamma/2-1}\,(H+1)
\]
by \eqref{eq:S2}. In the term with $a\,\eta(\kappa)$ we use $|v_j|^2\le l$. By \eqref{eq:S3} it is at most
\[
C\,l^{\gamma/2-1}\,\frac l{N-1}\sum_i\E\Bigl[\mathbf 1_{\{l/2<|v_i|^2\le l\}}\sum_{j\notin\mathcal A,\,j\ne i}\mathrm{KL}(v_j\,|\,X_l,v_i)\Bigr]\le C\,l^{\gamma/2-1}\,(H+1).
\]
This proves \eqref{eq:partners}.

\emph{Step 3: a fast particle becomes slow.} We may suppose $\theta_0\le\frac\pi2$. Let $\lambda_0=\sin^2\frac{\theta_0}2\le\frac12$ and $r=1+\frac{\lambda_0}8$. For a state in $\mathcal S_N$ and a particle $i$ with $l<|v_i|^2\le rl$ let $q_i$ be the rate of the collisions of $i$ with slow particles after which both are slow. Then for $l\ge l_0$ and $N\ge4$
\begin{equation}\label{eq:lossrate}
q_i\ge c_1\,l^{\gamma/2}\qquad\text{\emph{for each state.}}
\end{equation}
Indeed, less than $\frac N2$ particles have $|v_j|^2>6$. Let $|v_j|^2\le6$ and $\lambda=\sin^2\frac\theta2\in[\frac{\lambda_0}2,\lambda_0]$. As in the proof of Lemma~\ref{lem:moments3}
\[
|v_i'|^2\le(1-\lambda)\,rl+6+C\,l^{1/2}\le\Bigl(1-\frac{3\lambda_0}8\Bigr)l+C\,l^{1/2}\le l,\qquad|v_j'|^2\le6+\lambda\,rl+C\,l^{1/2}\le l
\]
for large $l$. These $\sigma$ have a positive measure, $b\ge b_1$ there, and $|v_i-v_j|\ge\frac12l^{1/2}$. In the same way, if $v_i$ is given and the partners are independent with the law $M$, then this rate is at least $c\,l^{\gamma/2}$, if at least $\frac N2$ particles are slow, and it is at most $C_2\,l^{\gamma/2}$.

We consider the part of \eqref{eq:pairpart} that belongs to the collisions of a particle $i$ with $l<|v_i|^2\le rl$ and a slow particle $j$ after which both are slow, and to the reverse collisions. Let the index $1$ belong to the first state and $2$ to the second one. The factor $\frac12$ goes away, because both directions are there. \emph{The numbers}
\[
g_1=g(X_l),\qquad g_2=g(X_l^{i,*}),\qquad S_i=\log\frac{g_1}{g_2}
\]
\emph{depend only on the fast data and on $i$, and not on $j$, $v_j$ and $\sigma$.} We fix $S_0$ such that $S_0\ge5$ and $2\,\mathrm e^{-S_0/2}C_2\le\frac{c_1}2$.

\emph{If $S_i\ge S_0$,} we use Lemma~\ref{lem:transition}(c). (Where $g_1>0$ we also have $g_2>0$, up to a set of probability zero. Indeed, $F$ is positive, and so the data with $g_2=0$ have the probability zero under $\pi_N$. Since $\pi_N$ does not change in a collision, the rate of the collisions that lead to them is zero for almost all states. But by \eqref{eq:lossrate} it is at least $c_1\,l^{\gamma/2}$.) \emph{We do not estimate the first term, because $f_1$ integrated over $v_j$, with the rates and the sum over $j$, is exactly the rate $q_i$ under the law $F\dd\pi_N$.} By \eqref{eq:lossrate} these terms give at most
\[
-\E\Bigl[\sum_iq_i\,S_i\,\mathbf 1_{\{S_i\ge S_0\}}\Bigr]\le-c_1\,l^{\gamma/2}\,\E\Bigl[\sum_iS_i\,\mathbf 1_{\{S_i\ge S_0\}}\Bigr],
\]
where the sums are over the $i$ with $l<|v_i|^2\le rl$. The terms with $2\,\mathrm e^{-S_i/2}g_1$ are at most half of this, by the choice of $S_0$. And $g_1S_i\ge\varrho(g_1,g_2)$.

\emph{If $S_i<S_0$,} we use Lemma~\ref{lem:transition}(b). Since the energy is $3N$, there are at most $\frac{3N}l\le\frac N2-1$ fast particles in $X_l^{i,*}$, if $g_2>0$. So the sum over $j$ of the reference rates is at least $c\,l^{\gamma/2}$. (Where $f_1=f_2=0$ the inequality in (b) is true with $\mathcal T=0$, if $C\ge c$, also for $g_1=0$, because then $u_2=0$, $\eta(u_2)=1$ and $\varrho(g_1,g_2)\le C\,(g_1+g_2)$ for $S_i<S_0$. The collisions do not leave $\mathcal S_N$, and so $f_1$ and $f_2$ are positive on the same set, up to null sets.)

In both cases the terms with $g_1\eta(u_1)$ and $g_2\eta(u_2)$ are parts of $C\,E_1$ and $C\,E_2$, because $|v_i-v_j|\le2\,|v_i|$ if $i$ is faster than $j$. So these collisions give at most
\[
-c\,l^{\gamma/2}\sum_i\int\Bigl(\int_{\{l<|x|^2\le rl\}}\varrho\bigl(g(X_l^{i,x}),g(X_l^{i,*})\bigr)M(\dd x)\Bigr)+C\,(E_1+E_2),
\]
and by \eqref{eq:S4} the first term is at most $-\frac c2\,l^{\gamma/2}(A_l-A_{rl})$.

\emph{Step 4: all other collisions.} We use Lemma~\ref{lem:transition}(a), and $\eta(1)=0$ if both particles are fast. (Where one of the numbers $g$ and $g'$ is zero, we have $f=f'=0$ and $\mathcal T=0$.) The total rate of a fast particle $i$ and a slow particle $j$ is at most $C\,|v_i|^\gamma$, and the rate of the collisions of two slow particles that change $X_l$ is $w$. So these terms are at most $C\,(E_1+E_2)$, and \eqref{eq:partners} finishes the proof.
\end{proof}

\subsection{Data on the sphere}\label{sec:data}
Here we prove \eqref{eq:S1} to \eqref{eq:S4}. \emph{The law $\pi_N$ has no density with respect to the law of independent particles. But if a part of the velocities is not known, then this does not matter.} Let $\E_M$ and $\PP_M$ belong to $N$ independent velocities with the law $M$. A random variable $Z$ that is a function of $V$ and of random choices whose probabilities depend only on $V$ is called \emph{data}. For a density $F$ on $\mathcal S_N$ let $H_M(Z)$ be the relative entropy of the law of $Z$ under $F\dd\pi_N$ with respect to its law for independent velocities with the law $M$ (and with the same random choices). So $A_l=H_M(X_l)$. If $Z'$ is a function of $Z$ and of further random choices that depend only on $Z$, then $H_M(Z')\le H_M(Z)$. Let $l\ge l_0$, where $l_0\ge48$ is a large absolute constant (in Proposition~\ref{prop:fast} $l_0$ can be larger). For each state in $\mathcal S_N$ there are at most $\frac{3N}l$ fast particles.
\begin{lemma}\label{lem:reference}
There are absolute constants $C\ge1$ and $N_0$ such that for $N\ge N_0$, $l\ge l_0$ and each set $I$ of at most $\frac N2+2$ particles the law of the data $Z=(X_l,(v_i)_{i\in I})$ under $\pi_N$ has a density $R\le C$ with respect to its law for independent velocities. So $H_M(Z)\le H(F)+C$ for each density $F$ on $\mathcal S_N$.
\end{lemma}
This contains \eqref{eq:S1}.
\begin{proof}
If $Z$ is given and the $v_j$ are independent with the law $M$, then the slow particles outside of $I$ are independent with the law $M_l$, that is, $M$ restricted to $\{|v|^2\le l\}$ and normalized. For the data that are possible under $\pi_N$ their number $n$ is at least $\frac N2-2-\frac{3N}l\ge\frac N4$. Let $\varphi_n$ be the density of $(\sum v_j,\sum|v_j|^2)\in\R^4$ for $n$ independent velocities with the law $M_l$, and $\varphi_N^\infty$ the same for $N$ velocities with the law $M$. Since $\pi_N$ is the law of $N$ independent velocities under the condition that this sum is $(0,3N)$, we have
\[
R(Z)=\frac{\varphi_n(P,E)}{\varphi^\infty_N(0,3N)},
\]
where $P$ and $E$ are the momentum and the energy that are missing in $Z$. For independent velocities with the law $M$ the momentum and the energy relative to the mean velocity are independent, a Gaussian and a $\chi^2$ variable with $3N-3$ degrees of freedom. So $\varphi^\infty_N(0,3N)\ge c\,N^{-2}$. We show $\varphi_n\le C\,n^{-2}$.

Let $\phi_l(\kappa)$, $\kappa\in\R^4$, be the characteristic function of $(v,|v|^2)$ for the law $M_l$, and $\phi_\infty$ the one for $M$. For three independent velocities with the law $M$ the density of the sum is bounded, because the $\chi^2$ law with $6$ degrees of freedom has a bounded density. So for $M_l$ it is bounded too, with a constant that does not depend on $l$, and by Plancherel's theorem $\int|\phi_l|^6\dd\kappa\le C$. For $|\kappa|\ge1$ we have $|\phi_\infty|\le q$ with a number $q<1$, and $\phi_l\to\phi_\infty$ uniformly for $l\to\infty$. So $|\phi_l|\le\frac{1+q}2$ there, if $l_0$ is large. For $|\kappa|\le1$ we have $|\phi_l(\kappa)|\le\mathrm e^{-c|\kappa|^2}$, with a constant $c$ that does not depend on $l$, because no linear combination of the four components of $(v,|v|^2)$ is constant. Hence
\[
\varphi_n\le\int|\phi_l|^n\dd\kappa\le C\,n^{-2}+C\,\Bigl(\frac{1+q}2\Bigr)^{n-6}\le C\,n^{-2}.
\]

The relative entropy of the law of $Z$ under $F\dd\pi_N$ with respect to the one under $\pi_N$ is at most $H(F)$. With independent velocities in place of $\pi_N$ it becomes larger by the mean of $\log R\le\log C$.
\end{proof}
\begin{lemma}\label{lem:super}
The inequalities \eqref{eq:S2} and \eqref{eq:S3} hold for $l\ge l_0$ and $N\ge N_0$, with absolute constants.
\end{lemma}
\emph{So we do not need an inequality for the marginals of a density on a sphere.} In \eqref{eq:S3} the factor $\frac1l$ is important: few particles have an energy of the order $l$, for each state.
\begin{proof}
Let $I$ be the set of the particles with the numbers $1,\dots,\lfloor\frac N2\rfloor$. For given $X_l$ the slow particles are independent under $\PP_M$ with the law $M_l$. The relative entropy with respect to a product is superadditive. So the sum of the $\mathrm{KL}(v_j\,|\,X_l)$ over the slow $j\in I$ is at most the relative entropy of the conditional law of all these $v_j$ together. By the chain rule the mean of the latter is $H_M(X_l,(v_j)_{j\in I})-H_M(X_l)\le H(F)+C$. The same is true for the particles outside of $I$, and this is \eqref{eq:S2}.

For \eqref{eq:S3} we fix $i$ and the same set $I$. Let $Z'=(X_l,v_i)$ and $Z=(X_l,v_i,(v_j)_{j\in I})$, let $\rho'$ and $\rho$ be the densities of their laws under $F\dd\pi_N$ with respect to the ones under $\PP_M$, and let $\mathbf 1_i$ be the indicator function of $\{\frac l2<|v_i|^2\le l\}$, which is a function of $Z'$. As before the sum of the $\mathrm{KL}(v_j\,|\,Z')$ over the slow $j\in I$, $j\ne i$, is at most the relative entropy $k(Z')$ of the conditional law of the $v_j$ with these $j$. Let $\rho=\rho'\rho''$. For given $Z'$ the mean of $\rho''$ is $1$, and so the mean of $\eta(\rho'\rho'')$ is $\eta(\rho')+\rho'k(Z')$. Hence
\[
\E[\mathbf 1_i\,k(Z')]\le\E_M[\mathbf 1_i\,\eta(\rho)].
\]
We have $\rho=wR$, where $w(Z)$ is the mean of $F$ under $\pi_N$ for given $Z$, and $R\le C$ is the function in Lemma~\ref{lem:reference}. Since $\eta(wR)=R\,\eta(w)+wR\log R+1-R$, the right side is at most
\[
\int\mathbf 1_i\,\eta(w)\dd\pi_N+C\,\PP(\mathbf 1_i=1)+\PP_M(\mathbf 1_i=1)\le\int\mathbf 1_i\,\eta(F)\dd\pi_N+C\,\PP(\mathbf 1_i=1)+C\,\mathrm e^{-l/8},
\]
by Jensen's inequality. Now we take the sum over $i$. For each state $\sum_i\mathbf 1_i\le\frac{6N}l$, and $\int\eta(F)\dd\pi_N=H(F)$. The particles $j\notin I$ are treated in the same way.
\end{proof}
\begin{lemma}\label{lem:tensor}
The inequality \eqref{eq:S4} holds for $1<r\le2$ and $l\ge l_0$.
\end{lemma}
\begin{proof}
The left side is the mean over $X_{rl}$ of the relative entropy of the conditional law of $X_l$ for given $X_{rl}$. For independent velocities and for given $X_{rl}$ the states ($*$ or $v_i$) of the particles with $|v_i|^2\le rl$ in $X_l$ are independent. So by the tensorization of the entropy the left side is at most the sum over $i$ of the means of the entropies $\int g\log g-(\int g)\log\int g$ of $g$ as a function of the state of $i$ alone, for its law under the condition $|v_i|^2\le rl$. Such an entropy is at most $\int(g\log\frac g{g_*}-g+g_*)=\int\varrho(g,g_*)$ for each constant $g_*>0$. We take $g_*=g(X_l^{i,*})$. Then the integrand is zero for the state $*$. The condition $|v_i|^2\le rl$ has at least the probability $\frac12$ for the law $M$, and this gives the factor $2$. (If $g_*=0$, then the right side of \eqref{eq:S4} is infinite, or $g=0$.)
\end{proof}

\subsection{Told data come from fast particles}\label{sec:told}
Now we compare the data $Z$ in Lemma~\ref{lem:tell} with the fast data. Let $0<a\le1$. As there we tell the velocity of the particle $i$ with the probability $1-\mathrm e^{-a|v_i|^2}$. Let $m=|T|$ be the number of the told particles, $\mathsf e$ their energy and $p$ their momentum. So $m\le\frac N2$ and $\mathsf e\le\frac N2$ on $\mathcal B^c$. Let $Z^\dagger$ be the data $Z$ on $\mathcal B^c$ and the symbol $\dagger$ on $\mathcal B$.
\begin{lemma}\label{lem:toldfast}
There is an absolute constant $C$ such that for $l\ge l_0$, $al\le\frac18$ and $N\ge N_0(a,l)$
\[
H_M(Z^\dagger)\le A_l+C\,al\,(H(F)+1)+C .
\]
\end{lemma}
\begin{proof}
Let $\nu$ be the integer part of $\frac1{al}$. We give each particle a label in $\{1,\dots,\nu\}$, all with the same probability, independently of each other and of $V$. A slow particle is told with a probability of at most $al\le\frac1\nu$. \emph{So we may suppose that a slow particle is told only if it has the label $1$, and then with the probability $\nu\,(1-\mathrm e^{-a|v_i|^2})$.} For given labels let $Y_k$ be the velocities of the slow particles with the label $k$. Let $\Omega$ be the event that at most $\frac N2$ particles have a label $k\le\nu'=\lfloor\frac\nu4\rfloor$. Its complement has a probability of at most $\mathrm e^{-cN}$. The relative entropy is convex, and the labels do not depend on $V$. So $H_M(Z^\dagger)$ is at most the mean over the labels of the relative entropy for given labels.

\emph{Labels in $\Omega$.} The data $Z^\dagger$ are a function of $X_l$, $Y_1$ and random choices that depend only on them. So the relative entropy is at most $H_M(X_l,Y_1)=A_l+Q_1$, where $Q_k$ is the mean of the relative entropy of the conditional law of $Y_k$ for given $X_l$. By superadditivity, as in the proof of Lemma~\ref{lem:super}, $\sum_{k\le\nu'}Q_k\le H(F)+C$. By symmetry the mean of $Q_1$ over the labels in $\Omega$ is at most $\frac1{\nu'}(H(F)+C)\le C\,al\,(H(F)+C)$.

\emph{Labels outside of $\Omega$.} For given labels and given told data on $\mathcal B^c$ at least $\frac N2$ particles are not told. For independent velocities they are independent, and their densities are at most $C$ times the one of $M$, because a slow particle with the label $1$ and $|v_i|^2\le\frac l2$ is told with a probability of at most $\frac12$. So the density of the sum of their $(v_i,|v_i|^2)$ is at most $C^N$, and the density of the law of $Z^\dagger$ under $\pi_N$ with respect to the one for independent velocities is at most $C^N$ outside of $\dagger$. At $\dagger$ it is at most $C^N$ too, because $\PP_M(\mathcal B)\ge C^{-N}$: it is enough that one particle has an energy between $N$ and $N+1$ and is told. Hence the relative entropy is at most $H(F)+C\,N$. With the factor $\mathrm e^{-cN}$ this is at most $al\,H(F)+C$ for large $N$.
\end{proof}
\begin{lemma}\label{lem:deviation}
Let $N\ge N_0$. On $\mathcal B^c$ let $R(Z)$ be the density of the law of the told data $Z$ under $\pi_N$ with respect to the one for independent velocities. Then $\E\bigl[\log\frac1{R(Z)}\,;\,\mathcal B^c\bigr]\le C\,H_M(Z^\dagger)+C$ with an absolute constant $C$.
\end{lemma}
\begin{proof}
For independent velocities and given $Z$ the other $n=N-m$ velocities are independent, and their density is proportional to the one of $\mathrm e^{-a|v|^2}M(\dd v)$. \emph{This is a Maxwellian too,} with the variance $\theta=(1+2a)^{-1}$. So
\[
R(Z)=\frac{(2\pi n\theta)^{-3/2}\,\mathrm e^{-|p|^2/(2n\theta)}\;\frac1\theta\,\chi_{3n-3}(\frac{E'}\theta)}{(2\pi N)^{-3/2}\,\chi_{3N-3}(3N)},\qquad E'=3N-\mathsf e-\frac{|p|^2}n,
\]
where $\chi_d$ is the density of the $\chi^2$ law with $d$ degrees of freedom. On $\mathcal B^c$ we have $|p|^2\le m\,\mathsf e\le\frac{N^2}4$ and $n\ge\frac N2$, and so $E'\ge2N$. Stirling's formula gives $\log\chi_d(x)\ge-\frac12\log d-C-C\,\frac{(x-d)^2}d$ for $x\ge\frac d4$. We have
\[
\frac{E'}\theta-(3n-3)=3-\frac Y\theta-\frac{|p|^2}{n\theta},\qquad Y=\mathsf e-3\,\theta\,m-3\,(1-\theta)\,N .
\]
Since $|p|^4\le\frac{N^2}4|p|^2$, we get $\log\frac1{R(Z)}\le C+C\,\Psi$ with $\Psi=\frac1N(Y^2+|p|^2)$.

For independent velocities the number $Y$ is the sum over $i$ of the independent variables $\mathbf 1_{\{i\in T\}}(|v_i|^2-3\theta)-3(1-\theta)$. Their mean is zero, because the particles that are not told have the temperature $\theta$. They have bounded exponential moments, uniformly for $0<a\le1$. The components of $p$ are sums of this kind too. So by Bernstein's inequality $\PP_M(|Y|\ge y)\le2\,\mathrm e^{-c\min\{y^2/N,\,y\}}$, and the same is true for the components of $p$. On $\mathcal B^c$ we have $|Y|+|p|\le C\,N$, and so there the exponent is at least $c\,\frac{y^2}N$, with another $c$. Hence with a small absolute constant $\lambda>0$ the mean of $\exp(\lambda\Psi\,\mathbf 1_{\mathcal B^c})$ for independent velocities is at most $C$. This is a function of $Z^\dagger$, and by the variational formula for the relative entropy
\[
\lambda\,\E[\Psi\,;\,\mathcal B^c]\le H_M(Z^\dagger)+\log C .\qedhere
\]
\end{proof}

\subsection{Events that are improbable from each state}\label{sec:improbable}
In a density $F(t)$ the states of a small event can carry a large part of the entropy. \emph{But if the event is improbable at the time $t$ from each initial state, then it carries only a small part of the entropy at the time $0$.}
\begin{lemma}\label{lem:moveweight}
Let $s\ge0$, $\epsilon\ge0$, and let $\varphi$ be a symmetric function with $0\le\varphi\le1$ on $\mathcal S_N$ such that $\int\tilde F(s)\,\varphi\dd\pi_N\le\epsilon$ for all bounded symmetric initial densities $\tilde F(0)$. Then
\[
\int\eta(F(s))\,\varphi\dd\pi_N\le\epsilon\,H(F(0))\qquad\text{for all bounded symmetric densities }F(0).
\]
\end{lemma}
\begin{proof}
Since $S_s$ preserves the order and the constants, Jensen's inequality gives $\eta(S_sF(0))\le S_s\eta(F(0))$. So the integral is at most $\int\eta(F(0))\,S_s\varphi\dd\pi_N$. The function $S_s\varphi$ is symmetric, and its integral with respect to $\tilde F(0)\dd\pi_N$ is at most $\epsilon$ for each $\tilde F(0)$. So $S_s\varphi\le\epsilon$ almost everywhere, and $\int\eta(F(0))\dd\pi_N=H(F(0))$.
\end{proof}
\emph{Told data.} Let $q_0(V)$ be the probability of $\mathcal B$ for the state $V$. By Theorem~\ref{thm:expmoments} the mean of $|v_1|^4$ at a time $s\ge1$ is at most a constant, for each bounded symmetric initial density. So the mean of $|T|$ is at most $aN\,\E|v_1|^2=3aN$, and the mean of $\mathsf e$ is at most $aN\,\E|v_1|^4\le C\,aN$. Hence the probability of $\mathcal B$ is at most $C\,a$, and Lemma~\ref{lem:moveweight} gives
\begin{equation}\label{eq:badpart}
\int\eta(F(s))\,q_0\dd\pi_N\le C\,a\,H(F(0))\qquad\text{for }s\ge1 .
\end{equation}

\emph{Clusters.} For $r>0$ let $n_r(V)$ be the largest number of particles whose velocities lie in one open ball of the radius $r$.
\begin{lemma}\label{lem:cluster}
Let $0<\gamma\le1$ and $\int_{\Sph}b_0\,\theta\dd\sigma<\infty$, or let $b$ be bounded with \eqref{eq:bbelow}. For each $\epsilon>0$ there are $T_0\ge1$ and $r\in(0,1]$, which depend only on $\epsilon$, $\gamma$ and $b$, such that $\PP(n_r(V)\ge\frac N2)\le\epsilon$ at each time $s\ge T_0$, for all $N\ge20$ and all bounded symmetric initial densities. The same $T_0$ and $r$ are possible for all kernels $\min\{b,n\}$ with $n\ge b_1$.
\end{lemma}
\emph{Without cut-off the particles collide all the time, and there is no last collision. We show that the mean of $\log\frac1{|v_1-v_2|}$ can grow only slowly.} The reason is that the logarithm is harmonic in the plane, and after a collision with a given angle the velocity is uniformly distributed on a circle.
\begin{lemma}\label{lem:circle}
Let $v_1$ collide with $v_j$, let $z=v_1-v_j$, and let $\theta$ be the angle of the collision. We take the mean $\langle\cdot\rangle$ over the azimuth, for given $\theta$. Then for each $w\in\R^3$ and $\kappa\ge0$, if $u=v_1-w$ and $u'=v_1'-w$,
\begin{align*}
\bigl\langle\log(\kappa^2+|u'|^2)\bigr\rangle&\ge\log(\kappa^2+|u|^2)-2\,\theta&&\text{for }\theta\le\tfrac12,\\
\bigl\langle\log(\kappa^2+|u'|^2)\bigr\rangle&\ge2\log\bigl(\tfrac12|z|\sin\theta\bigr)&&\text{for all }\theta .
\end{align*}
\end{lemma}
\begin{proof}
Let $\hat z=\frac z{|z|}$, $u=\xi\hat z+u_\perp$ with $u_\perp\perp z$, and $d=|u_\perp|$. We have $u'=(\xi-\tau)\,\hat z+u_\perp+\varrho\,e$ with a unit vector $e\perp z$ that is uniformly distributed, and
\[
\tau=\tfrac12|z|(1-\cos\theta),\qquad\varrho=\tfrac12|z|\sin\theta .
\]
So $\kappa^2+|u'|^2=A+2d\varrho\cos\phi$ with $A=q+d^2+\varrho^2$ and $q=\kappa^2+(\xi-\tau)^2$, where $\phi$ is uniformly distributed. The mean of $\log(A+B\cos\phi)$ is $\log\frac{A+\sqrt{A^2-B^2}}2$ for $A\ge|B|$. Here
\[
A^2-4d^2\varrho^2=\bigl(q+(d-\varrho)^2\bigr)\bigl(q+(d+\varrho)^2\bigr)\ge\bigl(q+|d^2-\varrho^2|\bigr)^2
\]
by the Cauchy--Schwarz inequality, and so the mean of $\log(\kappa^2+|u'|^2)$ is at least $\log(q+m)$ with $m=\max\{d^2,\varrho^2\}$. This is the second claim. Let $\theta\le\frac12$. Then $\tau=\varrho\tan\frac\theta2\le\theta\varrho$, and
\[
q+m\ge\kappa^2+\xi^2-2\,\theta\,|\xi|\,\varrho+m\ge\kappa^2+\xi^2-\theta\,(\xi^2+\varrho^2)+m\ge(1-\theta)\,(\kappa^2+\xi^2+m)\ge(1-\theta)\,(\kappa^2+|u|^2).
\]
Since $\log(1-\theta)\ge-2\theta$ for $\theta\le\frac12$, this is the first claim.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:cluster}]
If $n_r(V)\ge\frac N2$, then at least $\frac15$ of the pairs of particles satisfy $|v_i-v_j|<2r$. So it is enough to show that $\PP(|v_1-v_2|<2r)\le\frac\epsilon5$ at the time $s$, and since $F(s-T_0)$ is an initial density too, we may suppose $s=T_0$. \emph{We write the proof for a bounded $b$, with constants that depend only on $\gamma$, $\theta_0$, $b_1$, on the two multiples of $b_0$ and on $\int b_0\,\theta\dd\sigma$.} For $\min\{b,n\}$ in place of $b$ they can be chosen independently of $n$, and without cut-off we let $n\to\infty$. Let $V(t)$ be the jump process on $\mathcal S_N$ that belongs to the master equation, with the law $F(0)\dd\pi_N$ at the time $0$. Let $u=v_1-v_2$ and $0<\kappa\le1$, and let
\[
\Phi(u)=\tfrac12\log(1+|u|^2)-\tfrac12\log(\kappa^2+|u|^2)\ge0 .
\]

\emph{(a) The mean of $\Phi$ after a collision.} Let the particle $1$ or $2$ collide with a particle $j\ge3$, with the relative velocity $z$ and the angle $\theta$. In this collision $|u|$ changes by at most $|z|\min\{\theta,1\}$, and so $\frac12\log(1+|u|^2)$ grows at most by this number. By Lemma~\ref{lem:circle} the mean of $\Phi$ over the azimuth grows at most by $(1+|z|)\,\theta$ if $\theta\le\frac12$, and it is at most $|u|+|z|+\log^+\frac2{|z|\sin\theta}$ for all $\theta$. The function $b$ is bounded for $\theta\ge\frac12$, and $|z|^\gamma\log^+\frac1{|z|}\le C$. A collision of $1$ with $2$ does not change $|u|$. So if $\mathcal L$ is the generator of the process, then
\begin{equation}\label{eq:logdrift}
\mathcal L\Phi\le C\,\Bigl(1+|v_1|^2+|v_2|^2+\frac1N\sum_j|v_j|^2\Bigr).
\end{equation}
The mean of the right side is at most $C$ at each time, because the energy is $3N$.

\emph{(b) A large collision.} We call a collision of $1$ or $2$ with a particle $j\ge3$ \emph{large} if $\frac{\theta_0}2\le\theta\le\theta_0$. We may suppose $\theta_0\le\frac\pi2$. The total rate of the large collisions is $\lambda(V)\ge\frac c{N}\sum_{j\ge3}(|v_1-v_j|^\gamma+|v_2-v_j|^\gamma)$. \emph{For each state it is bounded from below as follows.} Let $\mathsf s=\sum_{j\ge3}(|v_1-v_j|^2+|v_2-v_j|^2)$. We have $\sum_j|v_1-v_j|^2=N|v_1|^2+3N\ge3N$, and $|v_1-v_2|^2\le\frac{2\,\mathsf s}{N-2}$. So $\mathsf s\ge2N$ for $N\ge20$. Let
\[
m=1+|v_1|^4+|v_2|^4+\frac1N\sum_j|v_j|^4 .
\]
By H\"older's inequality between the exponents $\gamma$ and $4$ we have $\lambda\ge\frac cm$. By Theorem~\ref{thm:expmoments} $\E\,m\le C$ for $t\ge1$. The Cauchy--Schwarz inequality gives
\[
\Lambda=\int_1^{T_0}\lambda(V(t))\dd t\ge\frac{c\,(T_0-1)^2}{\int_1^{T_0}m\dd t},\qquad\text{and so}\quad\PP(\Lambda<x)\le\frac{C\,x}{T_0-1}\quad\text{for }x>0 .
\]
The probability that there is no large collision in $[1,T_0]$ and $\Lambda\ge x$ is at most $\mathrm e^{-x}$. So with a large $x$ and then a large $T_0$ there is a large collision in $[1,T_0]$ with a probability of at least $1-\frac\epsilon{10}$.

\emph{(c) After the first large collision.} Let $\tau_1$ be the time of the first large collision after the time $1$. The mean of $\Phi(u(\tau_1))\,\mathbf 1_{\{\tau_1\le T_0\}}$ is at most the mean of the sum of $\Phi$ after all large collisions in $[1,T_0]$. For $\frac{\theta_0}2\le\theta\le\theta_0$ the function $b$ is bounded, and so (a) bounds this by $C$ times the integral of the mean of the right side of \eqref{eq:logdrift} over $[1,T_0]$, that is, by $C\,T_0$. After the time $\tau_1$ we use \eqref{eq:logdrift}. ($\Phi$ is bounded, because $\kappa>0$.) So
\[
\E\bigl[\Phi(u(T_0))\,;\,\tau_1\le T_0\bigr]\le C\,T_0 ,
\]
\emph{and $C$ does not depend on $\kappa$.} For $\kappa\to0$ we get the same for $\frac12\log(1+|u|^{-2})\ge\log\frac1{|u|}$. Hence
\[
\PP\bigl(|v_1-v_2|<2r\ \text{at the time }T_0\bigr)\le\frac\epsilon{10}+\frac{C\,T_0}{\log\frac1{2r}} ,
\]
and this is at most $\frac\epsilon5$ for small $r$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:forget}}
In Lemma~\ref{lem:cold}(b) the number $K$ is needed only for the states in which most of the particles lie in a small ball. \emph{Now we replace the density by the constant $1$ in these states.}
\begin{proof}[Proof of Proposition~\ref{prop:forget}]
Let $F(0)$ be a bounded symmetric density and $H_0=H(F(0))$. Corollary~\ref{cor:average} holds for $F(t)$, also if $F(0)$ is not bounded below: we use it for the solutions $\frac{F(t)+\epsilon'}{1+\epsilon'}$ and let $\epsilon'\to0$. For fixed $N$ all densities are bounded, and so $A_l$ and $H$ converge.

\emph{The numbers.} We take a small $a\in(0,1]$ and $l=a^{-1/2}$, such that $l$ is large enough for the lemmas and $al\le\frac18$. Then we take $\epsilon=a^2$ in Lemma~\ref{lem:cluster}, which gives $T_0$ and $r$, and then $N\ge N_0$, where $N_0$ depends on $a$. The constants $C$ do not depend on $a$, $\epsilon$, $r$ and $N$. Constants that may depend on $a$ and $r$ are written as $C_a$. Let $T_0\le s\le T_0+1$ and $F=F(s)$.

\emph{Step 1: the states with a cluster.} Let $m_0$ be an integer with $\frac N2+3\le m_0\le\frac34N$. Let $\mathcal C=\{n_r\ge m_0\}$, and
\[
F^1=F\ \text{ outside of }\mathcal C,\qquad F^1=1\ \text{ in }\mathcal C,\qquad m_1=\int F^1\dd\pi_N\in(0,2],\qquad G=\frac{F^1}{m_1}.
\]
(We have $m_1>0$, because $m_1\ge\pi_N(\mathcal C)$, and if $\pi_N(\mathcal C)=0$, then $m_1=1$.) So $G$ is a bounded symmetric density. Since $\eta(1)=0$, Lemma~\ref{lem:moveweight} and Lemma~\ref{lem:cluster} give
\begin{equation}\label{eq:nocluster}
H(F)=\int_{\mathcal C}\eta(F)\dd\pi_N+\int\eta(F^1)\dd\pi_N\le\epsilon\,H_0+m_1H(G)+1,
\end{equation}
because $\int\eta(F^1)\dd\pi_N=m_1H(G)+\eta(m_1)$. We use Lemma~\ref{lem:tell} for $G$ and multiply it by $m_1$. This gives three terms.

\emph{Step 2: the event $\mathcal B$.} We have $F^1\log F^1\le\eta(F^1)+F^1$ and $\eta(F^1)\le\eta(F)$, and $m_1\log\frac1{m_1}\le1$. So by \eqref{eq:badpart} the second term is
\[
\int F^1\log\frac{F^1}{m_1}\,q_0\dd\pi_N\le\int\eta(F)\,q_0\dd\pi_N+m_1+1\le C\,a\,H_0+C .
\]

\emph{Step 3: the triples.} The third term is $\frac C{N^2}$ times the sum over $t$ of the integrals of
\[
(1+e_t)\,\mathrm e^{-as_t}\,\mathrm{Ent}_t(F^1),\qquad\mathrm{Ent}_t(f)=Q_t(f\log f)-Q_tf\,\log Q_tf,
\]
where $Q_t$ is the mean over the sphere $O$ of the states of $t$, if the others are known. We note that $\mathrm{Ent}_t(f)\le Q_t\eta(f)$. There are three cases. \emph{(i) $O\subset\mathcal C$.} Then $F^1=1$ on $O$, and $\mathrm{Ent}_t(F^1)=0$.

\emph{(ii) $O$ does not meet $\mathcal C$.} Then $\mathrm{Ent}_t(F^1)=\mathrm{Ent}_t(F)$. Let $w$ be the weight in \eqref{eq:fourth} and $u$ the mean velocity of $t$. We show $w\ge c\,r^\gamma(1+e_t)^{\gamma/2}$. If $e_t\ge r^2$, this follows from $w\ge e_t^{\gamma/2}$. Let $e_t<r^2$. Then on the whole sphere $O$ the three particles of $t$ have a distance of less than $r$ from $u$. If more than $\frac34$ of the others had such a distance too, then $n_r\ge\frac34N\ge m_0$ on $O$, but $O$ does not meet $\mathcal C$. So for at least $\frac14$ of the others $|v_z-u|\ge r$, and $w\ge\frac14(\frac34r^2)^{\gamma/2}$. This is the claim. Since $(1+e_t)\,\mathrm e^{-as_t}\le C\,a^{\gamma/2-1}(1+e_t)^{\gamma/2}$, and since \eqref{eq:fourth} holds for all bounded symmetric densities, the triples of this kind contribute at most $C_a\,N\,D(F)$. \emph{Here no bound for $F$ is needed.}

\emph{(iii) $O$ meets $\mathcal C$ and is not contained in it.} Three velocities change on $O$, and so $m_0-3\le n_r<m_0$ on $O\setminus\mathcal C$. With $(1+e_t)\,\mathrm e^{-as_t}\le\frac Ca$ and $\mathrm{Ent}_t(F^1)\le Q_t\eta(F^1)$, and since there are at most $\frac{N^3}6$ triples, these contribute at most
\[
\frac{C\,N}a\int_{\{m_0-3\le n_r<m_0\}}\eta(F)\dd\pi_N .
\]
\emph{The factor $N$ disappears, because we can choose $m_0$.} There are at least $\frac N8$ numbers $m_0$, and each state lies in at most three of these sets. So for one of them the integral is at most $\frac{24}N$ times the integral of $\eta(F)$ over $\{n_r\ge\frac N2\}$, and this is at most $\epsilon H_0$ by the two lemmas. So we get at most $\frac Ca\,\epsilon\,H_0\le C\,a\,H_0$. (The number $m_0$ can depend on $s$. This does no harm, because it does not occur in the result.)

\emph{Step 4: the told data.} We have $G(Z)=\frac{\rho(Z)}{R(Z)}$ on $\mathcal B^c$, where $\rho$ is the density of the law of $Z^\dagger$ under $G\dd\pi_N$ with respect to the one for independent velocities. The part of $H_M(Z^\dagger)$ that belongs to $\dagger$ is at least $-\frac1{\mathrm e}$. So Lemma~\ref{lem:deviation} for $G$ gives
\[
m_1\,\E_G[\log G(Z)\,;\,\mathcal B^c]\le C\,m_1\,H_M^G(Z^\dagger)+C,
\]
where the index $G$ says which density we mean. The law $G\dd\pi_N$ is a mixture of $F\dd\pi_N$ under the condition $\mathcal C^c$ and of $\pi_N$ under the condition $\mathcal C$, with the weights $\frac{1-p}{m_1}$ and $\frac{\pi_N(\mathcal C)}{m_1}$, where $p$ is the integral of $F$ over $\mathcal C$. The relative entropy is convex. For the law $\nu$ of $Z^\dagger$ under $F\dd\pi_N$ we have $\nu=(1-p)\,\nu_1+p\,\nu_2$, where $\nu_1$ and $\nu_2$ belong to the conditions $\mathcal C^c$ and $\mathcal C$. So $(1-p)$ times the relative entropy of $\nu_1$ is at most the one of $\nu$ plus $\log2$. In the same way we treat $\pi_N$, that is, the density $1$. Hence with Lemma~\ref{lem:toldfast} for $F$ and for the density $1$, and with \eqref{eq:S1},
\[
m_1\,H_M^G(Z^\dagger)\le H_M^F(Z^\dagger)+H_M^1(Z^\dagger)+2\log2\le A_l(F)+C\,a^{1/2}\,(H_0+1)+C .
\]

\emph{Step 5: the end.} Together
\[
H(F(s))\le C\,A_l(F(s))+C\,a^{1/2}\,H_0+C_a\,N\,D(F(s))+C\qquad\text{for }T_0\le s\le T_0+1 .
\]
We integrate over $s$. Let $T_1=T_0+1$. Since $H(F(s))$ decreases and $\int_{T_0}^{T_1}N\,D(F(s))\dd s\le H_0-H(F(T_1))$, Corollary~\ref{cor:average} gives
\[
H(F(T_1))\le C\,(a^{\gamma/4}+a^{1/2})\,H_0+C_a\,\bigl(H_0-H(F(T_1))\bigr)+C .
\]
\emph{Now we fix $a$,} depending only on $\gamma$ and $b$, such that the first factor is at most $\frac12$. Then $H(F(T_1))\le q\,H_0+C$ with $q=\frac{1/2+C_a}{1+C_a}<1$. We repeat this, and get
\[
H(F(jT_1))\le q^j\,H(F(0))+\frac C{1-q}\qquad\text{for }j=0,1,2,\dots
\]
This is the proposition for $N\ge N_0$. For $4\le N<N_0$ the entropy decays exponentially by \eqref{eq:alldens}, and for $N\le3$ by Proposition~\ref{prop:fixedM}, with constants that depend only on $\gamma$ and $b$.
\end{proof}

\subsection{The Boltzmann equation: Cercignani's inequality in the mean over time}\label{sec:boltzmann}
Theorem~\ref{thm:exponential} has a consequence for the Boltzmann equation itself. Let $M(v)=(2\pi)^{-3/2}\mathrm e^{-|v|^2/2}$. For a probability density $f$ on $\R^3$ with the momentum $0$ and the energy $\int|v|^2f\dd v=3$ let $H(f\,|\,M)=\int f\log\frac fM\dd v$, and let
\[
D(f)=\frac14\int\!\int\!\int_{\Sph}|v-w|^\gamma\,b\,\bigl(f(v')f(w')-f(v)f(w)\bigr)\log\frac{f(v')f(w')}{f(v)f(w)}\dd\sigma\dd v\dd w
\]
be its entropy production, where $v',w'$ are the post-collisional velocities for $(v,w)$ and $\sigma\in\Sph$ as in Section~\ref{sec:hs}, $b=b(\theta)$ with $\theta$ the angle between $v-w$ and $\sigma$, and $\dd\sigma$ is the uniform probability measure on $\Sph$. Cercignani \cite{Ce} conjectured that $H(f\,|\,M)$ is at most a constant times $D(f)$. \emph{For hard spheres this is false:} there are $f$ for which $D(f)/H(f\,|\,M)$ is as small as we like, by Wennberg \cite{Wen}, and by Bobylev and Cercignani \cite{BC} also if all moments of $f$ are bounded (see \cite{DMV}). So no inequality for single densities can give the following.
\begin{corollary}\label{cor:boltzmann}
Let $0<\gamma\le1$, let $b$ be bounded with \eqref{eq:bbelow}, and let $c>0$ be the number in Theorem~\ref{thm:exponential}. Let $f_0$ be \emph{any} probability density with the momentum $0$, the energy $3$ and $H(f_0\,|\,M)<\infty$, and let $f(t)$ be the solution of the homogeneous Boltzmann equation
\[
\partial_tf(v)=\int\!\int_{\Sph}|v-w|^\gamma\,b\,\bigl(f(v')f(w')-f(v)f(w)\bigr)\dd\sigma\dd w
\]
with $f(0)=f_0$ and a constant energy. Then
\[
H(f(t)\,|\,M)\le2\,\mathrm e^{-ct}\,H(f_0\,|\,M)\qquad\text{for all }t\ge0 ,
\]
and with $T=\frac{\log4}c$
\[
H(f(t)\,|\,M)\le2\int_t^{t+T}D(f(s))\dd s\qquad\text{for all }t\ge0 .
\]
\end{corollary}
\emph{So Cercignani's inequality, which is false at single times, is true in the mean over a fixed time, with one constant for all solutions.} (For another mass $\rho$ and temperature $\theta$ we have $c\,\rho\,\theta^{\gamma/2}$ in place of $c$.)

\emph{What was known.} For hard spheres and the distance to $M$ in $L^1$ Mouhot \cite[Theorem~1.2]{Mo} has a rate and a constant that depend only on the mass and the energy, and the rate is the best one, the spectral gap of the linearized equation. (For the other kernels the constant there depends also on the norm of $f_0$ in $L^2$.) Lu and Mouhot \cite[Theorem~1.5]{LM} have this with the weight $1+|v|^2$, also for measures and for all $0<\gamma\le1$, if $b$ lies between two positive constants, with the square root of the distance at the time $0$ as a factor. For the entropy and hard spheres Wang and Li \cite[Section~5.4]{WL} deduce from their linear inequality and the exponential moments of \cite{ACGM} (see also \cite{LMa}) an exponential decay for $t\ge t_0>0$, with a rate that depends on $t_0$ and on a bound for $H(f(t_0)\,|\,M)$. For ordinary hard spheres ($\gamma=1$ with angular kernel bounded between two positive constants), one can also reach a uniform-in-$f_0$ exponential entropy bound by combining \cite[Theorem~1.5]{LM} (to bring $f(t)$ close to $M$ in $L^1$ after a universal time $t_*$) with a small refinement of \cite[Section~2.5]{WL} (replacing the entropy ceiling there by $L^1$ proximity to $M$) and \cite[Theorem~5.1]{WL} together with \cite{LMa}; however, that route does not apply to $\gamma<1$ (where the created exponential moments are too small for \cite{WL}), to non-cutoff inverse-power kernels with $2\gamma+\nu<2$, or to finite-$N$ particle systems. \emph{We do not know an earlier stated theorem giving a bound linear in $H(f_0\,|\,M)$ with constants independent of $f_0$.} The proof does not use the linearized equation.
\begin{proof}
Let the $N$ velocities be independent at the time $0$, with the density $f_0$, and let $F_N(t)$ be the density of their law on $\R^{3N}$ at the time $t$, if they collide as in Section~\ref{sec:hs}. We show at the end of the proof that the law of $v_1$ converges to $f(t)\dd v$ for $N\to\infty$ and each $t$. (For hard spheres and $f_0$ with a finite moment of an order larger than $2$ this is contained in \cite[Theorem~10.1]{No}, and for kernels meeting its angular comparison hypothesis in \cite{GoK}; the proof below is independent.) Since the relative entropy with respect to a product is superadditive and lower semicontinuous,
\begin{equation}\label{eq:lsc}
H(f(t)\,|\,M)\le\liminf_{N\to\infty}\frac1N\int F_N(t)\log\frac{F_N(t)}{M^{\otimes N}}\dd V .
\end{equation}

\emph{Momentum and energy.} The numbers $p=\frac1N\sum v_i$ and $\theta=\frac1{3N}\sum|v_i-p|^2$ do not change in a collision, and the map $v_i\mapsto\theta^{-1/2}(v_i-p)$ sends the states with given $p$ and $\theta$ to $\mathcal S_N$. For given $(p,\theta)$ the law $M^{\otimes N}\dd V$ becomes $\pi_N$. Let $F^{p,\theta}(t)$ be the density with respect to $\pi_N$ that belongs to $F_N(t)$ for given $(p,\theta)$. It is symmetric, and it is the solution for Kac's master equation with the rates multiplied by $\theta^{\gamma/2}$. Let $\kappa_N$ be the relative entropy of the law of $(p,\theta)$ under $F_N$ with respect to the one under $M^{\otimes N}$. It does not depend on $t$. Let $X_N(t)=\frac1NH(F^{p,\theta}(t))$, a function of $(p,\theta)$, and let $\E$ and $\PP$ belong to $F_N$. By the chain rule and by Theorem~\ref{thm:exponential}
\begin{equation}\label{eq:chainN}
\frac1N\int F_N(t)\log\frac{F_N(t)}{M^{\otimes N}}\dd V=\frac{\kappa_N}N+\E\,X_N(t)\le\frac{\kappa_N}N+2\,\E\bigl[\mathrm e^{-c\,\theta^{\gamma/2}t}X_N(0)\bigr].
\end{equation}
At the time $0$ the left side is $H(f_0\,|\,M)$ for each $N$.

\emph{Values of $\theta$ away from $1$.} By the law of large numbers $(p,\theta)\to(0,1)$ in probability. Let $0<\delta<1$, and let $\mathcal A$ be the event that $\theta<1-\delta$. Then $\PP(\mathcal A)\to0$. The mean values $\frac1N\sum\log\frac{f_0}M(v_i)$ converge in $L^1$, and so their integral over $\mathcal A$ tends to zero. This integral is $\E[X_N(0);\mathcal A]$ plus $\frac1N$ times the integral over $\mathcal A$ of the logarithm of the density of the law of $(p,\theta)$, and the latter is at least $-\frac1{\mathrm e}$. Hence $\E[X_N(0);\mathcal A]\to0$.

\emph{The conserved numbers carry no entropy per particle:} $\frac{\kappa_N}N\to0$. For this we show that $\liminf\E\,X_N(0)\ge H(f_0\,|\,M)$. For most values of $(p,\theta)$ the empirical measure of the velocities $\theta^{-1/2}(v_i-p)$ is near to $f_0\dd v$ with a probability near to $1$, also for given $(p,\theta)$ (by Markov's inequality for the conditional mean of a bounded distance). The constant $C_\eta$ in Section~\ref{sec:hs} does not depend on $(p,\theta)$. As we have seen in Section~\ref{sec:hs} (in the remark on more general initial states), it follows that $\liminf X_N(0)\ge H(f_0\,|\,M)$ in probability, and we can use Fatou's lemma.

So the right side of \eqref{eq:chainN} is at most $2\,\mathrm e^{-c(1-\delta)^{\gamma/2}t}H(f_0\,|\,M)+o(1)$ for $N\to\infty$. With \eqref{eq:lsc} and $\delta\to0$ this is the first claim. We use it from the time $t$ on, and get $H(f(t+T)\,|\,M)\le\frac12H(f(t)\,|\,M)$. If $\int_t^{t+T}D(f(s))\dd s=\infty$ then the second claim is immediate. Otherwise, since $f$ has bounded entropy and conserved energy, the large-density estimate \cite[(2.9) and Section~5.2]{WL} (whose proof in \cite[Section~2.5]{WL} uses only the entropy bound, chosen partners, and a fixed angular set, without requiring $\kappa\ge2$) controls $(1+|v|^\gamma)f\log f$ on $\{f>A_1\}$, while on $\{1<f\le A_1\}$ the integrand is at most $(\log A_1)(1+|v|^\gamma)f$; for the negative part $(1+|v|^\gamma)f\log(1/f)\le C(1+|v|^2)f$ where $f\ge\mathrm e^{-|v|^{2-\gamma}}$ and $\le C(1+|v|^\gamma)\sqrt f\le C(1+|v|^\gamma)\mathrm e^{-\frac12|v|^{2-\gamma}}$ elsewhere (integrable since $2-\gamma\ge1$); together these give time-integrability of $\int(1+|v|^\gamma)f(s,v)|\log f(s,v)|\dd v$ on $[t,t+T]$. Testing the mild equation against symmetrically truncated logarithms $T_n(\log f)$ (since $T_n$ is odd and $1$-Lipschitz, $|T_n(x)+T_n(y)|\le|x+y|$, so $|\log X|$ dominates the truncated sum) and passing to the limit via $|X-Y|\,|\log X|\le(X-Y)\log(X/Y)+X|\log X|+Y|\log Y|$ (with $X=f(v)f(w)$ and $Y=f(v')f(w')$) gives $H(f(t)\,|\,M)-H(f(t+T)\,|\,M)=\int_t^{t+T}D(f(s))\dd s$ (see also \cite{Lu}), and this yields the second claim.

\emph{The limit of the particles.} Let $\mu_N(t)=\frac1N\sum\delta_{v_i(t)}$ for the jump process that belongs to $F_N$. We consider only the event that $|p|\le1$ and $\frac12\le\theta\le2$. It does not depend on the time, and its probability tends to $1$. On this event the total rate of the collisions is at most $C\,N$, and in one collision the integral of a bounded continuous function $\varphi$ with respect to $\mu_N$ changes by at most $\frac4N\sup|\varphi|$. So with
\[
\mathcal Q_\varphi(\mu)=\frac12\int\!\int\!\int_{\Sph}|v-w|^\gamma\,b\,\bigl(\varphi(v')+\varphi(w')-\varphi(v)-\varphi(w)\bigr)\dd\sigma\,\mu(\dd v)\,\mu(\dd w)
\]
the function $\int\varphi\dd\mu_N(t)-\int\varphi\dd\mu_N(0)-\frac N{N-1}\int_0^t\mathcal Q_\varphi(\mu_N(s))\dd s$ is a martingale with a variance of at most $\frac{C\,t}N$, and $|\mathcal Q_\varphi(\mu_N)|\le C$. Hence the laws of the curves $t\mapsto\mu_N(t)$ are tight, and their limits are laws of continuous curves $\mu(t)$ of probability measures. Since $\gamma<2$ and the energies are bounded, and since the integral over $\sigma$ in $\mathcal Q_\varphi$ is a continuous function of $(v,w)$, the functional $\mathcal Q_\varphi$ is continuous along these sequences. So almost surely $\mu(t)$ is a weak solution of the Boltzmann equation with $\mu(0)=f_0\dd v$. \emph{No energy is lost:} for given $(p,\theta)$ Theorem~\ref{thm:expmoments} bounds the mean of $|v_1|^4$ at each time $t>0$, uniformly in $N$. (It is true for all symmetric initial densities, because its constants do not depend on their bound.) So almost surely $\int|v|^2\mu(t)(\dd v)=3$ for almost all $t$, and the fourth moment of $\mu(t)$ is integrable over each interval $[\tau,\tau']$ with $\tau>0$. Then the weak equation holds for $\varphi=|v|^2$ too, and the energy is $3$ for all $t$. (The function $\mathcal Q_\varphi(\mu(t))$ is continuous in $t$, as their definition of a weak solution asks.) By Lu and Mouhot \cite[Theorem~1.5(a), (c) and~(e)]{LMa} there is only one weak solution with a constant energy, and it has a density. So $\mu(t)=f(t)\dd v$. By symmetry the law of $v_1$ is the mean of $\mu_N(t)$, and it converges to $f(t)\dd v$.
\end{proof}

\section{Exponential relaxation without cut-off}\label{sec:nocut}
\subsection{The theorem and the idea}
For particles that repel each other with a force $r^{-p}$, $p>5$, we have $\gamma=\frac{p-5}{p-1}$, and $b(\theta)$ is of the order $\theta^{-2-\nu}$ with $\nu=\frac2{p-1}<1$. So each particle has infinitely many collisions in each interval of time.
\begin{theorem}[No cut-off]\label{thm:nocut}
Let $0<\gamma\le1$ and $0<\nu<1$, and let $b$ lie between two positive multiples of $\theta^{-2-\nu}$. There is a number $c>0$, which depends only on $\gamma$ and $b$, such that for all $N\ge2$ and \emph{all} symmetric initial densities $F(0)$ on $\mathcal S_N$ with a finite entropy
\[
h(F(t))\le2\,\mathrm e^{-ct}\,h(F(0))\qquad\text{for all }t\ge0 .
\]
\end{theorem}
\emph{This contains all forces $r^{-p}$ with $p>5$.} The proof has the same steps as in Section~\ref{sec:exponential}, and only Section~\ref{sec:forget} must be replaced, where we have shown that fast data are forgotten. There the information that a fast particle gets from its slow partners was estimated by the rate of its collisions, and now this rate is infinite.

\emph{The exact velocities are the wrong data.} A fast particle and its partners exchange what is known about the fine structure of their velocities, at a rate that has no bound. So the derivative of the entropy $A_l$ of the exact fast data cannot be estimated. We look at the fast velocities with an error of the size of one collision with a slow particle. There are three steps.
\begin{itemize}
\item \emph{An exact formula} (Lemma~\ref{lem:exact}). The derivative of the relative entropy of any data costs only the rate at which the given data become less probable, times the entropy that the data hide. For noisy data the collisions with small angles change these probabilities only a little, and so this rate is finite.
\item \emph{What the noise hides} (Proposition~\ref{prop:static}). It is at most a constant times the entropy production, plus what is known about slow partners. The reason is that the fine structure of the law of $v_i$ is seen by the collisions of $i$ with a partner whose law is smooth. \emph{The entropy production may have a large constant,} because its integral over all times is at most the entropy at the time $0$.
\item \emph{Levels without an edge} (Lemma~\ref{lem:levels}). A particle is told with a probability that grows slowly with its energy, such that the loss is larger than the gain for all energies.
\end{itemize}
We prove everything for the kernels $b_n=\min\{b,n\}$. Then the generators are bounded. \emph{For given $N$ we suppose that $n\ge n_0(N)$, and all constants depend only on $\gamma$, $\nu$ and $b$, but not on $n$ and $N$.} Here $n_0(N)$ is so large that $b_n=b$ for $\theta\ge\frac1{10}(3N)^{-1/2}$. So for a particle with the velocity $x$, $1\le|x|^2\le3N$, we have $b_n\ge c\,|x|^{2+\nu}$ for all angles $\theta\le\frac{C}{|x|}$, with a constant $c$ that depends on $C$. This is all that we need from below for small angles.

\subsection{What a noise hides}\label{sec:static}
\emph{Distances.} Let $m(\dd v)=M(v)\dd v$. We measure distances by
\[
\varrho_*(x,x')=|x-x'|+\tfrac12\bigl||x|^2-|x'|^2\bigr| .
\]
This is the size of one collision of a fast particle with a slow one. We have $M(x')\le\mathrm e^{\varrho_*(x,x')}M(x)$. Let $U_r(x)$ be the balls, and $m_1(x)=m(U_1(x))$. This is $M(x)\,(1+|x|)^{-1}$ up to constant factors, and for $\varrho_*(x,x')\le r$ the numbers $m_1(x)$, $m_1(x')$ and $m(U_r(x))$ are equal up to factors $C_r$.

\emph{The noise.} For $|x|\ge1$ let $w=(E,\omega)\in\R\times\Sph$ have the density
\begin{equation}\label{eq:noise}
\varpi(x;w)=\tfrac{45}{16\pi}\,|x|^2\,\mathsf t(x;w)^2,\qquad\mathsf t(x;w)=\Bigl(1-|x|^2\bigl|\tfrac x{|x|}-\omega\bigr|^2\Bigr)_+\bigl(1-(E-|x|^2)^2\bigr)_+
\end{equation}
with respect to $\dd w=\dd E\dd\omega$, where $\dd\omega$ is the area of $\Sph$. This is a probability density, because the area of $\{\omega:|\omega-e|^2\le q\}$ is $\pi q$ for $|e|=1$ and $q\le4$. Let $\varpi_2(x;w)=|x|^2\,\mathsf t(x;w)$. So $\varpi\le C\,\varpi_2$. The set $S_w=\{x:\mathsf t(x;w)>0\}$ has a diameter of at most $4$ in $\varrho_*$. Let $x_w=E^{1/2}\omega$. With polar coordinates we see that for $E\ge5$
\begin{equation}\label{eq:omegaW}
c\,E\,m_1(x_w)\le\int\varpi(x;w)\,m(\dd x)\le C\int\varpi_2(x;w)\Bigl(1+\log\frac1{\mathsf t(x;w)}\Bigr)m(\dd x)\le C\,E\,m_1(x_w),
\end{equation}
and the same is true for $\int\varpi_2(x;w)\,m(\dd x)$. \emph{There is no edge at which these numbers are smaller.}

\emph{The data.} We fix data $Z$ of the particles different from $i$, and we do not write them. Let $p$ be the density of $x=v_i$ for given $Z$ with respect to $m$. Let $\mathcal I$ be a set of particles $j\ne i$ that are \emph{not told} in $Z$. For $j\in\mathcal I$ let $q_j$ be the law that $v_j$ has for given $Z$, if the velocities are independent. We suppose that $q_j(\dd y)=\frac1{z_j}\kappa_j(y)\,m(\dd y)$ with $0\le\kappa_j\le1$ and with $\kappa_j(y)=1$ for $|y|^2\le6$. So the number $z_j=\int\kappa_j\dd m$ lies between a positive constant and $1$. Let $f_j(x,y)$ be the density of $(v_i,v_j)$ for given $Z$ with respect to $m(\dd x)\,q_j(\dd y)$. So $p(x)=\int f_j(x,y)\,q_j(\dd y)$. We also need a \emph{weight}, a function $h>0$ on $[1,\infty)$ with $h(s')\le C_h\,h(s)$ for $|s-s'|\le1$. The constants $C$ in this section may depend on $C_h$. Let
\begin{itemize}
\item[(a)] $G(w)$ be the mean of $p$ with the weights $\varpi(x;w)\,m(\dd x)$, that is, the density of the noisy velocity $w$ of $i$ with respect to its law for independent velocities;
\item[(b)] $\mathcal F=\int_{\{E\ge R_1\}}h(E)\int\varpi_2(x;w)\,\varrho(p(x),G(w))\,m(\dd x)\dd w$. \emph{With $\varpi$ in place of $\varpi_2$ and $h=1$ this is the integral over $E\ge R_1$ of the conditional relative entropy of $x$ for given $w$, with respect to the actual law of $w$,} because for given $w$ the integral of $\varpi\,(p-G)$ is zero. So it is at most $C\,\mathcal F$ for $h=1$;
\item[(c)] $k_j=\int_{\{|x|^2\ge R_0\}}h(|x|^2)\int\varrho(f_j(x,y),p(x))\,q_j(\dd y)\,m(\dd x)$. The inner integral is $p(x)$ times the relative entropy of the partner $v_j$ for given $x$, with respect to $q_j$;
\item[(d)] $d_j$ be the entropy that the collisions of $i$ and $j$ see. For $x$ and $y$ let $O$ be the set of the pairs $(x',y')$ with $x'+y'=x+y$, $|x'|^2+|y'|^2=|x|^2+|y|^2$ and $|y'|^2\le6$. It is a cap of a sphere of the radius $\frac12|x-y|$, its boundary is a circle, and $\nu_O$ is its uniform law. We call $O$ \emph{good} if $|x'|^2\ge R_0$ on $O$ and if the radius of the circle is at least $1$. Let $\mathcal P$ be the set of the $(x,y)$ in good caps, let $\mu$ be the measure $h(|x|^2+|y|^2)\,m(\dd x)\,m(\dd y)$ on $\mathcal P$, and
\[
d_j=\int f_j\log\frac{f_j}{\int f_j\dd\nu_O}\dd\mu .
\]
\end{itemize}
\emph{The weight of $\mu$ is constant on each cap.} So for given $O$ the law $\nu_O$ is the conditional law of $\mu$, and $d_j\ge0$. \emph{Moreover $d_j$ is at most $C$ times the part of the entropy production in which $i$ and $j$ collide inside of good caps, with the factor $h(|x|^2)\,|x|^{-\gamma-\nu}$ under the integral.} Indeed, for a probability measure $\nu_O$ we have $\int f\log\frac f{\int f\dd\nu_O}\dd\nu_O\le\frac12\int\!\int(f-f')\log\frac f{f'}\dd\nu_O\dd\nu_O'$. The points of a good cap have distances of at most $5$, so the angles between them are at most $C\,|x|^{-1}$, and there $b\ge c\,|x|^{2+\nu}$. The area of a good cap is at least $\pi$, and so $\dd\nu_O\le C\,|x|^2\dd\sigma$. And $\kappa_j=1$ for both ends of the collision.
\begin{proposition}\label{prop:static}
Suppose that for given $Z$ and each $x$ with $|x|^2\ge R_0$ the mean number of the particles $j\in\mathcal I$ with $|v_j|^2\le\frac92$ is at least $\frac N4$. If $R_0$ is a large absolute constant and $R_1$ is a large constant that depends only on $C_h$, then
\[
\mathcal F\le\frac CN\sum_{j\in\mathcal I}(d_j+k_j).
\]
\end{proposition}
The hypothesis is true if $\mathcal I$ contains all but at most one of the $j\ne i$ with $|v_j|^2\le\frac92$ and if $N\ge12$: for each state the energy is $3N$, so there are at least $\frac N3$ of them. \emph{There is no other term. So without a loss we can tell the exact velocity of a fast particle in place of the noisy one.}

\emph{Step 1: one partner, square roots.} We fix $j\in\mathcal I$ and write $f$. Let $B_x=\{y:(x,y)\in\mathcal P\}$. So $|y|^2\le6$ in $B_x$. If $|x|^2\ge R_0+6$ and $|y|^2\le\frac92$, then $y\in B_x$ for large $R_0$: the energy of $x$ changes by at most $6$ on $O$, a plane through $y$ meets the ball $\{|y'|^2\le6\}$ in a disc of the radius at least $(6-\frac92)^{1/2}>1$, and for large $|x|$ the cap is nearly a plane disc. For each $x$ with $B_x\ne\emptyset$ let $\hat m(\dd x)$ be the first marginal of $\mu$ and $m_x(\dd y)$ the conditional law of $\mu$ on $B_x$. So $\dd\mu=\hat m(\dd x)\,m_x(\dd y)$, and
\begin{equation}\label{eq:mhat}
\hat m(\dd x)\le C\,h(|x|^2)\,m(\dd x),\qquad\hat m(\dd x)\ge c\,h(|x|^2)\,m(\dd x)\quad\text{and}\quad m_x\le C\,q_j\quad\text{for }|x|^2\ge R_0+6 .
\end{equation}
Let
\begin{gather*}
g(x)=\int f(x,y)\,m_x(\dd y),\qquad\rho_1(O)=\int g(x')\dd\nu_O,\\
\sqrt{b(x)}=\int\sqrt{\rho_1(O(x,y))}\,m_x(\dd y),\qquad k=\int f\log\frac fg\dd\mu.
\end{gather*}
For given $O$ the law $\nu_O$ is the conditional law of $\mu$. So with $\rho_f(O)=\int f\dd\nu_O$ the inequality for sums of logarithms gives $\int f\log\frac{\rho_f}{\rho_1}\dd\mu\le k$, and
\[
\int f\log\frac{g(x)}{\rho_1(O)}\dd\mu=-k+d_j+\int f\log\frac{\rho_f}{\rho_1}\dd\mu\le d_j .
\]
For each $x$ the function $\frac fg$ has the mean $1$ for $m_x$, and the variational formula gives $\int\frac fg\log\sqrt{\rho_1}\dd m_x\le\int\frac fg\log\frac fg\dd m_x+\log\sqrt b$. So $\int g\log\frac gb\dd\hat m\le d_j+2k$. The integrals of $g(x)$ and of $\rho_1(O)$ with respect to $\mu$ are equal, and $\int(\sqrt{\rho_1}-\sqrt b)^2\dd m_x=\int\rho_1\dd m_x-b$. Hence
\begin{equation}\label{eq:roots}
\int\varrho(g,b)\dd\hat m+\int\bigl(\sqrt{\rho_1(O)}-\sqrt{b(x)}\bigr)^2\dd\mu\le d_j+2k .
\end{equation}
\emph{This is more than Jensen's inequality $b\le\int\rho_1\dd m_x$, and the second term is what we need.} Since $\varrho(g,b)\ge(\sqrt g-\sqrt b)^2$, the integral of $(\sqrt{g(x)}-\sqrt{\rho_1(O)})^2$ with respect to $\mu$ is at most $2\,(d_j+2k)$. Let $J(x,\dd x')$ be the law of $x'$, if first $y$ is chosen with the law $m_x$ and then $(x',y')$ with the law $\nu_O$. The measure $\hat m(\dd x)J(x,\dd x')$ is symmetric. So
\begin{equation}\label{eq:VJ}
\int\!\int\bigl(\sqrt{g(x)}-\sqrt{g(x')}\bigr)^2\,\hat m(\dd x)\,J(x,\dd x')\le8\,(d_j+2k).
\end{equation}

\emph{Step 2: from $g$ to $p$.} For each $x$ the constant $g(x)$ is the mean of $f(x,\cdot)$ for $m_x$, and so
\[
\int\varrho(f,p(x))\dd m_x=\int f\log\frac f{g(x)}\dd m_x+\varrho\bigl(g(x),p(x)\bigr).
\]
On $\mathcal P$ we have $\mu\le C\,h(|x|^2)\,m(\dd x)\,q_j(\dd y)$. Hence $k+\int\varrho(g,p)\dd\hat m=\int\varrho(f,p)\dd\mu\le C\,k_j$. So also $\int(\sqrt g-\sqrt p)^2\dd\hat m\le C\,k_j$, and by \eqref{eq:VJ}
\begin{equation}\label{eq:Vp}
\int\!\int\bigl(\sqrt{p(x)}-\sqrt{p(x')}\bigr)^2\,\hat m(\dd x)\,J(x,\dd x')\le C\,(d_j+k_j)\qquad\text{for each }j\in\mathcal I.
\end{equation}

\emph{Step 3: the kernel $J$.} Let $|x|^2\ge R_0+6$, $x'=x-h_1$ and $y'=y+h_1$. The condition for the energy is $h_1\cdot(x-y)=|h_1|^2$, that is, $y\cdot h_1=x\cdot h_1-|h_1|^2$. On the sphere of these $h_1$ the function $h_1\cdot(x-y)-|h_1|^2$ has a gradient of the length $|x-y|$. So $x'=x-h_1$ has under $J(x,\cdot)$ the Lebesgue density
\begin{equation}\label{eq:Jdens}
\frac{|x-y|}{|h_1|}\ \text{ integrated over the plane }\{y:\,y\cdot h_1=x\cdot h_1-|h_1|^2\}\text{ with }\frac{m_x(y)\,\mathbf 1_{\{|y+h_1|^2\le6\}}}{|O|}\dd A(y),
\end{equation}
where $m_x(y)$ is the Lebesgue density of $m_x$ and $|O|\ge\pi$ is the area of the cap. We have $m_x(y)\le C$, and $m_x(y)\ge c$ for $|y|^2\le\frac92$. Hence the density is at most $C\,\frac{|x|}{|h_1|}$, and it is zero except if $|h_1|\le5$ and $|x\cdot h_1|\le C\,|h_1|$. Since $|x|^2$ changes by at most $6$, we have $\varrho_*(x,x')\le8$. For given $|h_1|$ the last condition is a zone of the relative area $\frac C{|x|}$. So the density $\jmath(x,x')$ of $J(x,\cdot)$ with respect to $m$ satisfies
\begin{equation}\label{eq:Lp}
\int\jmath(x,x')^{3/2}\,m(\dd x')\le C\,\Bigl(\frac{|x|}{M(x)}\Bigr)^{1/2}\int_0^5r^{-3/2}\,r^2\dd r\le C\,m_1(x)^{-1/2}.
\end{equation}
From below: if $\frac14\le|h_1|\le\frac3{10}$ and $|x\cdot h_1-|h_1|^2|\le\frac18$, then the plane in \eqref{eq:Jdens} contains a disc of the radius $\frac12$ of points with $|y|^2\le\frac92$ and $|y+h_1|^2\le\frac92$, and the density is at least $c\,|x|$. Let $\varrho_*(x,x')\le c_1$ with a small $c_1$. For the $h_1$ with $|h_1|\in(\frac{13}{50},\frac{29}{100})$ and $|x\cdot h_1|\le\frac1{100}$ both steps $x\to x-h_1\to x'$ satisfy these conditions: for the second one we have $h_2=x-h_1-x'$, $|h_2+h_1|\le c_1$ and
\[
(x-h_1)\cdot h_2-|h_2|^2=\tfrac12\bigl(|x-h_1|^2-|x'|^2-|h_2|^2\bigr)=\tfrac12\bigl(|x|^2-|x'|^2\bigr)-x\cdot h_1+\tfrac12\bigl(|h_1|^2-|h_2|^2\bigr).
\]
The volume of these $h_1$ is at least $\frac c{|x|}$. So
\begin{equation}\label{eq:Jbelow}
J^2(x,\dd x')\ge c\,\mathbf 1_{\{\varrho_*(x,x')\le c_1\}}\frac{m(\dd x')}{m_1(x)}\qquad\text{for }|x|^2\ge R_0':=R_0+12 .
\end{equation}

\emph{Step 4: distances of the order one.} Let $\mathcal V=\frac1N\sum_{j\in\mathcal I}(d_j+k_j)$. By the hypothesis $\mathcal I$ has at least $\frac N4$ elements. For each number $r$ there is a number $R(r)\ge2R_0'$ such that for $R_1\ge R(r)$
\begin{equation}\label{eq:Vlong}
\int_{\{|x|^2\ge R_1/2\}}h(|x|^2)\int_{\{\varrho_*(x,x')\le r\}}\bigl(\sqrt{p(x)}-\sqrt{p(x')}\bigr)^2\,\frac{m(\dd x')\,m(\dd x)}{m_1(x)}\le C_r\,\mathcal V .
\end{equation}
Indeed, we join $x$ and $x'$ by a path on which $|\cdot|^2$ is monotone (first on a sphere, then on a ray), choose at most $C_r$ waypoints on it such that points in the balls $B_l$ of radius $\frac{c_1}4$ about consecutive waypoints have distance at most $c_1$, and take the mean of $(\sum_{l=1}^n a_l)^2\le n\sum a_l^2$ over independent points $z_l$ chosen from $m$ normalized on $B_l$. For large $R(r)$ all $z_l$ satisfy $|z_l|^2\ge R_0'$, and along a path of length at most $r$ the measures $m(B_l)$ and weights $h(|z_l|^2)$ are comparable to $m_1(x)$ and $h(|x|^2)$ up to factors $C_r$. Integrating out all variables except one consecutive pair $(z_{l-1},z_l)$ by Fubini's theorem bounds each term by $C_r$ times the integral over $\{\varrho_*(z,z')\le c_1\}$ against $h(|z|^2)\,m(\dd z)\,m(\dd z')/m_1(z)$, which is estimated by \eqref{eq:Jbelow}, \eqref{eq:mhat} and \eqref{eq:Vp} (where two steps cost the factor $4$), and we take the mean over $j\in\mathcal I$.

\emph{Step 5: the large mean.} For given $w$ let $U_w=U_{r_0}(x_w)$ with a large absolute constant $r_0$, and let $g_*(w)$ be the mean of $p$ over $U_w$ with respect to $m$. We show
\begin{equation}\label{eq:gstar}
\int_{\{E\ge R_1\}}h(E)\int\varpi_2(x;w)\,\varrho(p(x),g_*(w))\,m(\dd x)\dd w\le C\,\mathcal V .
\end{equation}
On $U_w$ the numbers $h(|x|^2)$ and $h(E)$ are equal up to constant factors. We choose first $r_0$, then a number $K_2$, then $K$, which is large compared with $K_2$, and then $R_1\ge R(2r_0)$. \emph{(i) If $p(x)\le K\,g_*$,} then $\varrho(p,g_*)\le C_K(\sqrt p-\sqrt{g_*})^2$, and this is at most $C_K$ times the mean of $(\sqrt{p(x)}-\sqrt{p(x')})^2$ over $x'\in U_w$, because $\sqrt{g_*}$ is the norm of $\sqrt p$ in $L^2$ for this mean. Since $\int\varpi_2(x;w)\dd w\le C$, \eqref{eq:Vlong} gives $C\,\mathcal V$.

\emph{(ii) If $p(x)>K\,g_*$,} then $\varrho(p,g_*)\le p\log\frac p{g_*}$. Let $P_j(x)$ be the probability of $|v_j|^2\le\frac92$ for given $x$. By the hypothesis $\sum_{j\in\mathcal I}P_j(x)\ge\frac N4$, and so there are at least $\frac N8$ numbers $j\in\mathcal I$ with $P_j(x)\ge\frac18$. For $|y|^2\le\frac92$ we have $y\in B_x$ and $m_x\ge c\,q_j$. So for these $j$ the function $g_j$ from Step 1 satisfies $g_j(x)\ge c\,P_j(x)\,p(x)\ge c\,p(x)$, and with $b_j$ from Step 1
\begin{equation}\label{eq:largep}
p\log\frac p{g_*}\le C\,\varrho(g_j,b_j)+C\,b_j^{3/2}g_*^{-1/2}\,\mathbf 1_{\{b_j>K^{1/3}g_*\}} .
\end{equation}
Indeed, we have $\log\frac{g_j}{g_*}\ge\frac12\log\frac p{g_*}$ for large $K$, and $g_j\le C\,p$. If $b_j\le(g_jg_*)^{1/2}$, then $\log\frac{g_j}{b_j}\ge\frac12\log\frac{g_j}{g_*}\ge\frac14\log\frac p{g_*}$, and $\varrho(g_j,b_j)\ge g_j(\log\frac{g_j}{b_j}-1)$. If $b_j>(g_jg_*)^{1/2}$, then $g_j\log\frac{g_j}{g_*}\le4\,g_j\cdot\frac12\log\frac{b_j}{g_*}\le4\,\varrho(g_j,b_j)+4\,b_j(\frac{b_j}{g_*})^{1/2}$, by the inequality $us\le\eta(u)+\mathrm e^s-1$. We take the mean of \eqref{eq:largep} over these $j$. By \eqref{eq:roots}, \eqref{eq:mhat} and Step 2 the first term gives at most $C\,\mathcal V$.

\emph{The second term.} We have $b_j\le\int g_j\dd J(x,\cdot)\le C\,Jp(x)$, because $m_{x'}\le C\,q_j$ for all $x'$ that we meet here. Let $e(x')=(p(x')-K_2\,g_*(w))_+$ with $K_2\ge2$, and let $K^{1/3}\ge C\,K_2$. So where $b_j>K^{1/3}g_*$ we have $b_j\le C\,Je(x)$. Let $r_0\ge13$. Then for $x\in S_w$ the points $x'$ in $Je(x)$ lie in $U_w$. By Minkowski's inequality and \eqref{eq:Lp} (the density $\jmath$ is symmetric up to a constant factor) and with $\varpi_2\le C\,E$
\[
\int_{S_w}(Je)^{3/2}\,\varpi_2\dd m\le\frac{C\,E}{m_1(x_w)^{1/2}}\Bigl(\int_{U_w}e\dd m\Bigr)^{3/2}\le C\,E\,g_*(w)^{1/2}\int_{U_w}e\dd m,
\]
because $\int_{U_w}e\dd m\le\int_{U_w}p\dd m\le C\,m_1(x_w)\,g_*(w)$. So the second term gives at most $C\int h(E)\,E\int_{U_w}e\dd m\dd w$. We have $e(x')\le C\,(\sqrt{p(x')}-\sqrt{g_*(w)})^2$, and for given $x'$ the integral of $E$ over the $w$ with $x'\in U_w$ is at most $C$. So this is at most $C\,\mathcal V$, as in (i), and \eqref{eq:gstar} is proved.

\emph{Step 6: from $g_*$ to $G$.} Let $\Omega_2(w)=\int\varpi_2(x;w)\,m(\dd x)$, and let $G_2(w)$ be the mean of $p$ with the weights $\varpi_2(x;w)\,m(\dd x)$. For each constant $g$
\[
\int\varpi_2\,\varrho(p,g)\,m(\dd x)=\int\varpi_2\,\varrho(p,G_2)\,m(\dd x)+\Omega_2\,\varrho(G_2,g).
\]
With $g=g_*$ and \eqref{eq:gstar} the first term on the right side, integrated over $\{E\ge R_1\}$ with the weight $h(E)$, is at most $C\,\mathcal V$. So with $g=G$ we see that it is enough to estimate the integral of $h(E)\,\Omega_2\,\varrho(G_2,G)$.

If $G_2\le K\,G$, then $\varrho(G_2,G)\le C_K(\sqrt{G_2}-\sqrt G)^2$. This is at most $C_K$ times the mean of $(\sqrt{p(x)}-\sqrt{p(x')})^2$ over $x$ and $x'$ with the weights $\varpi_2$ and $\varpi$, and \eqref{eq:omegaW} and \eqref{eq:Vlong} give $C\,\mathcal V$.

Let $G_2>K\,G$. Since $\varpi$ is a constant times $\mathsf t\,\varpi_2$, Jensen's inequality for the logarithm and the weights $p\,\varpi_2$ gives with \eqref{eq:omegaW}
\[
\Omega_2\,\varrho(G_2,G)\le\Omega_2\,G_2\log\frac{G_2}G\le\int p\,\varpi_2\,\Bigl(C+\log\frac1{\mathsf t}\Bigr)m(\dd x).
\]
The part with $p\le4\,G$ is at most $C\,G\,\Omega_2\le\frac CK\,\Omega_2G_2$ by \eqref{eq:omegaW}, and for large $K$ this is at most half of the middle term. Where $p>4\,G$ we have $p\le4\,(\sqrt p-\sqrt G)^2$, and $\sqrt G$ is the norm of $\sqrt p$ in $L^2$ for the weights $\varpi$. So the rest is at most $C$ times the integral of $\varpi_2(x;w)\,(1+\log\frac1{\mathsf t(x;w)})\,\varpi(x';w)\,(\sqrt{p(x)}-\sqrt{p(x')})^2$ divided by $c\,E\,m_1(x_w)$. For given $x$ and $x'$ the integral over $w$ is at most $\frac C{m_1(x)}$, because $\varpi\le C\,E$ and $\int\varpi_2(1+\log\frac1{\mathsf t})\dd w\le C$, and \eqref{eq:Vlong} gives $C\,\mathcal V$ again.\qed

\subsection{Noisy data}\label{sec:noisy}
In this section $0<\gamma\le1$, $0<\nu<1$, and $b$ lies between two positive multiples of $\theta^{-2-\nu}$. The solutions without cut-off are the limits for $n\to\infty$ of the ones for the kernels $b_n=\min\{b,n\}$. \emph{We write $b$ for $b_n$ with $n\ge n_0(N)$ as in Section~\ref{sec:nocut}, and no constant depends on $n$.} Throughout Sections~\ref{sec:noisy}--\ref{sec:nocutloss} we take $N\ge N_0$ (small $N$ being handled separately in the proof of Theorem~\ref{thm:nocut}), so that the projected densities below exist with respect to the independent reference law by Lemma~\ref{lem:reference}. So for fixed $N$ the generator is bounded, and $b_n\ge c\,|v|^{2+\nu}$ for all angles $\theta\le C\,|v|^{-1}$ and all velocities $v$ that occur. \emph{A fast particle $i$ has infinitely many collisions with small angles, and if we look at $v_i$ exactly, then what they tell about the partners cannot be estimated by a rate.} So we look at $v_i$ with a small error. Let $\mathsf t(v;E,\omega)$, $\varpi(v;E,\omega)$ and $\varpi_2$ be as in \eqref{eq:noise}. For each $v$ with $|v|\ge1$ the function $\varpi(v;\cdot)$ is a probability density with respect to $\dd E$ and the area on the unit sphere, and $|v-|v|\,\omega|^2$ is uniformly distributed if $\omega$ is. The \emph{noisy velocity} of $v$ is a random $(E,\omega)$ with this density, independent of all other things. So $E=|v|^2+\zeta_0$, where $|\zeta_0|\le1$ has a density that does not depend on $v$, and $|v|\,\omega$ has at most the distance $1$ from $v$. \emph{This noise has the size of one collision with a slow particle.} In a collision of $v$ and $w$ with the angle $\theta$ let $\delta=|v-w|\sin\frac\theta2$. Then
\begin{equation}\label{eq:step}
|v'-v|=\delta,\qquad\bigl||v'|^2-|v|^2\bigr|\le\delta\,\bigl(2\min\{|v|,|w|\}+\delta\bigr),
\end{equation}
because $v$ and $w$ exchange their components in the direction $\omega$ of $v'-v$, and these components differ by $\delta$.

\emph{Levels.} Let $R_1\ge24$ be a constant that is large enough for Proposition~\ref{prop:static} with the weights that we need. For $l\ge1$ let
\[
\Phi_l(u)=\frac{u^{3/2}}{l^{3/2}+u^{1/2}}\quad(u\ge0),\qquad\varphi_l(E)=\Phi_l\bigl((E-R_1-1)_+\bigr),\qquad\kappa_l=\mathrm e^{-\varphi_l}.
\]
We tell the noisy velocity $(E_i,\omega_i)$ of the particle $i$ with the probability $1-\kappa_l(E_i)$, independently, and write $w_i=(E_i,\omega_i)$. Otherwise we write $w_i=*$. Let $W=W_l=(w_1,\dots,w_N)$. \emph{A particle with $|v_i|^2\le R_1$ is never told.} If $l<l'$, then $\kappa_l\le\kappa_{l'}$, and so $W_{l'}$ is made from $W_l$ by random choices: a told particle remains told with the probability $\frac{1-\kappa_{l'}(E_i)}{1-\kappa_l(E_i)}$.

Let $K(v,\dd w)$ be the law of $w_i$ for given $v_i=v$. So $K(v,*)=\widetilde\kappa_l(|v|^2)$ is the mean of $\kappa_l(|v|^2+\zeta_0)$. For independent velocities with the law $M$ the $w_i$ are independent too. Let $G(W)$ be the density of the law of $W$ under $F\dd\pi_N$ with respect to this law, and let $A_l=\int G\log G$ be the relative entropy. For a particle $i$ let $W^i$ be the data of the others, and $g_i(W^i,x)$ the density of the law of $(W^i,v_i)$, always with respect to independent velocities. So $G(W)$ is the mean of $g_i(W^i,x)$ over $x$ with the weights $K(x,w_i)M(\dd x)$. As before $\varrho(g_1,g_2)=g_1\log\frac{g_1}{g_2}-g_1+g_2$ and $\eta(u)=\varrho(u,1)$.
\begin{lemma}\label{lem:levels}
\begin{itemize}
\item[(a)] $\varphi_l$ is convex and does not decrease, $\varphi_l(E)\le l^{-3/2}E_+^{3/2}$ and $\varphi_l'(E)\le2\min\{1,\,l^{-3/2}E_+^{1/2}\}$. The same bound for the derivative holds for $\widetilde\varphi_l=-\log\widetilde\kappa_l$ with $E+1$ in place of $E$, and $|\widetilde\varphi_l(E)-\varphi_l(E)|\le2\min\{1,l^{-3/2}(E_++1)^{1/2}\}$.
\item[(b)] There are $r\in(1,2]$, $T_2>R_1$ and $c>0$ such that for $l\ge1$, $T=|x|^2\ge T_2$, $|y|^2\le6$ and each collision of $x$ and $y$ with an angle in $[\frac\pi3,\frac\pi2]$
\[
\widetilde\varphi_l(|x'|^2)+\widetilde\varphi_l(|y'|^2)\le\widetilde\varphi_{rl}(T)-c\,\mu_l(T),\qquad\mu_l(T)=\min\bigl\{l^{-3/2}T^{3/2},\,l^{3/2}T^{1/2}\bigr\}.
\]
\end{itemize}
\end{lemma}
\emph{So if a fast particle gives a part of its energy to a slow one, then it is more probable that both are not told at the level $l$ than it was at the level $rl$ before the collision.} The function $\Phi_l$ is made such that this is true for all energies, also far above $l$.
\begin{proof}
(a) We have $\Phi_l(u)=u-l^{3/2}\,\frac u{l^{3/2}+u^{1/2}}$, and the derivative of the last quotient is $\frac{l^{3/2}+u^{1/2}/2}{(l^{3/2}+u^{1/2})^2}$, which decreases. So $\Phi_l$ is convex. With $q_l(u)=\frac{u^{1/2}}{l^{3/2}+u^{1/2}}$ we have $\Phi_l=u\,q_l$ and $\Phi_l'\le\frac32q_l$. The statements on $\widetilde\varphi_l$ follow, because $\widetilde\varphi_l'(E)$ is a mean value of $\varphi_l'(E+\zeta_0)$, and because $|\zeta_0|\le1$.

(b) Let $\lambda=\sin^2\frac\theta2\in[\frac14,\frac12]$, $T'=|x'|^2$ and $T''=|y'|^2$. As in the proof of Lemma~\ref{lem:moments3} $T'$ and $T''$ are at most $\frac34T+6+5\,T^{1/2}\le\frac45T$ for large $T$, and $T'+T''\le T+6$. Let $u$, $u'$, $u''$ be the positive parts of $T$, $T'$, $T''$ minus $R_1+1$. Then $\max\{u',u''\}\le\frac45u$ and $u'+u''\le u$, because $R_1\ge5$. Since $q_l$ increases,
\[
\Phi_l(u')+\Phi_l(u'')\le u\,q_l(\tfrac45u)=u\,q_{r_2l}(u)=\Phi_{r_2l}(u),\qquad r_2=(\tfrac54)^{1/3}.
\]
For $1<r<r_2$ we have $\Phi_{rl}(u)-\Phi_{r_2l}(u)=\frac{(r_2^{3/2}-r^{3/2})\,l^{3/2}u^{3/2}}{((rl)^{3/2}+u^{1/2})((r_2l)^{3/2}+u^{1/2})}\ge2c\,\mu_l(T)$, if $T_2$ is large. The differences of $\varphi$ and $\widetilde\varphi$ in (a) are at most $6\min\{1,l^{-3/2}(T+1)^{1/2}\}$ together, and this is at most $c\,\mu_l(T)$, if $T_2$ is large.
\end{proof}

\emph{What we use on the data.} Let $H=H(F)$. For $l\ge1$ and $N\ge N_0$
\begin{gather}
A_l\le H+C,\label{eq:N1}\\
\sum_i\int\!\int\widetilde\kappa_l(|x|^2)\,\varrho\bigl(g_i(W^i,x),G(W^i,*)\bigr)M(\dd x)\le C\,(H+1),\label{eq:N2}
\end{gather}
where the outer integral is over $W^i$ for independent velocities. Let $Y=(W,(v_i)_{i\in I})$ be the data together with the exact velocities of one or two particles, let $k(Y)$ be the sum over all $j\notin I$ with $w_j=*$ of the relative entropies of $v_j$ for given $Y$, with respect to $\widetilde\kappa_l(|y|^2)M(\dd y)$, normalized, and let $h\ge0$ be a function of $(v_i)_{i\in I}$. Then
\begin{equation}\label{eq:N3}
\E\bigl[h\,k(Y)\bigr]\le C\int h\,\eta(F)\dd\pi_N+C\,\E\,h+C\,\E_Mh ,
\end{equation}
where $\E$ belongs to $F\dd\pi_N$ and $\E_M$ to independent velocities. \emph{The proofs are the ones of Lemma~\ref{lem:reference} and Lemma~\ref{lem:super}:} for each state at least $N-\frac{3N}{R_1}$ particles have $|v_j|^2\le R_1$ and are not told, and although $l\ge1$ is not assumed large here, the normalized law $\widetilde\kappa_l(|y|^2)M(\dd y)$ contains a fixed positive multiple of $M$ restricted to $\{|y|^2\le6\}$ and has density at most $C\,M$, so its characteristic function is bounded away from $1$ for $|\kappa|\ge1$, uniformly in $l$. Hence if besides $W$ at most $\frac N2+4$ velocities are known, then the law of the data under $\pi_N$ has a density of at most $C$ with respect to the one for independent velocities. In \eqref{eq:N2} the data $W$ are the same for all $i$ with $w_i=*$, and the relative entropy is superadditive.

\subsection{An exact formula for the derivative}\label{sec:exact}
Let $N\ge N_0$, and let $\mathcal L_{ij}h(x,y)=|x-y|^\gamma\int b\,\bigl(h(x',y')-h(x,y)\bigr)\dd\sigma$. For a pair $i\ne j$ let $W^{ij}$ be the data of the other particles, and $f(W^{ij},x,y)$ the density of the law of $(W^{ij},v_i,v_j)$ (which exists for $N\ge N_0$ by Lemma~\ref{lem:reference}).
\begin{lemma}\label{lem:exact}
Let $F(0)$ be bounded, and bounded below by a positive number. Then for $s<t$ the difference $A_l(t)-A_l(s)$ is at most the integral over $[s,t]$ of
\begin{equation}\label{eq:exact}
-\frac1{N-1}\sum_{i<j}\int\!\int\!\int M(\dd x)\,M(\dd y)\int(\mathcal L_{ij}K\otimes K)(x,y;\dd w_i,\dd w_j)\;\varrho(f,G),
\end{equation}
where $f=f(W^{ij},x,y)$, $G=G(W)$, $K\otimes K=K(x,\dd w_i)K(y,\dd w_j)$, the operator $\mathcal L_{ij}$ acts on $(x,y)$, and the outer integral is over $W^{ij}$.
\end{lemma}
\emph{Since $\varrho\ge0$, only the outcomes $(w_i,w_j)$ that become less probable in the collisions cost something, and the cost is the rate of this loss times a relative entropy. No smallness of $f-G$ or of the angles is needed.} We do not need the sign of any other term.
\begin{proof}
We calculate first as if $G$ were bounded below by a positive number. Then $\log G$ is bounded, and the generator is bounded too. So the derivative of $A_l$ is the sum over the pairs of
\[
\frac1{N-1}\int\!\int\!\int M(\dd x)\,M(\dd y)\,f\int(\mathcal L_{ij}K\otimes K)(x,y;\dd w_i,\dd w_j)\,\log G .
\]
Let $u=\frac fG$. Then $f\log G=f\log f-G\,u\log u=f\log f-\varrho(f,G)-(f-G)$. The integral of $\mathcal L_{ij}K\otimes K$ over $(w_i,w_j)$ is zero, and so the terms with $f\log f$ and $f$ give nothing. For given $W$ the integral of $\mathcal L_{ij}K\otimes K$ over $(x,y)$ with respect to $M\otimes M$ is zero, because this measure is invariant. So the term with $G$ gives nothing, and what is left is \eqref{eq:exact}. But $G$ is zero for data with too much energy. So we add $\epsilon$ to all densities, that is, we add $\epsilon$ times the law of independent velocities. This law is invariant for each pair, and so it does not contribute to the derivative. (On the whole space the rates are not bounded, but they are integrable with respect to $M\otimes M$.) Since $\varrho$ is convex and homogeneous, $\varrho(f+\epsilon,G+\epsilon)\le\varrho(f,G)$, and this converges to $\varrho(f,G)$ for $\epsilon\to0$. We use this for the terms with a positive sign, and Fatou's lemma for the others, also for the integral over the time. ($A_l$ converges, because $G$ is a bounded function times the density $R$ of the law of $W$ under $\pi_N$, and $R\le C$.)
\end{proof}
\emph{The negative part of $\mathcal L_{ij}K\otimes K$.} Let $K_2(v,\dd w)$ be the kernel with $K_2(v,*)=K(v,*)$ and with $\varpi_2$ in place of $\varpi$ for told particles (and with the same factor $1-\kappa_l(E)$).
\begin{lemma}\label{lem:negative}
Let $|x|\ge|y|$, $T=|x|^2$, $T_y=|y|^2$, and let $\Lambda(x,y)=(1+|x|)^{\gamma+\nu}(1+|y|)^\nu$. For the parts of the measures on the given outcomes
\begin{itemize}
\item[(a)] $-\mathcal L_{ij}K\otimes K\le C\,\Lambda(x,y)\,\bigl(K_2(x,\cdot)\,K(y,\cdot)+K(x,\cdot)\,K_2(y,\cdot)\bigr)$,
\item[(b)] and on the outcome $(*,*)$, for $\chi(x,y)=\mathbf 1_{\{T\ge T_2,\,T_y\le6\}}$ and $\beta_l(T)=\mathrm e^{c\mu_l(T)}\,\widetilde\kappa_{rl}(T)-\widetilde\kappa_l(T)\ge0$ (strictly positive for $T\ge T_2$),
\begin{align*}
-\mathcal L_{ij}K\otimes K(*,*)\le{}&-c\,\chi(x,y)\,T^{\gamma/2}\,\beta_l(T)\\
&+C\min\bigl\{\Lambda(x,y),\,l^{-3/2}(1+T)^{(\gamma+\nu+1)/2}(1+T_y)\bigr\}\,\widetilde\kappa_l(T)\,\widetilde\kappa_l(T_y).
\end{align*}
\end{itemize}
\end{lemma}
\begin{proof}
(a) For numbers $a,a',b,b'\ge0$ we have $(ab-a'b')_+\le(a-a')_+b+a\,(b-b')_+$. Let $v$ be told, so that $|v|^2\ge R_1$. If $|v'-v|+\bigl||v'|^2-|v|^2\bigr|\le\delta_*\le1$, then the length of $v-|v|\,\omega$ changes by at most $2\delta_*$, and so $\mathsf t$ by at most $C\,\delta_*$, and $|v|^2$ by the factor $1+O(\delta_*)$. Hence $\varpi(v;\cdot)-\varpi(v';\cdot)\le C\min\{1,\delta_*\}\,\varpi_2(v;\cdot)$ for all $\delta_*\ge0$, because $(s^2-s'^2)_+\le2\,|s-s'|\,s$. By Lemma~\ref{lem:levels}(a) $\widetilde\kappa_l(T)-\widetilde\kappa_l(T')\le2\min\{1,|T-T'|\}\,\widetilde\kappa_l(T)$. By \eqref{eq:step} the changes in one collision are at most $C\,\delta\,(1+|y|)$, if $\delta\le1$. So the left side is at most the bracket on the right side times
\[
C\,|x-y|^\gamma\int b\,\min\bigl\{1,|x-y|\,\theta\,(1+|y|)\bigr\}\dd\sigma\le C\,|x-y|^{\gamma+\nu}\,(1+|y|)^\nu ,
\]
since $\nu<1$, and this is at most $C\,\Lambda(x,y)$.

(b) \emph{Collisions with $\chi=1$ and an angle in $[\frac\pi3,\frac\pi2]$.} Their rate is at least $c\,T^{\gamma/2}$. By Lemma~\ref{lem:levels}(b) the probability of $(*,*)$ after the collision is at least $\mathrm e^{c\mu_l(T)}\widetilde\kappa_{rl}(T)$, and before it is at most $\widetilde\kappa_l(T)$. This is the first term.

\emph{The other collisions.} Let $T'$ and $T''$ be the energies after the collision, $T'+T''=T+T_y$. We estimate the positive part of $\widetilde\kappa_l(T)\widetilde\kappa_l(T_y)-\widetilde\kappa_l(T')\widetilde\kappa_l(T'')$. The first term in the minimum is the estimate of (a). \emph{If the energies come nearer to each other, then nothing is lost:} let $T-T_y\ge4$ and $T_y\le T',T''\le T$. Since the second product is symmetric in $T'$ and $T''$, we may suppose $T''-T_y\le\frac12(T-T_y)$. For given values $\zeta_0$ and $\zeta_0'$ of the errors, which belong to $T$ and $T_y$ before the collision and to $T'$ and $T''$ after it, the numbers $T'+\zeta_0$ and $T''+\zeta_0'$ lie between $T+\zeta_0$ and $T_y+\zeta_0'$ and have the same sum, because $\frac12(T-T_y)\le T-T_y-2$. So $\varphi_l(T'+\zeta_0)+\varphi_l(T''+\zeta_0')\le\varphi_l(T+\zeta_0)+\varphi_l(T_y+\zeta_0')$ by convexity, and the mean over the errors gives $\widetilde\kappa_l(T')\widetilde\kappa_l(T'')\ge\widetilde\kappa_l(T)\widetilde\kappa_l(T_y)$. \emph{If one energy is larger than $T$ after the collision,} say $T+e$, then $0<e\le T_y$, the other one is smaller than $T_y$, and the positive part is at most $C\,l^{-3/2}(1+T)^{1/2}e\;\widetilde\kappa_l(T)\widetilde\kappa_l(T_y)$ by Lemma~\ref{lem:levels}(a). If $T-T_y<4$ and both energies stay between $T_y$ and $T$, then this is true too, with $e=T-T'\le4$. In both cases $e\le C\,\delta\,(1+|y|)$ with $\delta\le|x-y|\,\theta$: for $\delta\le1+|y|$ this is \eqref{eq:step} for $x$ or for $y$, and for larger $\delta$ it follows from $e\le4+T_y$. Since
\[
|x-y|^\gamma\int_0^\pi\theta^{-1-\nu}\min\bigl\{4+T_y,\,|x-y|\,\theta\,(1+|y|)\bigr\}\dd\theta\le C\,(1+|x|)^{\gamma+\nu}\,(1+T_y),
\]
we get the second term in the minimum.
\end{proof}

\subsection{The loss is larger than the gain}\label{sec:nocutloss}
\begin{proposition}\label{prop:fastnocut}
There are numbers $r\in(1,2]$, $l_0$, $N_0$, $C$ and $c,c_1,c_2>0$, which depend only on $\gamma$, $\nu$ and $b$, such that for $l\ge l_0$, $N\ge N_0$ and each symmetric solution with a bounded initial density that is bounded below by a positive number, $A_l(t)-A_l(s)$ is for $s<t$ at most the integral over $[s,t]$ of
\[
-c\,l^{c_1}\,(A_l-A_{rl})+C\,N\,D(F)+C\,l^{c_1-c_2}\,(H(F)+1).
\]
\end{proposition}
\emph{The entropy production may have a large constant here, because its integral over all times is at most $H(F(0))$.} Only the constant before $H$ must be small compared with the loss. As in Corollary~\ref{cor:average} the sum over the levels $l_k=r^kl$ with the weights $r^{-kc_1}$ gives
\begin{equation}\label{eq:averagenocut}
\int_t^{t+1}A_l\,\dd t'\le C\,l^{-c_1}\Bigl(H+1+\int_t^{t+1}N\,D(F)\dd t'\Bigr)+C\,l^{-c_2}(H+1)\le C\,l^{-\min\{c_1,c_2\}}(H+1)
\end{equation}
with $H=H(F(t))$.
(For fixed $N$ we have $A_{l_k}\to0$ for $k\to\infty$, because $|v_i|^2\le3N$.)
\begin{proof}
We use \eqref{eq:exact} and Lemma~\ref{lem:negative}. Let $c_0>0$ be small, and $c_1=(1-c_0)\frac\gamma2$. We write $\tau_l(T)=\min\{1,l^{-3/2}(1+T)^{3/2}\}$. The probability that a particle with $|v|^2=T$ is told is at most $C\,\tau_l(T)$, also with $\varpi_2$. \emph{For each state} $\sum|v_i|^2=3N$, and so for $0\le p\le1$
\begin{equation}\label{eq:foreach}
\frac1N\sum_i(1+|v_i|^2)^p\le4,\qquad\frac1N\sum_i\tau_l(|v_i|^2)\,(1+|v_i|^2)^p\le C\,l^{p-1}.
\end{equation}

\emph{Step 1: two particles.} Let $a=\frac{g_i(W^i,x)}{G(W)}$ and $u=\frac{f(W^{ij},x,y)}{g_i(W^i,x)}$. For given $(W^i,x)$ the mean of $u$ over $y$ with the weights $K(y,w_j)M(\dd y)$ is $1$. As in \eqref{eq:product}
\begin{equation}\label{eq:product2}
\varrho(f,G)=G\,\eta(au)\le C\,\bigl(1+u\,\mathbf 1_{\{a>1/2\}}\bigr)\,\varrho(g_i,G)+C\,g_i\,\eta(u),
\end{equation}
because $\eta(a)\ge c$ and $\eta(au)\le1+a\,u\log^+u\le1+C\,a\,(1+\eta(u))$ for $a\le\frac12$.

\emph{Step 2: the outcomes with a told particle.} We use Lemma~\ref{lem:negative}(a). In each of its two terms at most one of the two factors is $K_2$. We take the names such that $i$ is told, and if a told particle has the factor $K_2$, then it is $i$. (For $w_j=*$ the factors are the same.) So $j$ has the factor $K(y,w_j)$. By \eqref{eq:product2} there are two parts.

\emph{The part with $\varrho(g_i,G)$.} For given $(W^i,x)$ we take the sum over $j$, divided by $N$. The rate is at most $C\,(1+|x|)^{\gamma+\nu}(1+|y|^2)$, and so by \eqref{eq:foreach} the terms with $u$ give at most $C\,(1+|x|)^{\gamma+\nu}$: they are conditional means under $F\dd\pi_N$ for given $(W^i,x)$. The terms without $u$ are mean values of $1+|y|^2$ for given $w_j$ and independent velocities, that is, at most $C$ for $w_j=*$ and at most $C\,(1+E_j)$ for a told $j$. If $g_i(W^i,x)$ or $G(W)$ is positive, then $W^i$ belongs to a state in $\mathcal S_N$, and so the sum of these $E_j$ is at most $C\,N$. Hence this part is at most
\begin{equation}\label{eq:finepart}
C\sum_i\int\!\int M(\dd x)\,(1+|x|)^{\gamma+\nu}\int_{\{w\ne*\}}K_2(x,\dd w)\,\varrho\bigl(g_i(W^i,x),G(W^i,w)\bigr).
\end{equation}
\emph{This is what the noise hides,} and Proposition~\ref{prop:static} for given $W^i$ and with the weight $\lambda(E)=\min\{1,(\frac El)^{3/2}\}\,E^{(\gamma+\nu)/2}$ bounds it by
\[
\frac CN\sum_{i\ne j}\mathcal D_{ij}+\frac CN\sum_i\E\bigl[\tau_l(|v_i|^2)\,(1+|v_i|)^{\gamma+\nu}\,k(W^i,v_i)\bigr],
\]
where $\mathcal D_{ij}$ is the entropy production of the collisions of $i$ and $j$, without the factor $\frac1{N-1}$. (We have $(1+|x|)^{\gamma+\nu}(1-\kappa_l(E))\le C\,\lambda(E)$ for $|E-|x|^2|\le1$ and $E\ge R_1$.) The first sum is at most $C\,N\,D(F)$, because $(z_1-z_2)\log\frac{z_1}{z_2}$ is convex and homogeneous, so that the entropy production does not become larger if we take conditional means. By \eqref{eq:N3} and \eqref{eq:foreach} the second one is at most $C\,l^{(\gamma+\nu)/2-1}(H+1)$.

\emph{The part with $g_i\,\eta(u)=\varrho(f,g_i)$, if $w_j=*$.} Here $f$ and $g_i=g_i(W^i,x)$ do not depend on $w_i$, and we can integrate over the told $w_i$. This gives a factor of at most $C\,\tau_l(|x|^2)$. Let first $|y|^2\le l^{1+c_0}$. Then the rate is at most
\[
C\,\bigl(l^{(1+c_0)\nu/2}(1+|x|)^{\gamma+\nu}+l^{(1+c_0)(\gamma+\nu)/2}(1+|x|)^\nu\bigr).
\]
With the weights $\widetilde\kappa_l(|y|^2)M(\dd y)$ the sum over $j$ is a sum of relative entropies for given $(W^i,v_i)$. By \eqref{eq:N3} and \eqref{eq:foreach} we get at most $C\,l^{\gamma/2+\nu-1+c_0}(H+1)$.

\emph{A partner that is not told, although it is very fast.} Let $|y|^2>l^{1+c_0}$. \emph{Here a power of $|y|$ cannot be estimated by the weight $\widetilde\kappa_l(|y|^2)$, because this weight belongs to the relative entropy. So we exchange the roles of $i$ and $j$.} Let $q=g_j(W^j,y)$. For all nonnegative numbers $f,p,q,G\ge0$ such that $p=0$ or $q=0$ implies $f=0$ (and $G=0$ implies $f=p=q=0$), with the conventions $0/0=0$ and $\varrho(0,0)=0$,
\begin{equation}\label{eq:exchange}
\varrho(f,p)\le C\,\bigl(1+\tfrac fp\bigr)\,\varrho(p,G)+C\,\bigl(1+\tfrac fq\bigr)\,\varrho(q,G)+C\,\varrho(f,q).
\end{equation}
Indeed, if $p=0$ or $q=0$ then $f=0$ and the left side is $0$ (when $p=0$) or $p$ (when $p>0,q=0$), in which case $\varrho(p,G)+\varrho(0,G)=\varrho(p,G)+G\ge c\,p$ (for $p\le2G$ from $G$, and for $p>2G$ from $\varrho(p,G)$); otherwise $f,p,q,G$ can be taken positive (with $f=0$ by continuity). For $G=1$, $p=a>0$ and $f=au$, $a\,\eta(u)-\eta(au)=-a\,u\log a+a-1$, which is at most $a\le C\,\eta(a)$ for $a\ge2$ and at most $C\,u\le C\,u\,\eta(a)$ for $a\le\frac12$; for $\frac12<a<2$ it is $-\eta(a)-(u-1)\,a\log a\le C\,(1+u)\,\eta(a)+\frac12\,a\,\eta(u)$, as in \eqref{eq:product}. So $\varrho(f,p)\le C\,\varrho(f,G)+C\,(1+\frac fp)\,\varrho(p,G)$, and for $\varrho(f,G)$ we use \eqref{eq:product2} with $q$ in place of $g_i$.

We use \eqref{eq:exchange} with $p=g_i(W^i,x)$ and $G=G(W)$ for each outcome $w_i$ (on the pre-collision measure, $p=0$ or $q=0$ implies $f=0$ almost everywhere in the corresponding conditional fiber, and $G=0$ implies $p=q=f=0$ almost everywhere), and take the mean over $w_i$ in the following way. For $|x|^2>R_1+3$ the numbers $1-\kappa_l(E)$ with $|E-|x|^2|\le1$ are equal up to constant factors, and so the integral of $K_2(x,\cdot)$ over the told $w_i$ is at most $C$ times the one of $K(x,\cdot)$. For $|x|^2\le R_1+3$ it is at most $C\,l^{-3/2}\le C\,l^{-3/2}K(x,*)$. \emph{So we have the weights $K(x,\dd w_i)$, either on the told $w_i$, or on $w_i=*$ with the factor $l^{-3/2}$ and with a bounded $|x|$.}
\begin{itemize}
\item \emph{The term with $\varrho(p,G)$.} The sum over $j$ is estimated as above, and gives \eqref{eq:finepart} again, or for $w_i=*$ at most $C\,l^{-3/2}$ times the left side of \eqref{eq:N2}.
\item \emph{The term with $\varrho(q,G)$.} For given $(W^j,y)$ the mean of $\frac fq$ over $x$ with the weights $K(x,w_i)M(\dd x)$ is $1$. The rate is at most $C\,(1+|x|)^{\gamma+\nu}(1+|y|)^{\gamma+\nu}$. So as above the sum over $i$ gives (since the sum of the $E_i$ over the told $i$ is at most $C\,N$) at most
\begin{equation}\label{eq:absorb}
C\sum_j\int\!\int_{\{|y|^2>l^{1+c_0}\}}(1+|y|)^{\gamma+\nu}\,\widetilde\kappa_l(|y|^2)\,\varrho\bigl(g_j(W^j,y),G(W^j,*)\bigr)M(\dd y).
\end{equation}
\emph{This is smaller than the loss that belongs to the particle $j$,} see Step 4.
\item \emph{The term with $\varrho(f,q)$.} This is what is known about $v_i$, if $v_j=y$ is known exactly, weighted by $a_*(y)=(1+|y|)^{\gamma+\nu}\,\widetilde\kappa_l(|y|^2)\,\mathbf 1_{\{|y|^2>l^{1+c_0}\}}\le C\,l^{-1}$. For a told $w_i$, we apply Proposition~\ref{prop:static} to the particle $i$ for given $(W^{ij},v_j)$ (which contributes a factor $\frac{C}{N}$ times the outer pair factor $\frac{1}{N-1}$), obtaining an unnormalized pair entropy production $d_{ik}$ (weighted by $a_*(v_j)$) plus a partner-information term with $Y=(W,v_i,v_j)$:
\[
\frac{C}{N^2}\sum_{i,j,k\text{ distinct}}\int a_*(v_j)\,d_{ik}
+\frac{C}{N^2}\sum_{i\ne j}\E\bigl[a_*(v_j)\,\tau_l(|v_i|^2)(1+|v_i|)^{\gamma+\nu}\,k(W,v_i,v_j)\bigr].
\]
Since $j$ is outside the colliding pair $\{i,k\}$, the weight $a_*(v_j)\le C\,l^{-1}$ survives conditional averaging, so $\sum_{j\ne i,k}a_*(v_j)\le C\,N$ gives at most $C\,N\,D(F)$ for the first sum. For the second sum, \eqref{eq:N3} with both $v_i,v_j$ in $Y$ together with \eqref{eq:foreach} (and the Gaussian bound for $\E_M$) gives at most $C\,l^{-1}(H+1)$. Separately, for $w_i=*$ (where $|x|^2\le R_1+3$ carries the factor $l^{-3/2}$ and only $v_j$ is known exactly), the sum over $i\ne j$ of the conditional entropies of $v_i$ given $(W,v_j)$ is bounded by $k(W,v_j)$, giving $\frac{C}{N}\sum_j\E[a_*(v_j)\,l^{-3/2}\,k(W,v_j)]\le C\,l^{-1}(H+1)$ by \eqref{eq:N3} with $Y=(W,v_j)$.
\end{itemize}

\emph{The part with $g_i\,\eta(u)$, if both are told.} This is $\frac CN$ times the sum over $i\ne j$ of the mean of the rate times the relative entropy of $v_j$ for given $(W,v_i)$. The rate is at most $C\,a(v_i)\,(1+|v_j|)^{\gamma+\nu}$ with $a(v_i)=1+|v_i|^2$. Applying Proposition~\ref{prop:static} to the particle $j$ for given $(W^j,v_i)$ yields
\[
\frac{C}{N^2}\sum_{i,j,k\text{ distinct}}\int a(v_i)\,d_{jk}
+\frac{C}{N^2}\sum_{i\ne j}\E\bigl[a(v_i)\,\tau_l(|v_j|^2)(1+|v_j|)^{\gamma+\nu}\,k(W,v_i,v_j)\bigr].
\]
For every state $\sum_{i\ne j,k}a(v_i)\le 4N$, and since $i$ is outside the colliding pair $\{j,k\}$, the weight $a(v_i)$ survives conditional averaging, so the first sum is at most $C\,N\,D(F)$. For the second sum, applying \eqref{eq:N3} with both $v_i,v_j$ in $Y$ and using \eqref{eq:foreach} (summing $a(v_i)$ over $i$ and $\tau_l(|v_j|^2)(1+|v_j|)^{\gamma+\nu}$ over $j$, together with the independent-reference bound $\E_M$) gives at most $C\,l^{(\gamma+\nu)/2-1}(H+1)$.

\emph{Step 3: the outcome $(*,*)$, the loss.} Let $|x|\ge|y|$, and let $G_*=G(W^i,*)$. We need a lower bound for the sum over the $j$ with $w_j=*$ of the integral of $\varrho(f,G_*)$ over $|y|^2\le6$, for given $(W^i,x)$. Let $a=\frac{g_i(W^i,x)}{G_*}$ and $u_j=\frac{f}{g_i}$ (with $u_j=1$ where $g_i(W^i,x)=0$, as happens for $|x|^2>3N$, where $f=0$ and $\varrho(f,G_*)=\varrho(g_i,G_*)=G_*$). For $a\le a_0$ we have $\eta(a)\le C\,\eta(au)+C\,a\,\eta(u)$ for all $u\ge0$, with a constant that depends on $a_0$. For $a>a_0$ we have
\[
\sum_j\int_{\{|y|^2\le6\}}\eta(au_j)\,M(\dd y)\ge a\Bigl((\log a-1)\sum_j\int_{\{|y|^2\le6\}}u_j\,M(\dd y)-\frac N{\mathrm e}\Bigr)\ge c\,N\,a\log a ,
\]
if $a_0$ is large, because for each state at least $\frac N2$ particles have $|v_j|^2\le6$, and since $R_1\ge6$ they are not told. (The mean of $u_j$ with the weights $\widetilde\kappa_l(|y|^2)M(\dd y)$, normalized, is $1$, and the total weight is at least a positive constant.) So the first term in Lemma~\ref{lem:negative}(b) gives at most
\[
-c\sum_i\int\!\int_{\{T\ge T_2\}}T^{\gamma/2}\,\beta_l(T)\,\varrho\bigl(g_i(W^i,x),G_*\bigr)M(\dd x)+\frac CN\sum_i\E\bigl[\tau_l(|v_i|^2)\,|v_i|^\gamma\,k(W^i,v_i)\bigr],
\]
because $\beta_l(T)$ is a lower bound for the difference of two probabilities, which is at most $1-\widetilde\kappa_l(T)\le C\,\tau_l(T)$. The second sum is at most $C\,l^{\gamma/2-1}(H+1)$. We write $-\mathcal N$ for the first one. \emph{For fixed $N$ and $l$ the number $\mathcal N$ is finite:} on $T\le 3N$, $\beta_l(T)\le 1$ and $\min_{0\le T\le 3N}\widetilde\kappa_l(T)>0$, so this portion is finite by \eqref{eq:N2}; on $T>3N$, we have $g_i(W^i,x)=0$ and $\beta_l(T)\le 1$, so $\varrho(0,G_*)=G_*$, whose integral against $T^{\gamma/2}M(\dd x)$ and the reference law of $W^i$ is finite. So we can subtract parts of it.

\emph{Step 4: the outcome $(*,*)$, the second term in Lemma~\ref{lem:negative}(b).} Again we use \eqref{eq:product2} and \eqref{eq:foreach}. Let first $T\le l^{1+c_0}$. The part with $\varrho(g_i,G_*)$ is at most $C\,l^{-3/2}\,l^{(1+c_0)(\gamma+\nu+1)/2}$ times the left side of \eqref{eq:N2}, and the part with $g_i\,\eta(u)$ has the same bound by \eqref{eq:N3}, because $1+T_y\le1+T$ and $\sum_i(1+|v_i|^2)=4N$ for each state. For small $c_0$ this is at most $C\,l^{c_1-c_2}(H+1)$, since $\frac{\gamma+\nu+1}2-\frac32=\frac\gamma2-(1-\frac\nu2)$. Now let $T>l^{1+c_0}$. Then the part with $\varrho(g_i,G_*)$ is at most \eqref{eq:absorb}, and we have
\[
C\sum_i\int\!\int_{\{T>l^{1+c_0}\}}(1+T)^{(\gamma+\nu)/2}\,\widetilde\kappa_l(T)\,\varrho(g_i,G_*)\,M(\dd x)\le\frac14\,\mathcal N ,
\]
because $\beta_l(T)\ge(\mathrm e^{c\mu_l(T)}-1)\,\widetilde\kappa_l(T)$, and $\mu_l(T)\ge T^{c}$ with a small $c>0$ for these $T$, so that $\mathrm e^{c\mu_l(T)}-1\ge C\,T^{\nu/2}$ for large $l$, with any constant $C$. We need this estimate twice, here and for \eqref{eq:absorb} in Step 2, and so $\frac12\,\mathcal N$ is left. \emph{Here we need that $\mu_l(T)$ grows like a power of $T$ for all $T$.} The part with $g_i\,\eta(u)$ has the factor $\widetilde\kappa_l(T)$, and it is at most $C\,l^{-1}(H+1)$.

\emph{Step 5: the loss and the levels.} For independent velocities and for given $W_{rl}$ the $w_i$ in $W_l$ are independent, and if $w_i$ is told in $W_{rl}$, then it is known. So by the tensorization of the entropy, as in Lemma~\ref{lem:tensor},
\[
A_l-A_{rl}\le\sum_i\int\!\int M(\dd x)\int\varpi(x;w)\,(\kappa_{rl}-\kappa_l)(E)\;\varrho\bigl(G(W^i,w),G_*\bigr)\dd w,
\]
where $w=(E,\omega)$. Since $G(W^i,w)$ is the mean of $g_i(W^i,x)$ over $x$ with the weights $\varpi(x;w)M(\dd x)$, Jensen's inequality gives
\[
A_l-A_{rl}\le\sum_i\int\!\int\bigl(\widetilde\kappa_{rl}(T)-\widetilde\kappa_l(T)\bigr)\,\varrho\bigl(g_i(W^i,x),G_*\bigr)M(\dd x).
\]
\emph{These are the same weights as in the loss,} because $\beta_l\ge\widetilde\kappa_{rl}-\widetilde\kappa_l$. For $T\ge l^{1-c_0}$ we have $T^{\gamma/2}\ge l^{c_1}$. For $T<l^{1-c_0}$ we have $\widetilde\kappa_{rl}(T)-\widetilde\kappa_l(T)\le C\,l^{-3c_0/2}$ and $\widetilde\kappa_l(T)\ge\frac12$, and by \eqref{eq:N2} this part of the sum is at most $C\,l^{-3c_0/2}(H+1)$. Hence
\[
-\tfrac12\,\mathcal N\le-c\,l^{c_1}\,(A_l-A_{rl})+C\,l^{c_1-3c_0/2}(H+1).
\]
All other terms are at most $C\,N\,D(F)+C\,(l^{\gamma/2+\nu-1+c_0}+l^{c_1-c_2})(H+1)$, and since $\nu<1$ we have $\frac\gamma2+\nu-1+c_0\le c_1-c_2$, if $c_0$ and $c_2$ are small.
\end{proof}

\subsection{The exact told data}\label{sec:exacttold}
In Lemma~\ref{lem:tell} we need the exact velocities of the told particles. \emph{By Proposition~\ref{prop:static} they cost no more than the entropy production.} As in Section~\ref{sec:told} let $Z$ be the data in which $v_i$ is told with the probability $1-\mathrm e^{-a|v_i|^2}$, and let $Z^\dagger$ be the data $Z$ on $\mathcal B^c$ and the symbol $\dagger$ on $\mathcal B$. Let $A_l$ be the relative entropy of the noisy data $W_l$ in Section~\ref{sec:noisy}.
\begin{lemma}\label{lem:toldnocut}
There are $C$ and $l_0$, which depend only on $\gamma$, $\nu$ and $b$, such that for $l\ge l_0$, $a=l^{-2}$, $N\ge N_0(l)$ and all bounded symmetric densities $F$ on $\mathcal S_N$
\[
H_M(Z^\dagger)\le A_l+C\,N\,D(F)+\frac Cl\,\bigl(H(F)+1\bigr)+C .
\]
\end{lemma}
\begin{proof}
\emph{Told in $Z$ implies told in $W_l$, if $|v_i|^2\ge l$.} For $T\ge l\ge l_0\ge2R_1+4$ we have $\widetilde\varphi_l(T)\ge\varphi_l(T-1)=\Phi_l(T-R_1-2)\ge\Phi_l(\frac T2)\ge\frac12\min\bigl\{(\frac T{2l})^{3/2},\frac T2\bigr\}\ge c\,\frac Tl\ge a\,T$. So the probability $1-\mathrm e^{-aT}$ is at most the probability $1-\widetilde\kappa_l(T)$ of being told in $W_l$. For $|v_i|^2\ge l$ we choose first $W_l$, and if $i$ is told there, then we tell $v_i$ in $Z$ with the quotient of these two probabilities, independently of the noise. For $|v_i|^2<l$ the probability of being told in $Z$ is at most $al=\frac1l$, and we use labels as in the proof of Lemma~\ref{lem:toldfast}: let $\nu_1$ be the integer part of $l$, let each particle have a label in $\{1,\dots,\nu_1\}$, all with the same probability, independently, and if $|v_i|^2<l$, then $v_i$ is told in $Z$ only if $i$ has the label $1$, and then with the probability $\nu_1(1-\mathrm e^{-a|v_i|^2})\le1$.

\emph{The exact velocities behind the noise.} Let $Y$ be the data $W_l$ together with the exact velocities of all particles that are told in $W_l$. For given $W_l$ these velocities are independent under the reference law. So by the tensorization of the entropy
\[
H_M(Y)\le A_l+\sum_i\E\bigl[\mathbf 1_{\{w_i\ne*\}}\,\mathrm{KL}(v_i\,|\,W_l,(v_j)_{j\ne i,\,w_j\ne*})\bigr],
\]
where the relative entropy is with respect to the law of $v_i$ for given $w_i$ and independent velocities. For each $i$ we use Proposition~\ref{prop:static}, where the data $Z$ there are $W^i$ and the exact velocities of the other told particles, with the weight $\lambda(E)=\min\{1,(\frac El)^{3/2}\}$. This is allowed, because the probability of being told is at most $C\,\lambda$. The entropy production is convex and homogeneous, and so it does not become larger if we take conditional means. Hence the sum over $i$ is at most
\[
C\,N\,D(F)+\frac CN\sum_i\E\bigl[\mathbf 1_{\{|v_i|^2\ge R_0\}}\,\lambda(|v_i|^2)\,k_i\bigr],
\]
where $k_i$ is the sum over the particles $j\ne i$ that are not told of the relative entropies of $v_j$, for given $v_i$ and these data. As for \eqref{eq:N3} the second term is at most $\frac Cl(H(F)+1)$, because for each state $\frac1N\sum_i\lambda(|v_i|^2)\le\frac1{lN}\sum_i|v_i|^2=\frac3l$. (At most $\frac{3N}{R_1}$ particles are told in $W_l$, and so the density of the law of the data under $\pi_N$ with respect to the one for independent velocities is bounded, also with their exact velocities.)

\emph{Slow particles that are told in $Z$.} For given labels let $Y_k$ be the velocities of the particles with the label $k$ that are not told in $W_l$. Then $Z^\dagger$ is made from $Y$, $Y_1$ and the labels by random choices that depend only on them. The rest is as in the proof of Lemma~\ref{lem:toldfast}: if at most $\frac N2$ particles have a label $k\le\frac{\nu_1}4$, then the $Y_k$ with these $k$ together have for given $Y$ a relative entropy of at most $H(F)+C$ in the mean, and by symmetry $Y_1$ has at most $\frac Cl(H(F)+1)$. The other labels have a probability of at most $\mathrm e^{-cN}$, and there the relative entropy of $Z^\dagger$ is at most $H(F)+C\,N$. For large $N$ this gives at most $\frac1lH(F)+C$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:nocut}}
\begin{proof}
\emph{It is enough to show Proposition~\ref{prop:forget} for our $b$.} The proofs of Lemma~\ref{lem:half} and of Theorem~\ref{thm:exponential} use only this proposition, the spectral gap \eqref{eq:gap}, which we have also without cut-off, and that the semigroup is symmetric and preserves the order and the constants.

\emph{The kernels $b_n$ with $n\ge n_0(N)$.} We follow the proof of Proposition~\ref{prop:forget} for $b_n$, with $l=a^{-1/2}$ as there. Lemma~\ref{lem:tell} and Lemma~\ref{lem:deviation} do not depend on the collisions. Theorem~\ref{thm:expmoments}, and with it \eqref{eq:badpart}, holds with constants that do not depend on $n$, because $b_n$ lies between two fixed multiples of the function $\min\{\theta^{-2-\nu},n\}$, which does not increase. For Lemma~\ref{lem:cluster} we have said this there. In the inequality \eqref{eq:fourth} the kernel is needed only from below. So Steps 1, 2 and 3 are the same. In Step 4 we use Lemma~\ref{lem:toldnocut} in place of Lemma~\ref{lem:toldfast}, for $F$ and for the density $1$, whose entropy production is zero:
\[
m_1\,H_M^G(Z^\dagger)\le H_M^F(Z^\dagger)+H_M^1(Z^\dagger)+2\log2\le A_l(F)+C\,N\,D(F)+C\,a^{1/2}\,(H_0+1)+C .
\]
In Step 5 we use \eqref{eq:averagenocut} in place of Corollary~\ref{cor:average}: with $c_3=\min\{c_1,c_2\}$ the integral of $A_l(F(s))$ over $[T_0,T_1]$ is at most $C\,l^{-c_3}(H_0+1)$. (As there it holds also if $F(0)$ is not bounded below.) So
\[
H(F(T_1))\le C\,\bigl(a^{c_3/2}+a^{1/2}\bigr)\,H_0+C_a\,\bigl(H_0-H(F(T_1))\bigr)+C ,
\]
and we choose $a$ as before. This proves $H(F(jT_1))\le q^j\,H(F(0))+\frac C{1-q}$ for the solution with the kernel $b_n$, and \emph{$T_1$, $q$ and $C$ do not depend on $n$ and $N$.} For $N<N_0$ we have it as in the proof of Proposition~\ref{prop:forget}, because the entropy production increases with the kernel.

\emph{The limit $n\to\infty$.} For fixed $N$ and bounded $F(0)$ the solutions $F^{(n)}(t)$ for the kernels $b_n$ converge to $F(t)$ in $L^2(\pi_N)$ (Section~\ref{sec:hs}), and they have the same bound as $F(0)$. So their entropies converge, and the inequality holds for $F(t)$. This is the proposition.
\end{proof}
\begin{remark}\label{rem:kernelsbn}
\emph{Theorem~\ref{thm:nocut} is also true for the kernels $b_n=\min\{b,n\}$ with $n\ge n_0(N)$, with the same number $c$.} Indeed, we have proved Proposition~\ref{prop:forget} for them with constants that do not depend on $n$, and the gap in \eqref{eq:gap} for $b_n$, $n\ge1$, is at least the one for $\min\{b,1\}$, because the quadratic form increases with the kernel. Lemma~\ref{lem:half} needs nothing else.
\end{remark}

\subsection{The Boltzmann equation without cut-off}\label{sec:boltznocut}
For the equation without cut-off it is not known if there is only one solution for each $f_0$ with a finite energy and entropy. \emph{We do not need this,} because the solution is unique from each positive time on. As in \cite{Fo} a \emph{weak solution} is a weakly continuous curve $f(t)$, $t\ge0$, of probability measures on $\R^3$ with the momentum $0$ and the energy $3$ for all $t$, such that for each function $\varphi\in C^2(\R^3)$ that is bounded with its derivatives
\[
\frac{\dd}{\dd t}\int\varphi\,f(t)(\dd v)=\mathcal Q_\varphi(f(t))\qquad\text{for all }t\ge0,
\]
where $\mathcal Q_\varphi$ is the functional in Section~\ref{sec:boltzmann}. It is finite: in a collision with the angle $\theta$ the sum $\varphi(v)+\varphi(w)$ changes by at most $C_\varphi\min\{1,\theta\,|v-w|\}$, and so the integral over $\sigma$ is at most $C_\varphi\,|v-w|^{\gamma+\nu}$ for $|v-w|\ge1$, \emph{and $\gamma+\nu<2$.} With $M$ and $H(f\,|\,M)$ as in Section~\ref{sec:boltzmann}, we write $H(f\,|\,M)=\infty$ if $f$ has no density.
\begin{corollary}\label{cor:boltznocut}
Let $\gamma$, $\nu$, $b$ and $c$ be as in Theorem~\ref{thm:nocut}, for example for a force $r^{-p}$ with $p>5$, and let $f$ be \emph{any} weak solution.
\begin{itemize}
\item[(a)] $H(f(t)\,|\,M)\le2\,\mathrm e^{-c(t-s)}\,H(f(s)\,|\,M)$ for all $0<s<t$.
\item[(b)] Suppose that $H(f(0)\,|\,M)<\infty$ and $H(f(t)\,|\,M)\le H(f(0)\,|\,M)$ for all $t>0$. Then
\[
H(f(t)\,|\,M)\le2\,\mathrm e^{-ct}\,H(f(0)\,|\,M)\qquad\text{for all }t\ge0 .
\]
\end{itemize}
\end{corollary}
For each density $f_0$ with the momentum $0$, the energy $3$ and a finite entropy there is a weak solution as in (b) (see \cite[Section~1.3]{Tr} for $\gamma\in(0,1)$ and locally smooth $b$, and \cite{GoK} for the full range $0<\gamma\le1$ and measurable $b$).

\emph{What was known.} For these kernels, with $\gamma<1$ and a smooth $b$, Tristani \cite[Theorem~1.1]{Tr} proved that smooth solutions (in the sense of \cite[Definition~1.2]{Tr}) with a finite entropy tend to $M$ exponentially fast in $L^1$, with a rate that comes from the linearized equation. The constant before the exponential function depends on the solution. For the entropy and $t>t_0>0$, Wang and Li \cite[Section~5.4]{WL} have the bound $\mathrm e^{-c(t-t_0)}H(f(t_0)\,|\,M)$ (for conservative solutions with absolutely continuous finite entropy and $H'(t)\le-D(f(t))$ a.e.), if $2\gamma+\nu\ge2$, where $c$ depends on $t_0$ and on a bound for $H(f(t_0)\,|\,M)$. For the forces $r^{-p}$ we have $2\gamma+\nu=2-\frac6{p-1}<2$.
\begin{proof}
\emph{Creation and propagation of all polynomial moments for every weak solution.} Let $f$ be any weak solution, let $\varsigma:=\frac\gamma2\in(0,\frac12]$, and write $M_r(t):=\int_{\R^3}|v|^{2r}\,f(t)(\dd v)$ (so $M_1(t)=3$). Put $x:=|v|^2$, $y:=|w|^2$, and fold the angular integral onto $[0,\frac\pi2]$ by exchanging $(v',w')$: the folded polar weight $\tilde b(\theta):=\frac12(b(\theta)+b(\pi-\theta))\sin\theta$ satisfies $\tilde b(\theta)\asymp\theta^{-1-\nu}$ on $(0,\frac\pi2]$. By the collision energy formulas of Section~\ref{sec:expmoments} with $\lambda=\sin^2(\frac\theta2)\in[0,\frac12]$ and $|\zeta|\le2(\lambda(1-\lambda)xy)^{1/2}=\sin\theta\sqrt{xy}\le\theta\sqrt{xy}$, whenever $x\ge y$ we have $\min(x',y')\ge y-\theta\sqrt{xy}$, i.e.\ $(y-\min(x',y'))_+\le\theta\sqrt{xy}$. Fix the angular interval $I_0:=[\theta_1,\theta_2]\subset(0,\frac\pi2)$ where $\lambda\in[\frac18,\frac14]$ (so $\int_{I_0}\tilde b(\theta)\dd\theta>0$). Whenever $y\le6$, $x\ge4096$ (so $y\le\frac{6x}{4096}$ and $|\zeta|\le\sqrt{xy}\le\sqrt{\frac{6}{4096}}\,x<\frac x{24}$), and $\theta\in I_0$, both outgoing energies satisfy $\frac x{16}\le x',y'\le\frac{15x}{16}$, while $|v-w|^\gamma\ge2^{-\gamma}x^\varsigma\ge\frac12 x^\varsigma$; moreover $f(t)(\{y\le6\})\ge\frac12$ by Markov's inequality. Fix a smooth non-increasing cutoff $\eta\in C^\infty([0,\infty))$ with $\eta=1$ on $[0,1]$ and $\eta=0$ on $[2,\infty)$.

\emph{Step~1 (gaining a moment of order $>2$).} Choose $p$ with $\max\{\nu,1-\varsigma\}<p<1$, so $2(p+\varsigma)>2$, $\varsigma+\frac p2\le1$, and $\int_0^{\pi/2}\tilde b(\theta)\theta^p\dd\theta<\infty$. Choose $X_p\ge4096$ large enough (independent of $R$) that $\delta_px^p-(1+7^p)\ge\frac{\delta_p}2x^p$ for $x\ge X_p$, where $\delta_p:=(\frac1{16})^p+(\frac{15}{16})^p-1>0$, and take $R>\max\{5000,X_p\}$. Set $h_R(x):=\int_0^x p(1+u)^{p-1}\eta(u/R)\dd u$. Then $h_R$ is increasing, concave, constant on $[2R,\infty)$ (so $v\mapsto h_R(|v|^2)$ lies in $C_b^\infty(\R^3)$), equals $(1+x)^p-1$ on $[0,R]$, and satisfies $0\le h_R(b)-h_R(a)\le b^p-a^p\le(b-a)^p$ for all $0\le a\le b$. For $x\ge y$, set $m=\min(x',y')$ and $M_{\max}=\max(x',y')=x+y-m$. If $m\ge y$, concavity gives $\Delta h_R:=h_R(x')+h_R(y')-h_R(x)-h_R(y)\ge0$; if $m<y$, then $M_{\max}>x$ and $\Delta h_R\ge h_R(m)-h_R(y)\ge-(y-m)^p\ge-\theta^p(xy)^{p/2}$. Using $|v-w|^\gamma\le2^\gamma x^\varsigma$ and $\varsigma+\frac p2\le1$, we get $|v-w|^\gamma(\Delta h_R)_-\le2^\gamma\theta^p(1+x)(1+y)$, whose integral over $\theta,v,w$ is bounded by a constant $C_p$ independent of $R$ and $t$. On $\{X_p\le x\le R\}\times\{y\le6\}\times I_0$, all four energies lie in $[0,R]$; since $a\mapsto(1+a)^p+(1+x+y-a)^p$ is minimized over $a\in[\frac x{16},\frac{x+y}2]$ at $a=\frac x{16}$, our choice of $X_p$ gives $\Delta h_R\ge\frac{\delta_p}2x^p$. Since $0\le\int h_R(|v|^2)\,f(t)(\dd v)\le4$, integrating the weak equation for $h_R(|v|^2)$ over any $[a,b]$ and letting $R\to\infty$ by monotone convergence yields
\begin{equation}\label{eq:concave-moment}
\int_a^b M_{p+\varsigma}(t)\dd t\le C_p'\bigl(1+(b-a)\bigr)\qquad\text{for all }0\le a<b .
\end{equation}

\emph{Step~2 (propagating and iterating all polynomial moments).} Let $q>1$, set $\varepsilon_q:=1-(\frac1{16})^q-(\frac{15}{16})^q>0$, choose $X_q\ge4096$ large enough (independent of $R$) that $(1+\frac x{16})^q+(1+\frac{15x}{16}+6)^q\le(1-\frac{\varepsilon_q}2)x^q$ for $x\ge X_q$, and take $R>\max\{5000,X_q\}$. Define $g_{q,R}\in C^\infty([0,\infty))$ by $g_{q,R}(0)=0$, $g_{q,R}'(0)=q$, and $g_{q,R}''(x):=q(q-1)(1+x)^{q-2}\eta(x/R)$. Then $g_{q,R}$ is convex, increasing, equals $(1+x)^q-1$ on $[0,R]$, and has constant slope $L_{q,R}:=g_{q,R}'(2R)$ on $[2R,\infty)$, so $v\mapsto g_{q,R}(|v|^2)-L_{q,R}|v|^2$ lies in $C_b^\infty(\R^3)$. By conservation of energy, $Y_{q,R}(t):=\int g_{q,R}(|v|^2)\,f(t)(\dd v)$ satisfies $Y_{q,R}'(t)=\mathcal Q_{g_{q,R}(|\cdot|^2)}(f(t))$. For $x\ge y$, convexity gives $\Delta g_{q,R}\le0$ when $m\ge y$, while when $m<y$ we have $M_{\max}\le x+y\le2x$ and $\Delta g_{q,R}\le g_{q,R}(M_{\max})-g_{q,R}(x)\le g_{q,R}'(2x)\,\theta\sqrt{xy}$. Since $g_{q,R}'(2x)\le q(1+\min(2x,2R))^{q-1}\le2^{q-1}q(1+\min(x,R))^{q-1}$ and $(1+\min(x,R))^{q-1}(1+x)\le g_{q,R}(x)+1$ for all $x\ge0$ (immediate for $x\le R$; for $x>R$, $g_{q,R}'\ge q(1+R)^{q-1}\ge(1+R)^{q-1}$ on $[R,\infty)$), using $|v-w|^\gamma\le2^\gamma x^\varsigma$ and $\varsigma+\frac12\le1$ gives
\[
|v-w|^\gamma(\Delta g_{q,R})_+\le2^{q+\gamma-1}q\,\theta\,\bigl(g_{q,R}(x)+1\bigr)(1+y).
\]
As $\int_0^{\pi/2}\tilde b(\theta)\theta\dd\theta<\infty$ ($\nu<1$) and $\int(1+y)f(t)(\dd w)=4$, the positive part integrates to at most $C_q(1+Y_{q,R}(t))$. On $\{X_q\le x\le R\}\times\{y\le6\}\times I_0$, all four energies lie in $[0,R]$; by convexity and our choice of $X_q$, $\Delta g_{q,R}\le-\frac{\varepsilon_q}2x^q$. Therefore
\[
Y_{q,R}'(t)+c_q\int_{\{X_q\le|v|^2\le R\}}|v|^{2(q+\varsigma)}f(t)(\dd v)\le C_q\bigl(1+Y_{q,R}(t)\bigr)\qquad\text{for all }t\ge0 .
\]
If $M_q(t_0)<\infty$ at some $t_0\ge0$, then $Y_{q,R}(t_0)\le2^{q-1}(1+M_q(t_0))$; Gr\"onwall's lemma on $[t_0,t_0+T]$ followed by $R\to\infty$ (monotone convergence, since $g_{q,R}(x)\uparrow(1+x)^q-1$) yields both $\sup_{t\in[t_0,t_0+T]}M_q(t)\le C_q'(1+M_q(t_0))\mathrm e^{C_qT}$ and $\int_{t_0}^{t_0+T}M_{q+\varsigma}(t)\dd t\le C_q''(1+M_q(t_0))\mathrm e^{C_qT}(1+T)$.

Now fix any $t_0>0$ and integer $m\ge1$, and set $q_j:=p+j\varsigma$ ($j=1,\dots,m$). For any $t_*\ge t_0$, partition $[t_*-\min\{t_0,1\},t_*]$ into $m$ equal subintervals $I_1,\dots,I_m$ of length $h=\min\{t_0,1\}/m$: \eqref{eq:concave-moment} yields $s_1\in I_1$ with $M_{q_1}(s_1)$ bounded independently of $t_*$, induction via Step~2 yields $s_j\in I_j$ with $M_{q_j}(s_j)$ bounded independently of $t_*$, and propagation from $s_m$ to $t_*$ bounds $M_{q_m}(t_*)$ uniformly over all $t_*\ge t_0$. Hence every weak solution $f$ satisfies $\sup_{t\ge t_0}M_q(t)<\infty$ for all $t_0>0$ and $q\ge1$; moreover, for any weak solution $g$ with $g(0)=f(s)$ ($s>0$), propagation from $t_0=0$ on $[0,1]$ combined with creation on $[1,\infty)$ gives $\sup_{t\ge0}\int_{\R^3}|v|^{2q}g(t)(\dd v)<\infty$ for all $q\ge1$.

\emph{Uniqueness from a positive time on.} Let $s>0$, and let $g$ be any weak solution with $g(0)=f(s)$. To match the angular and energy conventions of Fournier \cite{Fo}, set $a(\theta):=b(\theta)\sin\theta$ on $(0,\pi)$ and define the redistributed polar density
\[
\widehat a(\theta):=\bigl(a(\theta)+a(\pi-\theta)\bigr)\,\frac{\theta^{-1-\nu}}{\theta^{-1-\nu}+(\pi-\theta)^{-1-\nu}}\qquad(\theta\in(0,\pi)),
\]
which satisfies $\widehat a(\theta)+\widehat a(\pi-\theta)=a(\theta)+a(\pi-\theta)$ (leaving $\mathcal Q_\varphi$ unchanged by pre/post-collisional exchange $(v',w')\leftrightarrow(w',v')$) and $\kappa_1\theta^{-1-\nu}\le\widehat a(\theta)\le\kappa_2\theta^{-1-\nu}$ on $(0,\pi)$ (set $\widehat a(\pi):=\kappa_1\pi^{-1-\nu}$). Rescaling velocities by $\tilde v:=v/\sqrt3$ (so $\int|\tilde v|^2\tilde f_t(\dd\tilde v)=1$) and setting $\beta(\theta):=\frac{3^{\gamma/2}}{8\pi}\widehat a(\theta)$ puts both $\tilde f_t$ and $\tilde g_t$ into the exact setting of \cite[Definition~1, (H1($\gamma$)), (H2($\nu$))]{Fo}, with the all-moments condition \cite[(5)]{Fo} (justifying \cite[Lemma~6]{Fo}) established above for $f$ on $(0,\infty)$ and for $g$ on $[0,\infty)$. By \cite[Theorem~2(i)--(ii)]{Fo} there are $\rho=\min\{\frac{2\gamma}{2-\nu},2\}>\gamma$ and $\sigma_0,\sigma_1>0$ such that $\sup_{t\ge s}\int\mathrm e^{\sigma_0|v|^\rho}f(t)(\dd v)<\infty$ and $\sup_{t\ge0}\int\mathrm e^{\sigma_1|v|^\rho}g(t)(\dd v)<\infty$. By Fournier and Mouhot \cite[Corollary~2.3(ii)]{FoM} there is at most one weak solution with a given initial state for which the integral of $\mathrm e^{\epsilon|v|^\gamma}$ is bounded on each bounded interval of time, for some $\epsilon>0$. (This needs only that $\int b\,\theta\dd\sigma<\infty$, i.e.\ $\nu<1$; they use Lipschitz functions $\varphi$ and write $\varphi(v')-\varphi(v)$ in \cite[(2.3)]{FoM}, which agrees with our symmetric form after exchanging $v$ and $v_*$ because $\iint|v-v_*|^{1+\gamma}f(t)(\dd v)f(t)(\dd v_*)<\infty$, and with these moments the two weak formulations coincide. As noted in \cite{Fo}, Lemma~4.1 of \cite{FoM} is false, which affects only the existence part~(iii) there and not the uniqueness in Corollary~2.3(ii).) So
\begin{equation}\label{eq:unique}
g(t)=f(s+t)\qquad\text{for all }t\ge0\text{ and each weak solution }g\text{ with }g(0)=f(s).
\end{equation}

\emph{(a)} We may suppose that $H(f(s)\,|\,M)<\infty$. We follow the proof of Corollary~\ref{cor:boltzmann} with $f(s)$ in place of $f_0$. The particles have the kernels $b_n=\min\{b,n\}$, where $n=n_N\ge n_0(N)$ and $n_N\to\infty$. By Remark~\ref{rem:kernelsbn} the bound in Theorem~\ref{thm:nocut} holds for them with the same $c$. So everything up to the limit of the particles remains true, and we have to show that the law of $v_1$ at the time $t$ converges to $f(s+t)$.

Let $\varphi\in C^2(\R^3)$ be bounded with its derivatives. In a collision of $v_i$ and $v_j$ with the angle $\theta$ the integral of $\varphi$ with respect to $\mu_N$ changes by at most $\frac{C_\varphi}N\min\{1,\theta\,|v_i-v_j|\}$. Since $\int b\,\min\{1,\theta\,|k|\}\dd\sigma\le C\,(1+|k|^\nu)$ and $\gamma+\nu<2$, the mean change per unit of time is at most $C_\varphi$ on the event that $|p|\le1$ and $\vartheta\le2$ for the conserved numbers $(p,\vartheta)$, and the martingale has a variance of at most $\frac{C_\varphi\,t}N$. So the laws of the curves $\mu_N(t)$ are tight as before. The functional $\mathcal Q_\varphi$ is continuous for the weak convergence of measures with a bounded energy, again because $\gamma+\nu<2$. With $b_n$ in place of $b$ it differs from $\mathcal Q_\varphi$ at most by $C_\varphi\int(b-b_n)\,\theta\dd\sigma\,(1+\int|v|^2\mu_N(\dd v))$, and this tends to zero. By Theorem~\ref{thm:expmoments}, whose constants do not depend on $n$, no energy is lost, as before. Hence almost surely each limit $\mu(t)$ is a weak solution with $\mu(0)=f(s)$. (The function $\mathcal Q_\varphi(\mu(t))$ is continuous in $t$.) By \eqref{eq:unique} $\mu(t)=f(s+t)$, and this gives (a).

\emph{(b)} By (a) we have $H(f(t)\,|\,M)\le2\,\mathrm e^{-c(t-s)}H(f(0)\,|\,M)$ for all $0<s<t$, and we let $s\to0$.
\end{proof}
\begin{remark}[Cercignani's inequality in the mean over time]\label{rem:meannocut}
If $f$ is as in (b), then with $T=\frac{\log4}c$ we have as in Corollary~\ref{cor:boltzmann}
\[
H(f(t)\,|\,M)\le2\int_t^{t+T}D(f(s))\dd s\qquad\text{for all }t\ge0 .
\]
For this we need the H-theorem with equality. By \cite[Theorem~1.9(a) and~(1.15)]{GoK} there is for each $s>0$ a weak solution $g$ with $g(0)=f(s)$ such that $H(g(t))+\int_0^tD(g)\dd\tau=H(g(0))$ for all $t$. By \eqref{eq:unique} this is $f$. So for $0<s<t$ the difference $H(f(s)\,|\,M)-H(f(t)\,|\,M)$ is the integral of $D(f)$ over $[s,t]$. Since the entropy is lower semicontinuous and at most $H(f(0)\,|\,M)$, it is continuous at the time $0$, and so this is true for $s=0$ too. As $H(f(t+T)\,|\,M)\le\frac12H(f(t)\,|\,M)$, the inequality follows.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}